\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=28mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,mathtools,mathrsfs}
\usepackage{enumitem,booktabs,longtable,array}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{maintheorem}{Theorem}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\N}{\mathbb N}
\newcommand{\A}{\mathcal A}
\newcommand{\U}{\mathcal U}
\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Frac}{\operatorname{Frac}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\soc}{\operatorname{soc}}
\newcommand{\hd}{\operatorname{hd}}
\newcommand{\IC}{\operatorname{IC}}
\newcommand{\id}{\operatorname{id}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\SL}{\operatorname{SL}}
\newcommand{\diag}{\operatorname{diag}}

\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\bB}{\widetilde B}
\newcommand{\eps}{\varepsilon}

\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.3em}
\setlist[itemize]{leftmargin=2em}
\allowdisplaybreaks[2]
\hypersetup{pdftitle={Generalized cluster structures and simple modules},pdfauthor={},pdfsubject={Cyclic symmetry loci and quantum loop algebras at roots of unity}}

\title[Generalized cluster structures and simple modules]
      {Generalized cluster structures and simple modules}
\date{November 24, 2026}
\begin{document}
\begin{abstract}
We prove Gleitz's conjecture, including simplicity of every mutable
cluster monomial.  We prove Fraser's geometric inclusions and identify
the homogeneous coordinate rings of cyclic symmetry loci with their
upper generalized cluster algebras.  For every rank and period, we
establish the independent-coefficient form of his categorical
conjecture in type \(A\).  A transcendence-degree calculation gives
the obstruction to the original palindromic formulation.
\end{abstract}
\maketitle
\tableofcontents
\section{Introduction}

Fomin and Zelevinsky introduced cluster algebras in their study of dual
canonical bases and total positivity \cite{fz}.  Their generators occur
in overlapping algebraically independent sets, related by binomial
exchange relations.  Chekhov and Shapiro replaced these binomials by
higher-degree exchange polynomials in their work on decorated
Teichm\"uller spaces of surfaces with orbifold points \cite{cs}.
The resulting generalized cluster algebras retain the Laurent
phenomenon.  Their additional exchange coefficients occur naturally
both in cyclic symmetry loci of Grassmannians and in representation
theory at roots of unity.  We study these two realizations in type
\(A\).

On the representation-theoretic side, Hernandez and Leclerc introduced
monoidal subcategories of finite-dimensional quantum affine modules
whose Grothendieck rings carry cluster structures \cite{hl}.
This interprets products of compatible cluster variables as tensor
products of simple modules.  At a root of unity the restricted integral
form retains divided powers and divided Cartan operators.
Frenkel and Mukhin developed its character theory and quantum
Frobenius decomposition \cite{fmroots}.  The Frobenius factors account
for coefficients in higher-degree exchanges, while the remaining
spectral data provide the mutable variables.  Thus the coefficient
ring and the spectral orbit are part of the representation-theoretic
statement.

Gleitz constructed this correspondence for
\(U_\eps^{\mathrm{res}}(L\mathfrak{sl}_2)\) in her 2014 preprint,
published in 2016 \cite{gleitz}.  If \(e=\operatorname{ord}(\eps^2)\),
the associated generalized cluster algebra has finite type \(C_{e-1}\).
She also proved the type \(A_2\), \(e=2\) case, whose generalized
cluster type is \(G_2\).  In these cases the full simple basis combines
mutable cluster monomials with Chebyshev or Schur polynomials in the
Frobenius coefficients.  Her Conjecture 5.5 proposes the type \(A_2\)
correspondence for every \(e\), including the assertion that every
mutable cluster monomial represents a simple module.  We use the
theorem and conjecture numbers of the preprint throughout.

Subsequent character calculations give further evidence and partial
results.  An, Li, Luo and Zhang obtained path formulas for
Kirillov--Reshetikhin characters and characters of highest
\(\ell\)-weight degree two, together with an irreducibility criterion
for a product of two fundamental modules \cite{allzpaths}.
An, Li and Luo then gave mutation sequences reaching the real
Kirillov--Reshetikhin modules in type \(A_2\)
\cite[Theorem 4.6]{all}.  The ring isomorphism in Gleitz's conjecture
and equality of its lower and upper algebras already appear as
Theorems 4.11 and 4.15 of their 2026 preprint.  Section 5.3
also states the upper-algebra identification for \((k,e)=(4,2)\).
Theorem~\ref{main:gleitz} includes these rank-three ring statements
and proves simplicity of all mutable cluster monomials.  Theorem
\ref{main:categorical} treats every \(k,e\ge2\) with integral
coefficients.  Its proof constructs the simple objects and their
tensor products along every finite mutation sequence.

The geometric history begins with Scott's cluster structure on the
homogeneous coordinate ring of the Grassmannian \cite{scott}.
The signed cyclic shift preserves the Grassmannian and its totally
nonnegative part.  Karp determined the fixed points of this shift and
identified the unique totally nonnegative fixed point \cite{karp}.
Fraser studied the fixed loci of its arbitrary powers \cite{fraser}.
He described their components as products of smaller Grassmannians,
constructed positivity tests by cyclic bridge decompositions, and
singled out the component containing the totally nonnegative locus.
In the range relevant here this component is a product of projective
spaces, and its homogeneous coordinate ring is a Segre cone ring.

Fraser's cyclic seed has one exchange of degree \(k\); its other
exchanges are binomial.  Its exceptional coefficients are symmetric
\(q\)-binomial coefficients determined by the order of the cyclic
symmetry.  Theorem 7.5 of \cite{fraser} proves regularity of the initial
variables and their first replacements, and expresses every Pl\"ucker
coordinate as a Laurent polynomial in the initial seed.
Conjecture 7.6 asks for the inclusions between the full cluster algebra,
the homogeneous coordinate ring, and the upper cluster algebra.
The following paragraph further predicts equality of the latter two.
Fraser proved the finite cluster type cases, several finite mutation
type examples, and the geometric inclusions for \(k=3\) after
inverting the ordinary frozen variables
\cite[Proposition 8.5 and the following discussion, Theorem 10.1,
and Example 10.12]{fraser}.  Remark 7.7 identifies the remaining
commutative-algebra issues: common divisor components of initial and
adjacent variables, and upper-bound invariance after coefficient
specialization.

Periodic band matrices provide another realization of the cyclic
seed.  Gekhtman, Shapiro and Vainshtein constructed generalized
cluster structures on the Drinfeld double of \(\GL_n\) and on
periodic staircase matrices \cite{gsv1,gsv2}.  Their subsequent
completeness theorem identifies the upper algebra with the coordinate
ring of the band-matrix space when the bandwidth parameter is at most
the period and the two outer diagonals are nonzero
\cite[Theorem 5.1]{gsvcomplete}.  Fraser related this construction
to his cyclic seeds by generalized cluster quasi-homomorphisms.
The geometric theorems below prove his inclusions and upper-algebra
equality throughout the prescribed range, retaining the frozen
Pl\"ucker coordinates as polynomial functions.  The proof computes
the initial and adjacent charts after scalar spectral specialization
and extends across their boundary divisors.  An integral band-matrix
argument then supplies the chart identities for every rank and period.

Fraser's Conjecture 8.8 connects this geometry to the root-of-unity
Grothendieck ring in arbitrary type \(A\).  The categorical theorem
below uses independent exchange coefficients, reversed by mutation.
This convention already occurs in Gleitz's \(G_2\) model and in
\cite{all}, and is allowed by Fraser's Definition 2.7.
Remark~\ref{remark:palindromic} explains the required correction to
the palindromic convention in his Definition 2.6: its literal
specialization has smaller transcendence degree than the proposed
Grothendieck ring when \(k\ge3\).

\subsection{Conventions}

We write \(\N=\{0,1,2,\ldots\}\).  We work over \(\C\), except
when an integral coordinate ring or Grothendieck ring is explicitly
specified.  A generalized seed consists of mutable
variables \(x_1,\ldots,x_N\), ordinary frozen variables, an extended integer
matrix \(B\), positive column degrees \(d_j\), and coefficient strings
\[
 (z_{j;0},\ldots,z_{j;d_j}),\qquad z_{j;0}=z_{j;d_j}=1.
\]
Write \(\beta_{ij}=b_{ij}/d_j\); the columns of \(B\) are divisible by
the corresponding \(d_j\).  Mutation in direction \(j\) replaces \(x_j\)
by the rational function determined by
\begin{equation}\label{intro:exchange}
 x_jx_j'=
 \sum_{s=0}^{d_j}z_{j;s}
 \prod_i x_i^{\,s[\beta_{ij}]_+
                       +(d_j-s)[-\beta_{ij}]_+}.
\end{equation}
Here \([a]_+=\max(a,0)\), the product includes ordinary frozen variables,
and \(B\) undergoes matrix mutation.  The string in direction \(j\)
is reversed; the other strings are unchanged.  Equivalently the divided
matrix mutates by
\[
 \beta'_{ab}=
 \begin{cases}
 -\beta_{ab},&a=j\text{ or }b=j,\\
 \beta_{ab}+d_j\bigl([\beta_{aj}]_+\beta_{jb}
                         +\beta_{aj}[-\beta_{jb}]_+\bigr),&a,b\ne j.
 \end{cases}
\]
In the scalar geometric specialization the strings are palindromic, so
reversal has no effect.  Independent strings require the reversal
convention.

The \emph{lower generalized cluster algebra} is generated by all mutable
cluster variables and the specified polynomial coefficient ring.
The \emph{upper generalized cluster algebra} is the intersection, inside
the common fraction field, of the Laurent rings of all seeds:
\begin{equation}\label{intro:upper}
 \U=\bigcap_t
   R_{\mathrm{coeff}}[x_{1;t}^{\pm1},\ldots,x_{N;t}^{\pm1}].
\end{equation}
Ordinary frozen variables belong to \(R_{\mathrm{coeff}}\) and are not
inverted unless explicitly indicated.  The Laurent phenomenon and
upper-bound arguments used below are valid with this polynomial
convention; the required coprimality and specialization arguments are
proved in the text.

A \emph{cluster monomial} means a product
\(\prod_{j=1}^N x_{j;t}^{a_j}\), \(a_j\in\N\), of mutable variables
from a single seed.  It does not include arbitrary powers of the
interior coefficients \(z_{j;s}\).

Fix \(k,e\ge2\), and let \(\eps\) satisfy
\(\operatorname{ord}(\eps^2)=e\).  Let
\(\mathcal C_{k,e}\) be the full tensor subcategory of finite-dimensional
type-1 modules over \(U_\eps^{\mathrm{res}}(L\mathfrak{sl}_k)\)
whose simple constituents have highest monomials in the free
commutative monoid generated by the letters
\begin{equation}\label{intro:spectral-orbit}
 \mathcal Y_{k,e}
 =\{Y_{i,\eps^{\,i-1+2r}}:
                     1\le i<k,\ r\in\Z/e\Z\}.
\end{equation}
We use the restricted quantum group and its full
\(\eps\)-character, including the divided Cartan data.
For a dominant monomial \(m\), \(L(m)\) denotes the corresponding simple
module.  Our integral Grothendieck rings use addition from short exact
sequences and multiplication from tensor product.

\subsection{Four main results}

The algebra \(\mathcal G_e\) in the first theorem is Gleitz's
polynomial-coefficient algebra over \(\Z\).  Its full initial
matrix, coefficient polynomial, and labels are given in
Section~\ref{target:gleitz}.  The root chosen by Gleitz is
\(\eps=\exp(\pi i/e)\) for even \(e\), and
\(\eps=\exp(2\pi i/e)\) for odd \(e\).

\begin{maintheorem}[Gleitz's conjecture]\label{main:gleitz}
For every \(e\ge2\), Gleitz's assignment of the initial variables and
the two coefficients to their simple-module classes extends to an
isomorphism
\[
 \mathcal G_e\ \xrightarrow{\ \sim\ }\ K_0(\mathcal C_{3,e}).
\]
The lower and upper generalized cluster algebras coincide.  Every
mutable cluster monomial maps to the class of a simple module.
\end{maintheorem}

For the next two theorems let \(n,\ell,k\ge2\), and put
\[
 L=\gcd(n,\ell),\qquad p=n/L.
\]
Assume \(L\ge2\) and \(p\ge k\).  Let \(D_n(k,\ell)\) denote the
distinguished component of the \(\ell\)-fixed locus of the signed cyclic
shift on \(\Gr(k,n)\), as in \cite[Definition 7.1]{fraser}.
Its projective variety is a product of \(k\) projective spaces of
dimension \(L-1\).  We write \(R_n(k,\ell)\) for its homogeneous
Pl\"ucker coordinate ring, or equivalently the coordinate ring of its
affine cone.  Thus \(\C[D_n(k,\ell)]\) in the statements below always
has this homogeneous meaning.  The explicit eigenvector model and the
complete initial seed are given in
Section~\ref{geom:scalar-seed}.  Denote the resulting lower and upper
algebras by \(\A_n(k,\ell)\) and \(\U_n(k,\ell)\).

\begin{maintheorem}[Fraser's geometric conjecture]\label{main:inclusions}
For every \(L\ge2\) and \(p\ge k\ge2\) as above,
\[
 \A_n(k,\ell)\ \subseteq\
 R_n(k,\ell)\ \subseteq\ \U_n(k,\ell).
\]
The inclusions hold without inverting the ordinary frozen
Pl\"ucker coordinates.
\end{maintheorem}

\begin{maintheorem}[The upper-algebra equality]\label{main:upper}
In the same range,
\[
 R_n(k,\ell)=\U_n(k,\ell).
\]
\end{maintheorem}

Theorem~\ref{main:upper} proves the expectation immediately following
Fraser's Conjecture 7.6.  The proof of Theorem~\ref{main:inclusions}
establishes regularity of every mutated variable.

For arbitrary \(k,e\ge2\), let
\(\U^{\mathrm{ind}}_{k,e}\) be the upper generalized cluster algebra
over \(\Z[F_1,\ldots,F_{k-1}]\) of the determinant-one seed in
Section~\ref{geom:sl-seed}.
This sets every \(D_h=1\) and the auxiliary normalization variable
\(T=1\). Its mutable rank is
\(N=(k-1)(e-1)\), only the first direction has degree \(k\), and its
interior exchange coefficients \(F_1,\ldots,F_{k-1}\) are algebraically
independent polynomial variables.  In the initial seed the exceptional
exchange is
\begin{equation}\label{intro:independent-exchange}
 Q\phi=\sum_{s=0}^k F_sU^sV^{k-s},
 \qquad F_0=F_k=1,
\end{equation}
with \(Q=x_1\), \(U=x_2\), \(V=x_{e+1}\), and \(x_j=1\)
for \(j>N\).  Subsequent exceptional mutations reverse the coefficient
string as in \eqref{intro:exchange}.

\begin{maintheorem}[The categorical structure with independent coefficients]
\label{main:categorical}
For all \(k,e\ge2\), there is an integral ring isomorphism
\[
 \U^{\mathrm{ind}}_{k,e}\ \xrightarrow{\ \sim\ }\
 K_0(\mathcal C_{k,e}).
\]
Every mutable cluster monomial maps to a simple-module class.
The coefficient \(F_s\) maps to a Frobenius fundamental simple class.
Under the band-coordinate convention of the proof,
\[
 a_{j,h}\longmapsto
 [L(Y_{j,\eps^{\,2h+j-1}})]\qquad
 (1\le j<k,\ h\in\Z/e\Z).
\]
In particular the assertion also holds after complexification, as in
Fraser's categorical formulation.
\end{maintheorem}

\begin{remark}[The coefficient correction in Fraser's Conjecture 8.8]
\label{remark:palindromic}
Theorem~\ref{main:categorical} uses independent coefficients.
Fraser's Definition 2.6 imposes
\(z_{j;s}=z_{j;d_j-s}\); Definition 7.2 uses that convention,
and Conjecture 8.8 sets all ordinary frozen variables equal to \(1\).
Consequently its literal coefficient ring in the exceptional direction
has only \(\lfloor k/2\rfloor\) independent parameters.  Every element
of that upper algebra lies in a field of transcendence degree at most
\[
 (k-1)(e-1)+\lfloor k/2\rfloor.
\]
By the fundamental-generator theorem for the restricted Grothendieck
ring \cite[Section 3.1]{fmroots}, or by the explicit based comparison
in Section~\ref{target:restriction}, the latter is a polynomial ring
in \((k-1)e\) algebraically independent fundamental classes.
For \(k\ge3\) the difference is
\[
 (k-1)e-\bigl((k-1)(e-1)+\lfloor k/2\rfloor\bigr)
 =k-1-\lfloor k/2\rfloor>0.
\]
Thus the literal palindromic version cannot be isomorphic to the
stated Grothendieck ring.  Already \(k=3,e=2\) gives three independent
seed parameters versus four fundamental classes.  Removing the
palindromic relations and reversing the independent string on mutation
changes the coefficient ring.  Fraser's reversal convention in Definition 2.7
allows the corrected formulation used here.  The scalar geometric
coefficients are palindromic, so this issue does not alter
Theorems~\ref{main:inclusions} and~\ref{main:upper}.
\end{remark}

\begin{remark}[The meaning of cluster monomial]\label{remark:coefficients}
The coefficient simples need not be real.  For example in type \(A_2\),
if \(F_1\) is the pullback of the defining representation under quantum
Frobenius, write \(V(\lambda)\) for the classical simple module of
highest weight \(\lambda\), and \(\omega_i\) for the fundamental weights.
Then
\[
 F_1^2=[\operatorname{Fr}^*V(2\omega_1)]+F_2.
\]
Thus adding arbitrary coefficient powers to the cluster-monomial
assertion would make it false.  Ordinary determinants in the retained
\(\GL_k\) model are one-dimensional and may be multiplied or inverted
without this problem.
\end{remark}

\subsection{Structure of the proof}

The geometric argument constructs the initial and all adjacent charts
with their polynomial coefficient rings.  A canonical-form calculation
controls the divisors omitted by these charts, and upper-bound
invariance gives the full upper algebra.  An integral band-matrix
version provides the regular functions used in the categorical argument.

We then use all orbit intersection-cohomology complexes of the cyclic
quiver, including periodic labels.  Strict partial flags construct the
bounded basis and its Miura character map.  Right-adjoint restriction,
completed affine Schur algebras, and the integral double-Hall Hopf
algebra give an actual exact tensor category.  An equivariant polynomial
deformation supplies normalized intertwining maps.  Their head and
socle properties yield a signed-support lemma: a regular virtual class
which is a logarithmic Poisson eigenvector against a real simple
factor has support consisting of strongly commuting simples.

Ordinary determinantial modules give the initial real family.
The first exceptional mutation is proved separately, using its
regularity, a joint Poisson and degree calculation, and the complete
highest Miura word.  The argument proves simplicity of every positive
power and hence reality.  A filtration argument then propagates the
construction through every mutation.  Finally the based
\(\GL_k\)-to-\(\SL_k\) quotient identifies the target category;
in rank three an explicit mutation word recovers Gleitz's precise seed,
and two further mutation blocks reach all fundamental generators.

\section{Cyclic symmetry loci}
\label{sec:geometry}

We retain the ordinary frozen variables as polynomial functions on
the homogeneous coordinate cone, including its frozen boundary.

\subsection{Two local principles}

We use the following form of a standard consequence of Zariski's Main
Theorem.

\begin{lemma}\label{geom:open}
Let $Y\to X$ be a separated, quasi-finite, birational morphism of integral
Noetherian schemes, with $X$ normal.  It is an open immersion.  Suppose in
addition that $X$ and $Y$ are affine and $X$ is factorial.  The open
immersion is an isomorphism if their coordinate rings have the same units.
It is also an isomorphism if, for some nonzero
$P\in\Gamma(X,\mathcal O_X)$, its image contains $D(P)$ and meets
every height-one component of $V(P)$.
\end{lemma}

\begin{proof}
Zariski's Main Theorem factors the morphism as an open immersion into a
finite scheme over $X$.  Replace that finite scheme by the reduced
closure of the integral scheme $Y$.  The resulting finite scheme is
integral and birational over $X$.  On an affine open of $X$, its ring is
an integral extension of $\mathcal O(X)$ contained in the common
function field, so normality forces equality.  This proves the first
assertion.  In the first additional situation,
a missing prime divisor has an irreducible equation $g$ in the factorial
coordinate ring of $X$.  Its restriction would be a unit on $Y$, although
$g$ is not a unit on $X$.  Thus no prime divisor is missing.  In the second
situation a missing prime divisor must divide $P$, and meeting that divisor
contradicts its absence: a nonempty open subset of an irreducible divisor
contains its generic point.  In either case the complement has codimension
at least two.  A normal affine domain is the intersection of its local
rings at height-one primes inside its fraction field.  Hence restriction
identifies the two coordinate rings.  Affineness now proves that the open
immersion is an isomorphism.  This argument applies over $\Z$ as well;
in particular, it detects a missing vertical prime divisor.
\end{proof}

Here and below a divisor is reduced when each of its height-one
multiplicities is one.

\begin{lemma}\label{geom:jacobian}
Let $R$ be a connected graded normal $\C$-domain of dimension $d\ge2$ whose
punctured cone is smooth.  Suppose that it has a nowhere-zero top form
$\omega$ of scaling degree $\kappa$.  Let $x_1,\ldots,x_d$ be independent
degree-one functions, and put $N=d-\kappa$.  Assume that their divisors
are reduced and have no pairwise common component.  For $1\le i\le N$,
suppose that
\[
 x_i y_i=P_i(x_j:j\ne i),\qquad y_i\in R,
\]
and that at every generic component of $x_i=0$, one of the partial
derivatives of $P_i$ is a unit.  Then
\begin{equation}\label{eq:geom-jacobian-principle}
 dx_1\wedge\cdots\wedge dx_d
   =c\Bigl(\prod_{i=1}^N x_i\Bigr)\omega,
 \qquad c\in\C^\times.
\end{equation}
Moreover $x_i$ and $y_i$ have no common divisor component.
\end{lemma}

\begin{proof}
Write the left side as $J\omega$.  The regular function $J$ on the
punctured cone extends to $R$ by normality and has degree $d-\kappa=N$.
At a generic component of $x_i=0$, differentiating the exchange relation
gives a nontrivial relation among the initial differentials.  Consequently
$J$ vanishes there.  Reducedness and the absence of shared components show
that $J/(x_1\cdots x_N)$ has no height-one pole.  It belongs to $R$ and
has degree zero.  Algebraic independence in characteristic zero gives
$J\ne0$, proving \eqref{eq:geom-jacobian-principle}.

Let $v$ be the valuation at a component of $x_i=0$.  Suppose
$v(y_i)=r>0$.  Since $x_i$ is a local parameter, the exchange relation
has the form $P_i=x_i^{r+1}u$ with $u$ a unit.  Replacing a differential
$dx_j$ by $dP_i$, where the corresponding partial derivative is a unit,
changes the full wedge by a unit.  But
\[
 dx_i\wedge dP_i=x_i^{r+1}dx_i\wedge du.
\]
Thus $v(J)\ge r+1\ge2$, contrary to
\eqref{eq:geom-jacobian-principle}.  Therefore $v(y_i)=0$.
\end{proof}

\subsection{The cone and its initial seed}
\label{geom:scalar-seed}

Let $L=\gcd(n,\ell)\ge2$ and $p=n/L\ge k\ge2$.  Set
\begin{equation}\label{eq:geom-scalar-parameters}
 \begin{gathered}
 N=(k-1)(L-1),\qquad d=N+L=k(L-1)+1,\\
 \lambda_a=\exp\!\left(\frac{2\pi i}{p}
                    \left(a-\frac{k-1}{2}\right)\right)
 \quad(0\le a<k).
 \end{gathered}
\end{equation}
The $\lambda_a$ are distinct, their product is one, and their multiset
is invariant under inversion.  The distinguished cyclic symmetry component
selects a line in each of these $k$ eigenspaces, all of dimension $L$.
Its homogeneous coordinate ring is therefore the Segre cone ring
\begin{equation}\label{eq:geom-segre}
 \begin{gathered}
 R=S^H=\bigoplus_{r\ge0}S_{(r,\ldots,r)},\qquad
 S=\C[z_{a,s}:0\le a<k, 1\le s\le L],\\
 H=\{(t_a)\in(\C^\times)^k:\prod_a t_a=1\}.
 \end{gathered}
\end{equation}
Here $H$ rescales rows.  To see the asserted embedding, the exterior
product of the chosen eigenlines identifies their tensor product with a
linear subspace of the Pl\"ucker space.  Thus the restricted Pl\"ucker
coordinates span the full degree-one part of \eqref{eq:geom-segre}.
In particular $R$ is the homogeneous coordinate ring denoted
$\C[D_n(k,\ell)]$ in the geometric statement.

Define column vectors by
\[
 (v_{s+tL})_a=\lambda_a^t z_{a,s}\qquad(1\le s\le L, t\in\Z).
\]
For a finite ordered index set \(I\) of size \(k\), write
\(\Delta_I=\det(v_i:i\in I)\), with columns in increasing order.
An integer interval \([a,b]\) denotes \(\{a,a+1,\ldots,b\}\),
and is empty if \(a>b\).
For $1\le m\le d$, put
\begin{equation}\label{eq:geom-initial-indices}
 \begin{gathered}
 h_m=\left\lceil\frac{m-1}{L-1}\right\rceil,\qquad
 w_t=1+tL,\\
 I_m=[m,m+h_m-1]\cup\{w_{h_m},\ldots,w_{k-1}\},\\
 x_m=\det(v_i:i\in I_m).
 \end{gathered}
\end{equation}
Empty intervals are omitted and determinants use increasing column
order.  The last $L$ sets are consecutive $k$-subsets; these give the
ordinary frozen variables.  We keep $x_{N+1},\ldots,x_d$ polynomial.

The initial divided exchange columns, in the standard basis
$\mathbf e_1,\ldots,\mathbf e_d$, are
\begin{align}
 b_1&=\mathbf e_2-\mathbf e_{L+1},\label{eq:geom-scalar-columns}\\
 b_m&=\mathbf e_{m+1}+\mathbf e_{m+L-1}
          -\mathbf e_{m-1}-\mathbf e_{m+L}
       &&(2\le m\le\min(L,N)),\notag\\
 b_m&=\mathbf e_{m-L}+\mathbf e_{m+1}+\mathbf e_{m+L-1}
          -\mathbf e_{m-L+1}-\mathbf e_{m-1}-\mathbf e_{m+L}
       &&(L<m\le N).\notag
\end{align}
The actual exchange matrix has column $k b_1$ at vertex $1$ and column
$b_m$ elsewhere.  The degree at vertex $1$ is $k$ and all other degrees
are one.  Its exceptional exchange polynomial is
\begin{equation}\label{eq:geom-scalar-polynomial}
 P_1(U,V)=\prod_{a=0}^{k-1}(U+\lambda_a^{-1}V),
 \qquad U=x_2,\quad V=x_{L+1}.
\end{equation}
It is the symmetric $q$-binomial specialization in Fraser's seed.  All
other exchanges are the binomials specified by
\eqref{eq:geom-scalar-columns}.

The bridge completion in \cite[Theorem 7.5 and Lemma 6.10]{fraser}
gives
\begin{equation}\label{eq:geom-initial-laurent}
 \C[x_1,\ldots,x_d]\subseteq R
       \subseteq\C[x_1^{\pm1},\ldots,x_d^{\pm1}].
\end{equation}
We recall precisely which assertion is used.  Completing the bridge
collection to a Grassmannian cluster gives a Laurent expression for
every Pl\"ucker coordinate.  On this component each added member becomes
a nonzero scalar multiple of an initial member.  When $p=k$ there are
no added members.  Restricting these Laurent expressions proves the
second inclusion in \eqref{eq:geom-initial-laurent}.  Consequently the
$x_m$ generate $\Frac R$.  Their number is $\dim R=d$, so they are
algebraically independent.

\begin{remark}\label{geom:index-remark}
Formula \eqref{eq:geom-initial-indices} records the global indices given
by the bridge construction.  It also fixes the consecutive frozen
intervals, whose lower endpoints must depend on the index.  The sign in
\eqref{eq:geom-scalar-polynomial} is a plus sign: for example, when
$k=2,p=3$, the polynomial is $U^2+UV+V^2$.  These conventions correct
the corresponding indexing and factorization displays in
\cite[Definition 7.1 and Remark 7.4]{fraser}; they do not alter the
geometric seed defined by its bridge collection.
\end{remark}

\subsection{Initial divisors and their neighbors}

\begin{lemma}\label{geom:scalar-primes}
The ring $R$ is normal and its punctured cone is smooth.  The divisors
of the $x_m$ are reduced and have no pairwise common component.
For $m\ge2$, $x_m$ is prime in $R$.  The divisor of $x_1$ has $k$
distinct components.
\end{lemma}

\begin{proof}
The quotient of $\prod_a(\mathbb A^L\setminus\{0\})$ by $H$ is the
punctured cone and is a principal torus bundle.  This proves smoothness.
An element of $\Frac R$ integral over $R$ is integral over $S$, belongs
to the integrally closed ring $S$, and is $H$-invariant.  It therefore
belongs to $R$, proving normality.

Group the columns of $x_m$ by their residues modulo $L$.  In each group
the exponents of the $\lambda_a$ are consecutive.  To check the only
possible join, let $h=h_m$.  The interval part ends before $1+hL$,
and its residue-$1$ powers end at $h-1$ whenever present; the tail
starts with power $h$.  Expansion by residue groups therefore has every
row assignment with the prescribed residue counts.  Each coefficient
is a product of nonzero Vandermonde determinants in subsets of the
distinct $\lambda_a$, multiplied by nonzero powers of them.

For $m\ge2$, at least two residues occur.  Suppose $x_m=fg$ is a
nontrivial factorization in $S$.  The row and residue tori preserve the
polynomial up to character; their connectedness implies that each
irreducible factor is homogeneous for both tori.  Since every row has
degree one, the factors use disjoint nonempty subsets of rows.  Choose
one row in each subset and two active residues.  Full assignment support
contains two monomials obtained by swapping these residues on the
chosen rows.  They give different residue degrees in the first factor,
a contradiction.  Disjoint row-variable sets make cancellation between
the two factors impossible.  Thus $x_m$ is irreducible in $S$.  Since
it is invariant, $(x_m)S\cap R=(x_m)R$: if $x_mg$ is invariant, so
is $g$.  Hence it is prime in $R$.

The remaining determinant is
\begin{equation}\label{eq:geom-q-cox}
 x_1=c\prod_{a=0}^{k-1}z_{a,1},\qquad c\in\C^\times.
\end{equation}
No other $x_m$ has any of these row factors.  Independence excludes
association of two different initial variables.  The omitted row-zero
sets have codimension $L\ge2$, and the torus bundle detects both divisor
multiplicities and common components.  Thus the row factors in
\eqref{eq:geom-q-cox} descend to $k$ distinct reduced components, and
all the asserted divisor properties follow.
\end{proof}

\begin{lemma}\label{geom:scalar-neighbors}
Every initial exchange quotient $y_m=P_m/x_m$ belongs to $R$.
\end{lemma}

\begin{proof}
Put $r(t)=t+\lceil t/(L-1)\rceil$.  Substitution in
\eqref{eq:geom-initial-indices} gives
\begin{equation}\label{eq:geom-index-identities}
 I_{m+1}=(I_m\setminus\{m\})\cup\{r(m)\},\qquad
 I_{m-L}+L=(I_m\setminus\{r(m-1)\})\cup\{w_k\};
\end{equation}
the second identity is used only for $m>L$.  At a ceiling jump the
first tail member is exactly the interval member required to preserve
the equality.  In particular $r(L)=L+2$.

In the first ordinary strip,
\[
 P_m=x_{m+1}x_{m+L-1}+x_{m-1}x_{m+L}
 \qquad(2\le m\le\min(L,N)).
\]
Let $K=\{w_1,\ldots,w_{k-2}\}$, $d_0=m-1$, $a=m$,
$e_0=r(m)$ and $c=w_{k-1}$.  After shifting the appropriate entire
column sets by $L$, which does not change their determinants, the
two products become
\[
 \Delta_{Ke_0c}\Delta_{Kd_0a}
       +\Delta_{Kd_0c}\Delta_{Kae_0}
 =\Delta_{Kac}\Delta_{Kd_0e_0}.
\]
This is the rank-two Pl\"ucker relation in the quotient by $K$.
After returning all column sets to increasing order, the first factor
on the right is $x_m$ and the common ordering sign is absorbed in
the other factor.

For $m>L$, the numerator is
\[
 P_m=x_{m-L}x_{m+1}x_{m+L-1}
            +x_{m-L+1}x_{m-1}x_{m+L}.
\]
Set
\[
 \begin{gathered}
 d_0=m-1,\quad a=m,\quad b=r(m-1),\quad e_0=r(m),\\
 c=w_{k-1},\quad f=w_k,\quad K=I_m\setminus\{a,b,c\}.
 \end{gathered}
\]
Their order is $d_0<a<b<e_0<c<f$.  In the quotient by $K$, use
\begin{align}\label{eq:geom-six-vector}
 &\Delta_{acf}\Delta_{be_0c}\Delta_{d_0ab}
       +\Delta_{bcf}\Delta_{d_0ac}\Delta_{abe_0}\notag\\
 &\hspace{1.5cm}=
 \Delta_{abc}\bigl(
       \Delta_{d_0ac}\Delta_{be_0f}
        -\Delta_{d_0af}\Delta_{be_0c}\bigr).
\end{align}
Here is an elementary verification.  On $\Delta_{abc}\ne0$, choose
$a,b,c$ as the coordinate basis.  After division by
$\Delta_{abc}^3$, both sides equal
$f_2(e_0)_1(d_0)_3-f_1(d_0)_2(e_0)_3$.
Polynomiality extends the identity to all six vectors.  Restoring the
common columns $K$ gives the same total sign in every term, since
their complete column multiplicities agree.  Equations
\eqref{eq:geom-index-identities} now identify the left side with $P_m$
and the first right factor with $x_m$.  This proves regularity of all
ordinary quotients.  In the later strips the quotient is generally
quadratic in Pl\"ucker coordinates.

For the special direction write $a_r=z_{r,1}$, $b_r=z_{r,2}$, and
$T=\diag(\lambda_r)$.  Then
\[
 U=\det(b,Ta,\ldots,T^{k-1}a),\qquad
 V=\det(a,b,Ta,\ldots,T^{k-2}a).
\]
The coefficients of $b_r\prod_{s\ne r}a_s$ in these two determinants
have ratio $-\prod_{s\ne r}\lambda_s=-\lambda_r^{-1}$.
Indeed, deleting row $r$ shifts all Vandermonde powers by one and
changes the cofactor sign once.  Hence
\begin{equation}\label{eq:geom-special-cofactor}
 U+\lambda_r^{-1}V=a_r G_r,
\end{equation}
where $G_r$ is independent of the whole $r$th row.  If $s\ne r$, the
polynomial $G_s$ has a term containing $b_r$ but no $a_r$, with
nonzero coefficient proportional to
$\lambda_s^{-1}-\lambda_r^{-1}$.  Therefore
\[
 y_1=c^{-1}\prod_rG_r\in R
\]
and none of the components $a_r=0$ divides $y_1$.  This also covers
$p=k$, when the exceptional polynomial is $U^k+V^k$.
\end{proof}

\subsection{Complete charts and the upper ring}

\begin{proposition}\label{geom:scalar-charts}
The initial chart and every initial adjacent chart are complete:
\begin{align}
 R[(x_1\cdots x_N)^{-1}]
  &=\C[x_{N+1},\ldots,x_d][x_1^{\pm1},\ldots,x_N^{\pm1}],
  \label{eq:geom-scalar-chart}\\
 R[(y_i\prod_{j\ne i, j\le N}x_j)^{-1}]
  &=\C[x_{N+1},\ldots,x_d]
        [y_i^{\pm1},x_j^{\pm1}:j\ne i, j\le N].
  \label{eq:geom-scalar-adjacent}
\end{align}
\end{proposition}

\begin{proof}
Contract $\bigwedge_{a,s}dz_{a,s}$ by the $k-1$ vertical vector fields
$E_a-E_{k-1}$, where $E_a$ is row scaling.  The resulting horizontal
form is $H$-invariant, because its character is $(\prod t_a)^L=1$.
It descends to a nowhere-zero top form $\omega$ on the punctured cone.
Scaling one row effects cone scaling and gives $\omega$ degree $L$.
Thus $d-L=N$.

At a generic component of an ordinary $x_m=0$, the derivative with
respect to $x_{m+L}$ is respectively $x_{m-1}$ or
$x_{m-L+1}x_{m-1}$, a unit.  At a special component, exactly one
factor in \eqref{eq:geom-scalar-polynomial} vanishes, by
\eqref{eq:geom-special-cofactor}; its derivative with respect to $U$
is a unit.  Lemma~\ref{geom:jacobian} applies, and gives both
\eqref{eq:geom-jacobian-principle} and own-neighbor coprimality.

The morphism from the left-hand affine scheme in
\eqref{eq:geom-scalar-chart} to the abstract polynomial/Laurent chart
on the right is birational by \eqref{eq:geom-initial-laurent} and
\'{e}tale by the Jacobian identity.  It is therefore an open immersion.
Compute its units in the Cox localization: they are products of
$x_2,\ldots,x_N$ and the factors $a_r$ of $x_1$, times nonzero
constants.  Invariance under $H$ forces all $a_r$ exponents to agree.
The source unit group is consequently
$\C^\times x_1^\Z\cdots x_N^\Z$, exactly the target unit group.
Lemma~\ref{geom:open} proves \eqref{eq:geom-scalar-chart}.

Replacing $x_i$ by $y_i$ changes the top differential to
\[
 \pm c\,y_i\prod_{j\ne i, j\le N}x_j\,\omega.
\]
The neighboring map is again a birational \'{e}tale open immersion.
Its image contains $D(P_i)$, where the relation recovers $x_i=P_i/y_i$
and the initial chart applies.  For an ordinary exchange, the exponent
difference is primitive: its $x_{i+L}$ coordinate has difference one.
After inverting all coordinates, a unimodular monomial change makes
$P_i$ a unit times $1+z$.  Its endpoint monomials have disjoint
support, so no coordinate factor was removed; $P_i$ is prime in the
actual polynomial-frozen target.  The generic divisor $x_i=0$ meets
this prime, since all other mutables and $y_i$ are units there.
For the special exchange the $k$ prime factors are
$U+\lambda_r^{-1}V$, and the component $a_r=0$ meets precisely its
corresponding factor.  Every possible missing divisor is thus met.
Lemma~\ref{geom:open} proves \eqref{eq:geom-scalar-adjacent}.
\end{proof}

\begin{theorem}\label{geom:scalar}
For the full parameter range $L=\gcd(n,\ell)\ge2$ and $p=n/L\ge k\ge2$,
with polynomial ordinary frozen variables, one has
\[
 \A_n(k,\ell)\subseteq
 \C[D_n(k,\ell)]=\U_n(k,\ell).
\]
\end{theorem}

\begin{proof}
First check the hypotheses for invariance of the finite upper bound.
In the divided extended matrix \eqref{eq:geom-scalar-columns}, rows
$L+1,\ldots,L+N$ give a triangular minor with diagonal $-1$:
column $m$ has lowest possible selected row $m+L$, with coefficient
$-1$.  Thus the actual extended matrix has full column rank.
Matrix mutation preserves this rank, and divisibility of the special
column by $k$ is preserved as well.

In any seed, temporarily invert all extended coordinates.  Every
exchange polynomial has a nondegenerate Newton segment in its
extended column direction.  The Newton polytope of a product is the
Minkowski sum of those of its factors.  A common nonunit factor of
two exchange polynomials would therefore have a positive-dimensional
Newton polytope parallel to both column directions, impossible since
the columns are independent.  A factor with point polytope is a
Laurent unit.  The endpoint coefficients are one and the endpoint
monomials have disjoint support, so passing to the Laurent ring did
not remove a common coordinate factor.  Hence the exchange
polynomials are pairwise coprime in the polynomial-frozen ring at
every seed.

For $p>k$, the $q$-binomial expansion of
\eqref{eq:geom-scalar-polynomial} gives its intermediate coefficients
as
\[
 \prod_{j=1}^s
       \frac{\sin((k+1-j)\pi/p)}{\sin(j\pi/p)}>0
       \qquad(1\le s<k).
\]
Apply the rank-two proof of
\cite[Theorem 4.1 and Lemma 4.2]{gsv1} directly to these specialized
exchange polynomials.  The endpoint monomials remain nonzero, and
the two-step mutation identities, polynomial in the coefficient
entries, survive their evaluation.  Pairwise coprimality holds at
every specialized seed by the preceding paragraph.  The local proof
temporarily introduces monomial denominators in frozen and unchanged
mutable coordinates.  Each such monomial is coprime to the new
exchange polynomial, so the divisibility obtained in the localized
ring descends to the polynomial-frozen ring by unique factorization.
This proves upper-bound invariance in the specified scalar ring.
If $p=k$, the exceptional exchange has only its
two endpoint terms and the pattern is its ordinary right companion.
The ordinary upper-bound argument gives the same conclusion.  Thus
the upper algebra is the intersection of the initial chart and its
$N$ adjacent chart rings.

Proposition~\ref{geom:scalar-charts} puts $R$ in that intersection.
Conversely, let $f$ belong to the intersection and let $\mathfrak p$
be a height-one prime of $R$.  If no initial mutable lies in
$\mathfrak p$, the initial chart makes $f$ regular there.  Otherwise
exactly one does, by Lemma~\ref{geom:scalar-primes}, and its own
neighbor is a unit by Lemma~\ref{geom:jacobian}.  The corresponding
adjacent chart again makes $f$ regular.  Normality gives $f\in R$.
Finally the generalized Laurent phenomenon \cite{cs,gsv1} gives
$\A_n(k,\ell)\subseteq\U_n(k,\ell)=R$.
\end{proof}

\section{Periodic bands and integral coordinates}
\label{sec:integral-bands}

We now replace the fixed characteristic coefficients by independent
variables.  The resulting integral model will also supply the exact
charts needed for the representation-theoretic argument.

\subsection{The band, its core, and vector monodromy}

Fix $k,e\ge2$ and put $N=(k-1)(e-1)$.  All second indices below are
periodic modulo $e$.  Work in
\begin{equation}\label{eq:geom-band-ring}
 R_{\Z}=\Z[D_h^{\pm1},a_{j,h}:1\le j<k, h\in\Z/e\Z].
\end{equation}
Set $a_{0,h}=1$, $a_{k,h}=D_h$, and $a_{j,h}=0$ outside $0\le j\le k$.
The infinite band has entry $a_{c-r,r}$ in row $r$, column $c$.
Its finite core uses rows and columns
\begin{equation}\label{eq:geom-core}
 R_j=j+\left\lceil\frac{j}{e-1}\right\rceil,\qquad
 C_j=k+j\qquad(1\le j\le N).
\end{equation}
Let $x_m$ be the trailing principal minor on positions $m,\ldots,N$,
and put $x_m=1$ for $m>N$.  The rows in \eqref{eq:geom-core} avoid
residue $1$.  Hence every $x_m$ is independent of all phase-$1$
entries, including $D_1$.

Take $w_1,\ldots,w_k$ to be the standard frame and extend it by
\begin{equation}\label{eq:geom-vector-recurrence}
 w_c=\sum_{i=1}^k(-1)^{i-1}a_{i,c-i}w_{c-i}.
\end{equation}
Because the $D_h$ are units this defines vectors in both directions.
For $f_r=\det(w_r,\ldots,w_{r+k-1})$, expansion using the last
recurrence coefficient gives
\begin{equation}\label{eq:geom-consecutive-frames}
 f_1=1,\qquad f_{r+1}=D_r f_r.
\end{equation}
Thus every consecutive frame is invertible.  Periodicity defines a
unique invertible monodromy $M$ by $w_{r+e}=Mw_r$.
Define its characteristic coefficients by
\(\det(tI-M)=\sum_{s=0}^k(-1)^s e_s(M)t^{k-s}\).  Write
\begin{equation}\label{eq:geom-characteristic}
 \Delta=\prod_hD_h=\det M,\qquad
 F_s=e_s(M)\quad(1\le s<k),\qquad F_0=1,\quad F_k=\Delta.
\end{equation}

\begin{lemma}\label{geom:complementary}
Using \eqref{eq:geom-initial-indices} with $L=e$, put
$\Pi_m=\det(w_i:i\in I_m)$.  Then
\begin{equation}\label{eq:geom-core-plucker}
 x_m=\Pi_m/f_m,\qquad
 a_{i,r}=
 \frac{\det(w_j:j\in[r+i-k,r+i]\setminus\{r\})}{f_{r+i-k}}.
\end{equation}
\end{lemma}

\begin{proof}
On the finite row interval $m,\ldots,k+N$, form the relation matrix
with columns $c=k+m,\ldots,k+N$ and entries
$(-1)^{c-r}a_{c-r,r}$.  These columns are relations among the $w_r$
by \eqref{eq:geom-vector-recurrence}.  The square block in rows equal
to the column indices is unit upper triangular; the complementary
$k$ rows are the frame $m,\ldots,m+k-1$.  Complementary minors of
the relation matrix and vector matrix therefore differ by the factor
$f_m$.  The complement of rows $R_m,\ldots,R_N$ is exactly $I_m$.
The sign in the band minor is
$(-1)^{\sum_{j=m}^N C_j-\sum_{j=m}^N R_j}$, and the complementary-minor
sign is the same, so they cancel.  This proves the first identity.
For the second identity, solve for the omitted coefficient of $w_r$
in its recurrence frame.  The recurrence sign $(-1)^{i-1}$ is canceled
by the $i-1$ swaps moving that vector to the omitted position.
\end{proof}

\subsection{Universal initial exchanges}

The rank-two and rank-three identities used in
Lemma~\ref{geom:scalar-neighbors}, applied to
\eqref{eq:geom-core-plucker}, give
\begin{align}
 x_m y_m&=D_m x_{m+1}x_{m+e-1}+x_{m-1}x_{m+e}
   &&(2\le m\le\min(e,N)),\label{eq:geom-gl-first-strip}\\
 x_m y_m&=x_{m-e}x_{m+1}x_{m+e-1}
             +x_{m-e+1}x_{m-1}x_{m+e}
   &&(e<m\le N).\label{eq:geom-gl-later-strip}
\end{align}
They are identities in $R_{\Z}$, with $y_m\in R_{\Z}$.  To verify
the coefficient in the first strip, the frame ratio is
\[
 \frac{f_{m+1}f_{m+e-1}}{f_{m-1}f_{m+e}}
 =\frac{D_{m-1}D_m}{D_{m+e-1}}=D_m;
\]
the second-strip ratio is one.  A shift of an entire column set by
$e$ contributes $\Delta$, with the same total shift in both full
terms.  Thus the determinant identities introduce only the units
already present in \eqref{eq:geom-band-ring}.

For the exceptional exchange put
\begin{equation}\label{eq:geom-special-notation}
 Q=x_1,\quad U=x_2,\quad B=x_{e+1},\quad
 D_* =\Delta/D_1,\quad V=BD_*.
\end{equation}
The following explicit identity constructs its quotient before any
cluster-algebra argument is applied.

\begin{lemma}\label{geom:krylov}
There is an element $\phi\in R_{\Z}$ such that
\begin{equation}\label{eq:geom-universal-special}
 Q\phi=\sum_{s=0}^kF_sU^sV^{k-s}.
\end{equation}
More precisely, set $u=w_1$, $v=M^{-1}w_2$ and
\[
 K=[u,Mu,\ldots,M^{k-1}u],\quad
 K_1=[v,u,Mu,\ldots,M^{k-2}u],\quad
 K_2=[Mv,u,Mu,\ldots,M^{k-2}u].
\]
If $w$ is the last row of $\operatorname{adj}K_1$ and $K^*$ has
rows $w,wM,\ldots,wM^{k-1}$, then
\[
 \phi=(-1)^{k(k-1)/2}D_*^k\det K^*.
\]
\end{lemma}

\begin{proof}
The complementary-minor identities give
\[
 \det K=Q,\qquad \det K_1=D_*^{-1}U,\qquad
 \det K_2=-D_*^{-1}V.
\]
We spell out the polynomial identity behind the calculation
\cite[Proposition 3.6]{gsv2}.  For a diagonal matrix with distinct
eigenvalues $\lambda_j$, write $d_1=\det K_1$, $d_2=\det K_2$.
Cofactor expansion gives
\[
 \lambda_jd_1-d_2
   =u_jw_j\prod_{i\ne j}(\lambda_j-\lambda_i).
\]
Multiplying over $j$, the product of the difference factors is
$(-1)^{k(k-1)/2}$ times the squared Vandermonde.  The other factors
are the row and column factors of $\det K\det K^*$, giving
\[
 \prod_j(\lambda_jd_1-d_2)
   =(-1)^{k(k-1)/2}\det K\det K^*.
\]
Under $(M,u,v)\mapsto(gMg^{-1},gu,gv)$, both $d_i$ and
$\det K$ acquire the factor $\det g$, while
$w\mapsto(\det g)wg^{-1}$ and
$\det K^*\mapsto(\det g)^{k-1}\det K^*$.
Both sides of the identity therefore acquire the same factor
$(\det g)^k$.  Diagonalization proves it for every simple-spectrum
matrix.  This locus is dense, and both sides are polynomials in the
entries of $M,u,v$, so the identity holds for every matrix, including
repeated spectra.  Substituting the
displayed $d_1,d_2$ gives \eqref{eq:geom-universal-special}.
The adjugate formula expresses $\phi$ as a polynomial in the
band entries and inverse determinants.  Since the identity has integer coefficients after these
units are cleared, it holds over $\Z$.
\end{proof}

\subsection{The missing phase}

Let $R_{0,\Z}$ be the ring obtained from $R_{\Z}$ by omitting
$a_{1,1},\ldots,a_{k-1,1}$, but retaining every $D_h$.

\begin{lemma}\label{geom:missing-phase}
The $F_s$ are affine-linear simultaneously in the omitted variables and
\begin{equation}\label{eq:geom-missing-jacobian}
 \det\frac{\partial(F_1,\ldots,F_{k-1})}
               {\partial(a_{1,1},\ldots,a_{k-1,1})}=\pm Q.
\end{equation}
In particular
\begin{equation}\label{eq:geom-missing-chart}
 R_{\Z}[Q^{-1}]
       =R_{0,\Z}[Q^{-1}][F_1,\ldots,F_{k-1}].
\end{equation}
\end{lemma}

\begin{proof}
Let $C_r$ be the companion matrix with subdiagonal entries one and
top row
\[
 D_r^{-1}(a_{k-1,r},-a_{k-2,r},\ldots,
                   (-1)^{k-2}a_{1,r},(-1)^{k-1}).
\]
Its determinant is $D_r^{-1}$.  Put
$T_0=C_e\cdots C_1$, $H_r=C_{r-1}\cdots C_1$,
$b_{r,j}=H_r^{-1}\mathbf e_j$, and $u_r=b_{r,k}$.
The columns of the companion inverse give
\begin{align*}
 b_{r+1,j}&=b_{r,j-1}+(-1)^{j-k}a_{k-j+1,r}u_r
                         &&(2\le j\le k),\\
 b_{r+1,1}&=(-1)^{k-1}D_ru_r.
\end{align*}
Eliminating these columns gives exactly
\eqref{eq:geom-vector-recurrence} for $u_r$.  Their first frame is
anti-triangular, with anti-diagonal entries one, and determinant
$\epsilon_k=(-1)^{k(k-1)/2}$.  Periodicity gives
$H_{r+e}=H_rT_0$ and $u_{r+e}=T_0^{-1}u_r$.  Thus $M$ is conjugate
to $T_0^{-1}$ and
\begin{equation}\label{eq:geom-reverse-characteristic}
 M\sim T_0^{-1},\qquad
 F_s=\Delta e_{k-s}(T_0)\qquad(1\le s<k).
\end{equation}

Write $T_0=Q_0C_1$ with $Q_0=C_e\cdots C_2$ and let
$u=Q_0\mathbf e_1$.  Varying the missing entries changes $T_0$ by
a matrix $uv^t$.  Its characteristic polynomial is affine-linear
in $v$, by the adjugate formula for a rank-one perturbation.  The last
fixed top-row entry of $C_1$ is $c=(-1)^{k-1}D_1^{-1}$, so
$T_0\mathbf e_k=cu$.  The derivatives with respect to the first
$k-1$ top-row entries are the first $k-1$ coordinates of the
coefficient vectors of $\operatorname{adj}(zI-T_0)u$.  These vectors
are triangular linear combinations, with diagonal signs, of
$u,T_0u,\ldots,T_0^{k-2}u$.  Appending $\mathbf e_k$ gives determinant
\[
 \pm c^{-(k-1)}
       \det[\mathbf e_k,T_0\mathbf e_k,\ldots,T_0^{k-1}\mathbf e_k].
\]
Changing the top-row entries back to the $a_{j,1}$ contributes
$D_1^{-(k-1)}$ and a sign, canceling the powers of $D_1$.

Let $K_-$ have columns
$\mathbf e_k,T_0^{-1}\mathbf e_k,\ldots,T_0^{-(k-1)}\mathbf e_k$.
By \eqref{eq:geom-core-plucker} in the $u$-frame,
$\det K_-=\epsilon_k Q$.  Multiplying all columns by $T_0^{k-1}$
and reversing their order gives
\[
 \det[\mathbf e_k,T_0\mathbf e_k,\ldots,T_0^{k-1}\mathbf e_k]
   =\epsilon_k\Delta^{-(k-1)}\det K_-=\Delta^{-(k-1)}Q.
\]
The $k-1$ factors $\Delta$ in
\eqref{eq:geom-reverse-characteristic} cancel these powers.  This
proves \eqref{eq:geom-missing-jacobian} with coefficient $\pm1$.  Since the map is affine-linear, Cramer's rule proves
\eqref{eq:geom-missing-chart} over $\Z$.
\end{proof}

\subsection{The initial complex chart}

Set
\[
 A_{\Z}=\Z[D_h^{\pm1},F_1,\ldots,F_{k-1}].
\]
For a field $K$ write $R_K=R_{\Z}\otimes_{\Z}K$ and
$A_K=A_{\Z}\otimes_{\Z}K$.
The next argument proves, in particular, that these displayed
coefficient functions are algebraically independent.

\begin{lemma}\label{geom:complex-chart}
One has
\begin{equation}\label{eq:geom-complex-chart}
 R_{\C}[(x_1\cdots x_N)^{-1}]
     =A_{\C}[x_1^{\pm1},\ldots,x_N^{\pm1}].
\end{equation}
The same equality holds over $\Q$.
\end{lemma}

\begin{proof}
Choose the distinct scalar spectrum of
\eqref{eq:geom-scalar-parameters} with $p=k+1$, now with period $e$.
Multiplying all eigenvalues by a nonzero scalar $\zeta$ multiplies
every determinant with index set $I$ by
$\zeta^{\sum_{i\in I}\lfloor(i-1)/e\rfloor}$.
The ordinary determinant identities have the same total exponent
in both full terms.  The exceptional identity rescales by the
corresponding determinant units.  Thus the complete scalar initial
and adjacent charts remain valid for this scaled spectrum.

Fix any nonzero determinant tuple $(d_h)$ and choose
$\zeta^k=\prod_hd_h$.  In the scaled scalar cone impose the $e$
consecutive frozen values
\begin{equation}\label{eq:geom-frame-slice}
 f_m=\prod_{r=1}^{m-1}d_r\qquad(N+1\le m\le N+e).
\end{equation}
Since $f_{r+e}=(\prod d_h)f_r$, these are equivalent to $f_1=1$
and the ratios $f_{r+1}/f_r=d_r$.

This scalar slice is in bijection with the entire band fiber having
the chosen simple monodromy spectrum and determinant tuple, including
its points with $Q=0$.  Indeed, from a band point reconstruct the
vectors by \eqref{eq:geom-vector-recurrence} and diagonalize its
monodromy in a determinant-one eigenbasis.  Such a basis exists by
rescaling one eigenvector.  Its ambiguity is exactly $H$.  None of
its spectral rows is zero, since a consecutive frame is invertible.
Conversely, the slice has every consecutive frame invertible, and
\eqref{eq:geom-core-plucker} recovers its band coefficients.
Periodicity of the vectors makes those coefficients periodic.  These
two constructions are inverse.

Quotienting the complete scalar initial chart by
\eqref{eq:geom-frame-slice} gives an arbitrary mutable torus.
The factors $f_m$ in \eqref{eq:geom-core-plucker} are nonzero fixed
numbers.  For the fixed tuple $(d_h)$, Lemma~\ref{geom:missing-phase}
identifies every prescribed-characteristic fiber on $Q\ne0$ with
the same omitted-phase open, independently of the prescribed
characteristic values.  It follows that
\[
 \Spec R_{0,\C}[(x_1\cdots x_N)^{-1}]
     \longrightarrow\Spec\C[D_h^{\pm1},x_i^{\pm1}]
\]
is bijective on complex closed points.  This finite-type map is
quasi-finite: a positive-dimensional fiber would specialize to one
over a closed point.  It is dominant, and its generic degree is one,
since in characteristic zero a larger separable degree gives
several closed preimages over a nonempty open subset.  The target is
a normal torus, so Lemma~\ref{geom:open} first makes the map an open
immersion and surjectivity makes it an isomorphism.  Combining with
\eqref{eq:geom-missing-chart} proves
\eqref{eq:geom-complex-chart}.  The root $\zeta$ was chosen separately on each fiber.  Faithful
flatness of $\C/\Q$ descends the equality to $\Q$.
\end{proof}

\subsection{Prime divisors and the integral Jacobian}

\begin{proposition}\label{geom:integral-star}
The initial and initial adjacent charts satisfy
\begin{align}
 R_{\Z}[(x_1\cdots x_N)^{-1}]
   &=A_{\Z}[x_1^{\pm1},\ldots,x_N^{\pm1}],
        \label{eq:geom-integral-initial}\\
 R_{\Z}[(y_i\prod_{j\ne i}x_j)^{-1}]
   &=A_{\Z}[y_i^{\pm1},x_j^{\pm1}:j\ne i],
        \label{eq:geom-integral-adjacent}
\end{align}
where $y_1=\phi$.  The $x_i$ are distinct prime elements of $R_{\Z}$,
remain prime over $\C$, and are coprime to their own neighbors.
\end{proposition}

\begin{proof}
Assume first $N>1$.  Let $m$ be the number of distinct irreducible
factors of $x_1\cdots x_N$ in the UFD $R_{\C}$.  The unit ranks
on the two sides of \eqref{eq:geom-complex-chart}, modulo
$\C^\times$, are $e+m$ and $e+N$.  Hence $m=N$.

For each $i$, a complete neighboring scalar chart with the scaled
simple spectrum supplies a point
\begin{equation}\label{eq:geom-private-point}
 x_i=0,\qquad x_j\ne0 (j\ne i),\qquad y_i\ne0.
\end{equation}
For an ordinary direction the principal column is nonzero: in the
first strip $x_{i-1}$ occurs with nonzero difference, and in the
later strip $x_{i-e}$ does.  After fixing the frozen values the
exchange binomial therefore has a zero in the remaining complex
torus.  Set $y_i=1$.  For the special direction $U/V$ is a
nonconstant mutable Laurent monomial when $N>1$, and its polynomial
has nonzero endpoints, so it has a nonzero complex root.  The whole
fiber correspondence in Lemma~\ref{geom:complex-chart} transfers
these points to the band, even for $Q=0$.

A prime factor of $x_i$ vanishing at \eqref{eq:geom-private-point}
divides neither any other $x_j$ nor $y_i$.  These $N$ private factors
are distinct.  Since there are only $N$ factors altogether, each
$x_i$ is a unit times a power of its own factor.  Equality of the
exact unit groups in \eqref{eq:geom-complex-chart} forces this power
to be one: the private factor becomes a unit in the localization,
and its valuation one must be an integer combination of the
valuations of the $x_j$.  This proves the complex prime assertions.

Order the omitted-phase middle variables by the core diagonal:
\begin{equation}\label{eq:geom-diagonal-variables}
 t_u=a_{k-a,r+1}\quad\text{if }u=(a-1)(e-1)+r,\quad
 1\le r\le e-1.
\end{equation}
A middle entry at core position $(u,v)$ has index
$t_{eu-(e-1)v}$.  Give $t_j$ weight $C-j^2$ for $C>N^3$,
and determinant units weight zero.  A determinant term with fewer
middle entries loses a whole $C$, more than any possible gain in
the square terms.  For a permutation $\sigma$ of a trailing block,
\begin{align*}
 \sum_u(eu-(e-1)\sigma(u))^2
  &=(e^2+(e-1)^2)\sum_u u^2
       -2e(e-1)\sum_u u\sigma(u).
\end{align*}
Strict rearrangement makes the identity permutation the unique
minimum.  Thus
\begin{equation}\label{eq:geom-leading-minors}
 \operatorname{in}(x_m)=t_m\cdots t_N
 \quad\text{with coefficient }1.
\end{equation}
In particular all $x_m$ are primitive over $\Z$, so Gauss's lemma
gives the integral prime assertions.

Let $J_0=\det(\partial x_i/\partial t_j)$, with determinant variables
held fixed.  Differentiating an ordinary exchange at the generic
prime $x_i=0$, for $i\ge2$, gives a nontrivial relation among the
$dx_j$: its nonzero principal column supplies a unit derivative.
Thus $x_i\mid J_0$.  The ordinary degree bound is
\[
 \deg J_0\le\sum_{m=1}^N(N-m)
   =\frac{N(N-1)}2
   =\deg\prod_{i=2}^N x_i.
\]
Consequently $J_0=c(D)\prod_{i=2}^Nx_i$.  Differentiating a term
subtracts the weight of the column variable; every term in a full
Jacobian determinant subtracts the same total.  Hence its leading
part is the Jacobian of the leading monomials in
\eqref{eq:geom-leading-minors}.  This is upper triangular with
coefficient-one diagonal, giving $c(D)=\pm1$.
In the next determinant, \(a=(a_{j,h})_{1\le j<k,\,0\le h<e}\)
is ordered lexicographically and \(D=(D_0,\ldots,D_{e-1})\).
Together with
\eqref{eq:geom-missing-jacobian}, the block-triangular full Jacobian is
\begin{equation}\label{eq:geom-integral-jacobian}
 \det\frac{\partial(x_1,\ldots,x_N,F_1,\ldots,F_{k-1},D)}
               {\partial(a,D)}=\pm\prod_{i=1}^Nx_i.
\end{equation}

The integral initial chart map is therefore \'{e}tale over $\Z$ and
birational by Lemma~\ref{geom:complex-chart}.  Its source and target
unit groups are both $\{\pm D^\alpha x^\beta\}$.  Lemma~\ref{geom:open}
proves \eqref{eq:geom-integral-initial}, including all vertical
divisors.  The neighboring full Jacobian is
$\pm y_i\prod_{j\ne i}x_j$, so that map is likewise a birational
\'{e}tale open immersion whose image contains $D(P_i)$.  In the
special target $P_1$ is prime because it is linear in the independent
polynomial variable $F_1$, with Laurent-unit coefficient
$UV^{k-1}$.  A first-strip ordinary binomial has determinant exponent
difference one at $D_i$; a later-strip binomial has mutable exponent
difference one at $x_{i-e}$.  Both are prime by a unimodular Laurent
change.  The old private divisor meets this exchange divisor.
Lemma~\ref{geom:open} proves \eqref{eq:geom-integral-adjacent}.

If $N=1$, then $k=e=2$.  With $a=a_{1,2}$ and $b=a_{1,1}$ one has
\begin{equation}\label{eq:geom-rank-one}
 M=\begin{pmatrix}-D_1&-bD_1\\ a&ab-D_2\end{pmatrix},\quad
 F_1=ab-D_1-D_2,\quad Q=a,\quad\phi=D_2b,
\end{equation}
and $a(D_2b)=D_2^2+D_2F_1+D_1D_2$.
The initial and neighboring chart equalities follow by solving for
$b$ and $a$, respectively.  The two elements $a,b$ are distinct
primes and the Jacobian constant is one, proving all the assertions
in this case also.
\end{proof}

\section{All mutation charts and determinant-one specialization}
\label{sec:all-charts}

\subsection{A normalized auxiliary coefficient string}
\label{geom:gl-seed}

Adjoin a formal unit $T$ with $T^k=\Delta$ and put $G_s=T^{-s}F_s$.
Eliminating $D_1$ gives polynomial/Laurent rings
\begin{equation}\label{eq:geom-root-rings}
 R'=\Z[T^{\pm1},D_{h\ne1}^{\pm1},a_{j,h}],\qquad
 A'=\Z[T^{\pm1},D_{h\ne1}^{\pm1},G_1,\ldots,G_{k-1}].
\end{equation}
The special exchange becomes
\begin{equation}\label{eq:geom-normalized-special}
 Q\phi=\sum_{s=0}^kG_s(TU)^sV^{k-s},\qquad G_0=G_k=1.
\end{equation}
The $G_s$ are independent polynomial coefficients; their string is
reversed when vertex $1$ is mutated.  The divided extended columns
are
\begin{align}
 b_1&=\mathbf e_2-\mathbf e_{e+1}
        -\sum_{h\ne1}\mathbf e_{D_h}+\mathbf e_T,
            \label{eq:geom-root-columns}\\
 b_m&=\mathbf e_{m+1}+\mathbf e_{m+e-1}
       -\mathbf e_{m-1}-\mathbf e_{m+e}+\mathbf e_{D_m}
       &&(2\le m\le\min(e,N)),\notag\\
 b_m&=\mathbf e_{m-e}+\mathbf e_{m+1}+\mathbf e_{m+e-1}
       -\mathbf e_{m-e+1}-\mathbf e_{m-1}-\mathbf e_{m+e}
       &&(e<m\le N).\notag
\end{align}
Out-of-range mutable rows are zero.  The $D_1$ row is zero and may
be omitted.  As before, the actual first column is $k b_1$.

The $T$ row supplies a pivot in column $1$.  The rows
$D_2,\ldots,D_{\min(e,N)}$ supply the next pivots.  The remaining
pivots occur in mutable row $r$, column $r+e$, with coefficient one
for $1\le r\le N-e$.  These give a unit triangular minor.  This
description also covers $e=2$: repeated arrows affect other entries
but not the pivots.  The extended matrix has full column rank at
every seed.

At any seed, invert the mutable, determinant, and root coordinates,
while retaining $G_1,\ldots,G_{k-1}$ polynomial.  The special exchange
polynomial is prime, being linear in $G_1$ (or its reversed position)
with a Laurent-unit coefficient.  No ordinary exchange contains a
$G_s$, so it cannot share this factor.  Two ordinary exchanges have
independent Newton-segment directions and are coprime by the argument
used in Theorem~\ref{geom:scalar}.  Endpoint coefficients one exclude
coordinate factors.  The finite upper bound is therefore invariant
over $\Q$, by \cite[Theorem 4.1]{gsv1}.

Base change of Proposition~\ref{geom:integral-star} gives the initial
star of charts over $A'$.  The initial $x_i$ remain prime: each is
independent of $D_1$, and eliminating $D_1$ simply adjoins the
independent Laurent variable $T$ to its coefficient ring.  Their
own-neighbor coprimality also persists.  The height-one argument
therefore yields
\begin{equation}\label{eq:geom-rational-root-upper}
 \U'_{\Q}=R'_{\Q}.
\end{equation}
The ground ring remains polynomial in the $G_s$.

\subsection{Arithmetic of arbitrary mutation words}

The integral Laurent phenomenon places every mutated variable in
each ring of the initial star over $A'$.  The intersection of that
finite star is $R'$: every initial mutable prime is covered by its
neighboring chart and every other height-one prime by the initial
chart.  This includes integer primes, since the minors have the
coefficient-one leading terms \eqref{eq:geom-leading-minors}.
Consequently all mutated variables are regular in $R'$.

Reduce the initial chart modulo any integer prime $q$.  It is still
the Laurent polynomial ring
\[
 A'_q[x_1^{\pm1},\ldots,x_N^{\pm1}],\qquad
 A'_q=\mathbb F_q[T^{\pm1},D_{h\ne1}^{\pm1},G_1,\ldots,G_{k-1}],
\]
inside the domain $R'_q$.  Inductively, every mutation is a nonzero
birational substitution over $\Frac A'_q$.  An ordinary exchange
has two distinct extended Laurent monomials, since its column is
nonzero.  Exponent differences divisible by $q$ still define
different monomials in characteristic $q$.  A special exchange is
nonzero because of its independent $G_1$ term.  The numerator is
independent of the replaced variable, so the same exchange equation
gives the inverse substitution.  It follows that every seed is
algebraically independent over $\Frac A'_q$, for every prime $q$.

\begin{lemma}\label{geom:denominators}
Let
$C_{\Z}=\Z[u_1^{\pm1},\ldots,u_r^{\pm1},c_1,\ldots,c_s]$
embed in a torsion-free domain $S_{\Z}$.  For every integer prime $q$
put $C_q=C_{\Z}/qC_{\Z}$ and $S_q=S_{\Z}/qS_{\Z}$.
Write $C_{\Q}=C_{\Z}\otimes_{\Z}\Q$.
Suppose that $S_q$ is a domain, the induced reduction map
$C_q\to S_q$ is injective, and
$y_1,\ldots,y_N\in S_{\Z}$ remain algebraically independent over
$\Frac C_q$ modulo every such $q$.  Then
\[
 S_{\Z}\cap C_{\Q}[y_1^{\pm1},\ldots,y_N^{\pm1}]
       \subseteq C_{\Z}[y_1^{\pm1},\ldots,y_N^{\pm1}].
\]
\end{lemma}

\begin{proof}
Let \(a\) belong to the intersection on the left.
Collect its finite Laurent expansion in $y$ and expand its coefficients
in the monomial basis of $C_{\Z}$.  Let $m$ be their least positive
common integer denominator.  If $q\mid m$, at least one coefficient
of the numerator is nonzero modulo $q$.  Clearing negative mutable
powers gives $ma\,y^\beta=P(y)$, with
$P\in C_{\Z}[Y_1,\ldots,Y_N]$ and $\overline P\ne0$ modulo $q$.
The left side becomes zero, whereas the right side cannot vanish by
algebraic independence.  Thus $m=1$.
\end{proof}

For a finite mutation word $t$, denote its mutable variables by
$y_{1,t},\ldots,y_{N,t}$.  Equation
\eqref{eq:geom-rational-root-upper} puts every element of $R'$
in the corresponding rational chart.  Lemma~\ref{geom:denominators}
removes its integer denominators.  Since all the $y_{i,t}$ are
regular, the reverse inclusion also holds, giving
\begin{equation}\label{eq:geom-root-all-charts}
 R'[(\prod_i y_{i,t})^{-1}]
       =A'[y_{1,t}^{\pm1},\ldots,y_{N,t}^{\pm1}]
 \qquad\text{for every finite }t.
\end{equation}
Throughout these chart identities the variables $G_s$ remain polynomial
coefficients.

\subsection{Descent without dividing by the rank}

The \emph{retained-determinant pattern} consists of the variables
$y_{i,t}$ obtained from the normalized root seed with
$G_s=T^{-s}F_s$ and $T^k=\Delta$, keeping every $D_h$ invertible.
Inside the common fraction field of $R'$ put
\[
 \U_{\mathrm{GL},\Z}
   =\bigcap_t A_{\Z}[y_{1,t}^{\pm1},\ldots,y_{N,t}^{\pm1}].
\]

\begin{theorem}\label{geom:charts}
Every retained-determinant mutation word is regular in $R_{\Z}$.
For every finite word $t$,
\begin{equation}\label{eq:geom-gl-all-charts}
 R_{\Z}[(\prod_i y_{i,t})^{-1}]
       =A_{\Z}[y_{1,t}^{\pm1},\ldots,y_{N,t}^{\pm1}],
 \qquad\U_{\mathrm{GL},\Z}=R_{\Z}.
\end{equation}
\end{theorem}

\begin{proof}
Give $T$ degree one in $\Z/k\Z$, every original retained coordinate
degree zero, and $G_s$ degree $-s$.  Put $d_1=k$ and $d_j=1$ for
$j>1$, so the actual matrix has entries $B_{ij}=d_jb_{ij}$.
Away from the incident row and column, mutation at $h$ gives
\begin{equation}\label{eq:geom-divided-mutation}
 b'_{ij}=b_{ij}
       +d_h\bigl([b_{ih}]_+[b_{hj}]_+
                  -[-b_{ih}]_+[-b_{hj}]_+\bigr),
\end{equation}
and the incident entries change sign.

Let $\epsilon=1$ for the original special string and $\epsilon=-1$
for its reversal.  Initially, and after every mutation,
\begin{equation}\label{eq:geom-root-congruence}
 b_{T,1}\equiv\epsilon\pmod k,\qquad
 b_{T,j}\equiv0\pmod k\quad(j>1).
\end{equation}
Indeed, at an ordinary mutation its root-row entry is a multiple of
$k$, so each correction in \eqref{eq:geom-divided-mutation} is a
multiple of $k$.  At a special mutation the special root-row entry
and the string both reverse, while corrections to ordinary columns
carry the factor $d_1=k$.

Every ordinary exchange branch has degree zero.  At a special
exchange write $r=b_{T,1}$.  The root contribution in branch $s$ is
\[
 s[r]_++(k-s)[-r]_+\equiv sr\pmod k.
\]
Its coefficient is $G_s$ or $G_{k-s}$, of degree $-\epsilon s$.
The full branch has degree $s(r-\epsilon)=0$ by
\eqref{eq:geom-root-congruence}.  Every mutable variable therefore
has degree zero: it is regular in $R'$, and multiplication by its
nonzero degree-zero predecessor equals a degree-zero numerator,
forcing all its other homogeneous components to vanish.

The monic relation $T^k-\Delta$ gives actual free decompositions
\begin{equation}\label{eq:geom-free-descent}
 R'=\bigoplus_{j=0}^{k-1}T^jR_{\Z},\qquad
 A'=\bigoplus_{j=0}^{k-1}T^jA_{\Z}.
\end{equation}
Their degree-zero pieces are the original rings.  Thus the mutated
variables lie in $R_{\Z}$.  Localization at degree-zero elements
commutes with \eqref{eq:geom-free-descent}; taking degree zero in
\eqref{eq:geom-root-all-charts} proves the chart identity in
\eqref{eq:geom-gl-all-charts}.  This is a direct grading argument,
valid even in residue characteristics dividing $k$.

The chart identities put $R_{\Z}$ in every Laurent chart.  Conversely
the upper ring is contained in the initial finite star, whose
height-one intersection is $R_{\Z}$ by
Proposition~\ref{geom:integral-star}.  This proves the upper equality.
\end{proof}

\subsection{The determinant-one ring}
\label{geom:sl-seed}

Put
\[
 B_{\Z}=\Z[a_{j,h}:1\le j<k, h\in\Z/e\Z],\qquad
 C_{\Z}=\Z[F_1,\ldots,F_{k-1}],
\]
where the $F_s$ on the right are now evaluated at $D_h=1$.
The determinant-one seed has the core minors with $D_h=1$ as its
initial mutables.  Its divided matrix is obtained from
\eqref{eq:geom-root-columns} by deleting the $T$ and determinant rows;
its first actual column is still multiplied by $k$.  Its exceptional
coefficient string is $(1,F_1,\ldots,F_{k-1},1)$, reversed at every
special mutation, with no relations among the interior coefficients.
Its upper algebra, inside \(\Frac B_{\Z}\), is
\[
 \U_{\mathrm{SL},\Z}=\U^{\mathrm{ind}}_{k,e}
   =\bigcap_t C_{\Z}
       [\overline y_{1,t}^{\pm1},\ldots,\overline y_{N,t}^{\pm1}],
\]
where \(\overline y_{i,t}\) denotes the variable at position \(i\)
after the finite mutation word \(t\).

\begin{theorem}\label{geom:sl-upper}
For every finite mutation word $t$, its determinant-one variables
$\overline y_{i,t}$ satisfy
\begin{equation}\label{eq:geom-sl-charts}
 B_{\Z}[(\prod_i\overline y_{i,t})^{-1}]
       =C_{\Z}[\overline y_{1,t}^{\pm1},\ldots,
                    \overline y_{N,t}^{\pm1}].
\end{equation}
All these functions are nonzero, all $F_s$ remain independent
polynomial coefficients, and
\begin{equation}\label{eq:geom-sl-upper}
 \U_{\mathrm{SL},\Z}=B_{\Z}.
\end{equation}
\end{theorem}

\begin{proof}
For each individual word, quotient \eqref{eq:geom-root-all-charts}
by $(T-1,D_h-1:h\ne1)$.  Then also $D_1=1$, $G_s=F_s$, and the
ambient quotient is $B_{\Z}$.  Localization commutes with quotient,
so this gives \eqref{eq:geom-sl-charts}.  Its right side is a
nonzero Laurent polynomial ring.  Thus none of the specialized
variables is zero, and the coefficients are still independent.
Specializing the recursive exchange equations identifies these
functions with the determinant-one mutation pattern.  In particular
$B_{\Z}\subseteq\U_{\mathrm{SL},\Z}$.

For the reverse inclusion use only the initial star.  Suppose
$N>1$.  In the polynomial UFD $B_{\C}$ the initial chart has unit
rank $N$, so the product of its mutables has exactly $N$ distinct
prime factors.  In each neighboring chart set the new coordinate
equal to one.  Every ordinary principal column is nonzero, so its
binomial has a zero in the other mutable torus.  The exceptional
ratio $U/V$ is nonconstant, and the special polynomial has nonzero
endpoint coefficients, so it too has a nonzero root over $\C$.
These give the private points
\eqref{eq:geom-private-point} after determinant specialization.
As in Proposition~\ref{geom:integral-star}, counting private factors
and comparing exact unit lattices show that the initial mutables
are distinct absolute primes, coprime to their own neighbors.
The coefficient-one leading terms
\eqref{eq:geom-leading-minors} persist at $D_h=1$, proving
primitivity and primality over $\Z$.

Every height-one prime of $B_{\Z}$ is therefore covered by the
initial chart or the appropriate neighboring chart.  Normality
puts the finite intersection in $B_{\Z}$, proving
\eqref{eq:geom-sl-upper}.  When $N=1$, formula
\eqref{eq:geom-rank-one} becomes $F_1=ab-2$.  The two chart rings
are $\Z[F_1][a^{\pm1}]=\Z[a,b][a^{-1}]$ and
$\Z[F_1][b^{\pm1}]=\Z[a,b][b^{-1}]$; their intersection is
$\Z[a,b]$ because $a,b$ are distinct primes.  This also proves the
assertion in rank one.
\end{proof}

\section{The full cyclic Hall algebra and its bounded dual}
\label{hall:section}

Throughout this section, $e,k\geq2$.  The cyclic quiver has vertices
$I=\Z/e\Z$ and arrows $i\longrightarrow i+1$.  In particular, when
$e=2$ there are two arrows, one in each direction.  Its Euler form and
symmetrization are
\[
 E(\alpha,\beta)=\sum_i\alpha_i\beta_i-
       \sum_{i\to j}\alpha_i\beta_j,
 \qquad C(\alpha,\beta)=E(\alpha,\beta)+E(\beta,\alpha).
\]
When a vertex is an argument of $E$ or $C$, it denotes the corresponding
unit dimension vector.  We write $|\beta|=\sum_i\beta_i$.
A segment $[h;j)$ has a basis in successive colors
$h,h+1,\ldots,h+j-1$, with the consecutive arrows acting as identities.
A multisegment is a finite sum of segments.  Nilpotent orbits are indexed
by multisegments, including the periodic ones.

Let $H$ be the full generic Hall algebra, with lower intersection
cohomology basis $b_\tau$.  We use perverse-normalized intersection
cohomology complexes; the \emph{raw IC} of an orbit closure is
$\IC(\overline O)[-\dim O]$.  The first Hall factor is the submodule and
the second is the quotient.  We use the parameter $v$ with the
finite-field convention $v=q_f^{-1}$, where the field has $q_f^2$
elements.  These are the conventions of \cite[\S\S1.2--1.5]{schiffmann}.
The dual below is the graded \emph{evaluation dual}:
\[
 R=H^\vee,\qquad B_\tau(b_\sigma)=\delta_{\tau\sigma}.
\]
We may extend scalars to $\Z[v^{1/2},v^{-1/2}]$ when normalizing classes.

For a dimension vector $\beta$, write $E_\beta$ for the affine arrow
space and $G_\beta=\prod_i\GL(V_i)$.  Put
\[
 Z_{k,\beta}=\{x\in E_\beta:x^k=0\}.
\]
Its orbits are exactly the multisegments whose segment lengths do not
exceed $k$.  Their lower classes span a coalgebra $H_k$: a triangular
matrix satisfying $x^k=0$ has diagonal blocks satisfying the same
equation.  Its evaluation dual is the based algebra quotient
\begin{equation}\label{hall:bounded-quotient}
 R_k=H_k^\vee=R/J_k,
 \qquad
 J_k=\bigoplus_{\tau\text{ containing a segment of length }>k}
          \Z[v^{\pm1/2}]B_\tau.
\end{equation}

\subsection{Strict flags and the full basis}

For $\mathbf d=(d_1,\ldots,d_k)$, with $\sum_a d_a=\beta$ and with
zero layers allowed, consider decreasing graded flags
\[
 V=F_0\supset F_1\supset\cdots\supset F_k=0,
 \quad \dim(F_{a-1}/F_a)=d_a,
 \quad xF_{a-1}\subset F_a.
\]
Their incidence variety $X_{\mathbf d}$ is a vector bundle over a
product of partial flag varieties.  It is smooth and irreducible, and
the projection $\pi_{\mathbf d}:X_{\mathbf d}\to E_\beta$ is proper.
If $b_d$ denotes the lower class of the zero representation of dimension
$d$, the corresponding Hall product is
\begin{equation}\label{hall:flag-product}
 L_{\mathbf d}=b_{d_k}\cdots b_{d_1},
 \qquad
 \dim X_{\mathbf d}=
 \sum_{a<b}\left(\sum_i d_{a,i}d_{b,i}
             +\sum_{i\to j}d_{a,i}d_{b,j}\right).
\end{equation}
The displayed dimension is also the sum of the induction shifts.

\begin{lemma}\label{hall:full-flags}
For each bounded multisegment $\tau$, the radical flag of its
representation gives a proper birational map
$X_{\mathbf d(\tau)}\to\overline{O_\tau}$.  Consequently the products
\eqref{hall:flag-product} span $H_k$ integrally in every dimension
vector.  All these flag fibers, and all raw orbit IC stalks, have even
Tate cohomology.
\end{lemma}

\begin{proof}
Take $F_a=x^aV$ and
$d_a=\dim(x^{a-1}V/x^aV)$.  For any point of this incidence variety,
$x^aV\subset F_a$.  The conditions that these inclusions have equal
dimensions at every vertex form a nonempty open set.  There the ranks
of every graded power of $x$ are prescribed.  Their successive
differences determine all segment multiplicities, so the image of
this open set is exactly $O_\tau$.  Its flag is forced to be the radical
flag.  Irreducibility of $X_{\mathbf d}$ proves that its whole image is
$\overline{O_\tau}$, and generic uniqueness proves birationality.
The decomposition theorem therefore gives
$L_{\mathbf d(\tau)}=b_\tau+$ terms on smaller orbits, with diagonal
coefficient one.  There are finitely many orbits in a fixed dimension
vector.  Finite unitriangular inversion proves the integral spanning
assertion.

Here is the flag-fiber argument for parity, in the form used in
\cite[Theorem 6.3 and Lemma 6.4]{es}.  On the graded socle $W$ of a
nilpotent module $M$, put $I_j=W\cap x^jM$.  The parabolic preserving
this filtration lifts to $\operatorname{Aut}(M)$.  Indeed, choose a chain
basis and identify the vectors at distance $j$ from their socles with
$I_j$, with their vertex grading shifted by $-j$.  A filtration-preserving
map acts on that level by its restriction to $I_j$.  These actions
commute with the inclusions $I_j\subset I_{j-1}$ representing the
arrows, so they define the required lift.  The chain levels remain distinct even when their colors agree.

The first space of an increasing strict flag lies in $W$.  Choose a
Borel in this parabolic.  Over a Schubert cell of possible first spaces,
its unipotent cell representatives, lifted as above, identify the
remaining fiber with the strict flag variety of the quotient module.
Thus each stratum is an affine space times a smaller strict flag
variety.  Induction on $\dim M$, using the closed filtration by Schubert
cells, gives an affine paving.  It is defined over the split ground
field.  Its cohomology is therefore even and Tate.  The raw IC of
$\overline{O_\tau}$ is a zero-shift summand of its radical resolution,
so the same statement holds for its stalks.  The stabilizer of a
representation is the group of units of its finite-dimensional
endomorphism algebra.  This is an irreducible open subset of an affine
space and is connected, so every simple equivariant local system on an
orbit is constant.
\end{proof}

\subsection{The Miura map and its exact leading term}

Let $\mathcal T_{k,e}$ be the quantum torus with letters $X_{a,i}$,
$1\leq a\leq k$, $i\in I$, and commutation matrix
\begin{equation}\label{hall:letter-form}
 \Omega((a,i),(b,j))=
 \begin{cases}
 E(i,j)-E(j,i),&a=b,\\
 -C(i,j),&a<b,\\
 C(i,j),&a>b.
 \end{cases}
\end{equation}
Here $X_uX_w=v^{\Omega(u,w)}X_wX_u$.  For an exponent vector $n$, write
$\mathsf M(n)$ for its Weyl-normalized monomial: if the letters are
ordered by row and then color,
\[
 \mathsf M(n)=v^{-\frac12\sum_{u<w}\Omega(u,w)n_un_w}
                     \prod_u X_u^{n_u}.
\]
When the argument is a monomial, \(\mathsf M\) applies to its
exponent vector.
Its row degree is
\[
 \deg_{\rm row}\mathsf M(n)
   =\left(\sum_c n_{1c},\ldots,\sum_c n_{kc}\right)\in\Z^k,
\]
ordered lexicographically, starting with the first row.  This is
an ordered abelian group, also for Laurent monomials.
Set $\eta(\beta)=|\beta|-E(\beta,\beta)$ and
$\widehat B_\tau=v^{\eta(\dim\tau)/2}B_\tau$.
The half powers here extend scalars in the Grothendieck algebra.
They normalize basis symbols; all categorical assertions below use
actual integer-graded objects, up to their ordinary grading shifts.

\begin{theorem}\label{hall:miura}
There is an injective algebra map from $R_k$ into the polynomial part
of $\mathcal T_{k,e}$ such that
\begin{equation}\label{hall:miura-coefficients}
 \Phi_k(\widehat B_\tau)
   =\sum_{\mathbf d}a_{\mathbf d}^{\tau}(v)\mathsf M(\mathbf d),
 \qquad
 L_{\mathbf d}=\sum_\tau a_{\mathbf d}^{\tau}(v)b_\tau.
\end{equation}
Every $a_{\mathbf d}^{\tau}$ lies in $\N[v,v^{-1}]$ and is invariant
under $v\mapsto v^{-1}$.  The unique maximal row-degree term is
\begin{equation}\label{hall:top-word}
 \mathsf M(m(\tau)),\qquad
 m(\tau)=\prod_{[h;j)\in\tau}\prod_{a=1}^jX_{a,h+a-1},
\end{equation}
and its coefficient is one.  Distinct full multisegments have distinct
words in \eqref{hall:top-word}.
\end{theorem}

\begin{proof}
The one-row quotient is the evaluation dual of the semisimple
coalgebra.  Its basis $y_d$ satisfies
$y_a y_b=v^{-E(b,a)}y_{a+b}$: restriction fixes the subspace and the
zero arrow tuple is the only lift of two zero tuples.  Green's compatibility
with Hall multiplication uses the braided tensor product with crossing
$v^{-C}$.  Dualizing the product
$b_{d_k}\cdots b_{d_1}$, in reversed tensor order, therefore gives an
algebra map into $k$ copies of this one-row quotient.  Its letter
commutations are exactly \eqref{hall:letter-form}.  By
Lemma~\ref{hall:full-flags}, its kernel is exactly $J_k$.

We verify its normalization on arbitrary row dimensions.  For one row
put
\[
 r(d)=-\sum_i\binom{d_i}{2}-\sum_{i<j}E(j,i)d_id_j,
 \qquad t(d)=\sum_{i<j}(E(i,j)-E(j,i))d_id_j.
\]
Then $\prod_iX_i^{d_i}=v^{r(d)}y_d$ and
$r(d)-t(d)/2=\eta(d)/2$.  For $\beta=\sum_ad_a$ set
$S=\sum_{a<b}C(d_a,d_b)$.  The ordered row product is
$v^{\sum_ar(d_a)-S}(y_{d_1}\otimes\cdots\otimes y_{d_k})$, and its
total skew exponent is $\sum_at(d_a)-S$.  Hence
\[
 \mathsf M(\mathbf d)
 =v^{\frac12(\sum_a\eta(d_a)-S)}
        (y_{d_1}\otimes\cdots\otimes y_{d_k})
 =v^{\eta(\beta)/2}(y_{d_1}\otimes\cdots\otimes y_{d_k}).
\]
This proves \eqref{hall:miura-coefficients} with exactly the stated
scalar, including $e=2$, where $C(0,1)=-2$.

The proper pushforward from $X_{\mathbf d}$ is Verdier self-dual after
its middle shift.  Lemma~\ref{hall:full-flags} makes its raw IC
multiplicities even and Tate.  If $D=\dim X_{\mathbf d}$ and
$d_\tau=\dim O_\tau$, its coefficient is consequently
\[
 a_{\mathbf d}^{\tau}(v)
   =\sum_r m_{\mathbf d,\tau,r}v^{D-d_\tau-2r},
 \qquad m_{\mathbf d,\tau,r}\in\N.
\]
Verdier duality pairs $r$ with $D-d_\tau-r$, proving the symmetry.

For any strict flag of a representation in $O_\tau$, the inclusions
$(x^tV)_i\subset(F_t)_i$ give
\[
 \sum_{a\leq t}d_{a,i}
 \leq \dim V_i-\rank(x^t:V_{i-t}\to V_i).
\]
After summing over $i$, the cumulative row degrees are bounded by
those of $\lambda(\tau)$, where $\lambda_a(\tau)$ is the number of
segments of length at least $a$.  If the total row-degree vector equals
$\lambda(\tau)$, every nonnegative vertexwise deficit has sum zero;
all deficits vanish.  The flag is therefore $F_t=x^tV$ at every
vertex.  Its full row-and-color type is unique, and its coefficient
is one by the birational resolution.  Finally, if $E_{a,c}$ is the
exponent array of its word, then
\begin{equation}\label{hall:recover-label}
 \operatorname{mult}_{[h;a)}(\tau)
      =E_{a,h+a-1}-E_{a+1,h+a},\qquad E_{k+1,c}=0.
\end{equation}
This proves full-word injectivity, including at a fixed row degree.
\end{proof}

For a single segment, the strict flag chooses strictly increasing rows
for its successive positions.  If an orbit of total dimension $d$
degenerates to a one-chain orbit, its rank of $x$ is at least $d-1$;
it too must consist of one block.  It cannot be a proper degeneration
between such blocks: semicontinuity of all graded ranks, whose totals
are already equal for every power, forces vertexwise equality.  Thus
the upper segment coordinate is also the evaluation-dual orbit
coordinate.  Each admissible flag is unique, and we obtain
\begin{equation}\label{hall:fundamental-miura}
 \Phi_k(\widehat B_{[h;j)})
   =\sum_{1\leq a_1<\cdots<a_j\leq k}
       \mathsf M(X_{a_1,h}\cdots X_{a_j,h+j-1}).
\end{equation}
The sum is zero for $j>k$.  Ordered products of these segment classes
generate $R_k$ integrally.  Indeed, the product indexed by a multisegment
$\tau$ has the unique top word $m(\tau)$, with a Laurent-unit
coefficient.  In its expansion in the full basis, no larger row degree
can occur, since the distinct top words at that degree cannot cancel.
At the equal row degree only $\tau$ occurs.  Finite triangular inversion
in each dimension vector proves the assertion.

At $v=1$ the ring is therefore
\begin{equation}\label{hall:classical-ring}
 \mathscr R_k^+=\Z[a_{j,h}:1\leq j\leq k,\ h\in I],
 \qquad a_{j,h}=B_{[h;j)}\big|_{v=1}.
\end{equation}
There are no relations: products indexed by different multisegments
have different top words, so the same triangular argument gives a
polynomial basis.

\begin{proposition}\label{hall:fm-basis}
Let $\operatorname{ord}(\eps^2)=e$.  At $v=1$, the full bounded
dual IC basis identifies with the simple basis in the polynomial
restricted quantum-loop $\GL_k$ ring on one spectral orbit.  Its
fundamental coordinates have the following indexing: if
$t_{j,n}=[V_{\omega_j}(\eps^{2n})]$ and $t_{0,n}=1$, then
\begin{equation}\label{hall:fm-index}
 a_{j,h}=t_{j,h+j-1},\qquad
 \Delta t_{j,n}=\sum_{a=0}^j t_{a,n}\otimes t_{j-a,n-a}.
\end{equation}
At finite rank \(r\), put \(t_{j,n}=0\) for \(j<0\) or \(j>r\).
The identification retains all periodic labels.
\end{proposition}

\begin{proof}
The simultaneous standard/orbit and simple/IC comparison is
\cite[\S12.3(a)]{vv}; the full standard/PBW Hopf pairing is
\cite[\S\S11.1--11.2]{fmhopf}.  They use the same standard objects
and the same orbit functionals, as is also specified in the
introduction of \cite{fmhopf}.  Their unitriangular transition
matrices therefore identify the simple bases in the stable ring.  These transition matrices are
integral in each finite dimension vector, so the comparison over
$\C$ identifies the integral bases.  Substituting the coproduct in
\eqref{hall:fm-index} gives the head index $h=n-j+1$; this fixes the
spectral convention.

We spell out the finite-rank passage.  In a polynomial simple of
large rank, take the subspace whose integer weight coordinates after
row $k$ are zero.  The restricted Cartan binomials distinguish these
integer weights at roots of unity \cite[Corollary 4.3]{fu}.  If its
highest weight has a nonzero tail, the dominance inequality for the
first $k$ coordinates makes this subspace zero.  Otherwise, a
zero-tail weight can be obtained from the highest weight only using
the internal simple roots: starting with the last coordinate and
working backwards shows that the coefficients of
$\alpha_k,\ldots,\alpha_{n-1}$ in its lowering expression vanish.
The retained subspace is therefore generated from the original
highest line by internal negative divided Drinfeld generators.
In any nonzero smaller-rank submodule choose a vector of maximal
finite weight.  Internal positive generators kill it by maximality,
and external positive generators kill it because they would create
a negative tail coordinate.  The full triangular decomposition and
simplicity upstairs force this vector to the original highest line;
otherwise its generated full submodule would have strictly smaller
highest finite weight.  The retained subspace is consequently simple.

On characters the operation sets the tail row letters to zero.
A strict flag with $k$ rows exists precisely for labels whose segment
lengths are at most $k$, and the radical argument retains their IC
classes separately.  Thus the rank passage is exactly the based
quotient \eqref{hall:bounded-quotient}.  This retains both periodic and aperiodic labels for all $k,e\ge2$.
\end{proof}

\section{An exact tensor category for the bounded full basis}
\label{cat:section}

We construct the exact tensor category, its subobjects, and its
normalized intertwining maps.

Let $\mathcal P_{k,\beta}$ be the additive Karoubi category generated
by all shifts of the constant-local-system equivariant orbit ICs in
$Z_{k,\beta}$, with Ext computed in $D^b_{G_\beta}(E_\beta)$.  A
finite sum of strict $k$-row flag complexes generates it by
Lemma~\ref{hall:full-flags}.  Let $\mathcal C_{k,\beta}$ be the category
of finite-dimensional graded contravariant modules on this projective
category.  Equivalently, choose a basic sum of the perverse ICs and take
finite-dimensional graded modules over its Ext algebra.  Negative Ext
between perverse generators vanishes and degree zero is a product of
copies of $\C$.  Its simple objects, up to shift, are thus indexed by
the bounded multisegments.  Denote them by $S_\tau$.

We will also use an ungraded companion
$\mathcal C^{\mathrm{ung}}_{k,\beta}$: its objects are
finite-dimensional continuous modules over the completion of this
Ext algebra at the positive equivariant central ideal.  A
finite-dimensional graded module is continuous, since sufficiently
large positive central degree acts by zero, and therefore has a
forgetful image in this companion.  The companion contains all its
ungraded subobjects; the grading-stable ones recover the graded
subobjects.  In each ungraded construction below, invariance under
the grading torus supplies this stability.

\subsection{Right-adjoint restriction}

For $V=A\oplus B$ of dimension vectors $\alpha,\beta$, put
\[
 g=\sum_i\alpha_i\beta_i,
 \qquad h=\sum_{i\to j}\beta_i\alpha_j,
 \qquad h^{\mathrm{op}}=\sum_{i\to j}\alpha_i\beta_j.
\]
Let $E_+$ retain the cross arrows $B\to A$, and $E_-$ retain the
cross arrows $A\to B$.  Their projections to
$E_0=E_\alpha\times E_\beta$ and inclusions into $E_{\alpha+\beta}$
are denoted $\pi_\pm,i_\pm$.  Ambient normalized induction has shift
$g+h$.  Its right adjoint is
\begin{equation}\label{cat:right-restriction}
 F_{\alpha,\beta}=\pi_{+*}i_+^![g-h]
               \simeq\pi_{-!}i_-^*[g-h].
\end{equation}
For the first formula, a local section over the flag variety makes a
$G$-equivariant complex constant along a smooth chart of dimension $g$;
exceptional fiber restriction contributes $2g$, leaving $g-h$ after
adjunction.  The second is Braden's natural hyperbolic comparison
\cite[Theorem 1]{braden}.  All inclusions, units, and base-change maps
exist equivariantly; the ordinary isomorphism makes their equivariant
cone zero.  Since diagonal blocks of $x^k$ are $x_A^k,x_B^k$, its support
is bounded in each factor.

\begin{lemma}\label{cat:restriction-closure}
The functor $F_{\alpha,\beta}$ sends $\mathcal P_{k,\alpha+\beta}$
to $\mathcal P_{k,\alpha}\boxtimes\mathcal P_{k,\beta}$, including
on all Ext morphisms.  Its unshifted version $F_0=\pi_{-!}i_-^*$
preserves the category of raw flag projectives with even shifts.
\end{lemma}

\begin{proof}
Write $Q_{\gamma}=\pi_{\gamma!}\C$ for a raw strict-flag complex.
Filter $X_\gamma\times_EE_-$ by relative position of its flag with
respect to $B$.  A stratum is indexed by rowwise splits
$\lambda_a+\mu_a=\gamma_a$.  Over fixed flags of $A,B$, set
\[
 U=\bigoplus_i\Hom(A_i,B_i),\quad
 U_F=\{f:f(F_r^A)\subset F_r^B\},\quad
 W_F=\{c:c(F_r^A)\subset F_{r+1}^B\}.
\]
The entire stratum, including its cross arrow, is the vector bundle
\begin{equation}\label{cat:triangular-bundle}
 (U\oplus W_F)/\{(f,x_Bf-fx_A):f\in U_F\}.
\end{equation}
Changing a lift of the flag by $f\in U_F$ changes the cross arrow by
the indicated coboundary.  The first component makes the graph map
injective, with a vector-bundle quotient of rank
\[
 r(\lambda,\mu)=
 \sum_{b<a,i}\lambda_{a,i}\mu_{b,i}
 +\sum_{a<b,i\to j}\lambda_{a,i}\mu_{b,j}.
\]
Indeed, in the decreasing flags used here, a map in $U_F$ sends
source layer $a$ to target layers $b\geq a$, whereas a map in
$W_F$ sends it to layers $b>a$.  Subtracting $\dim U_F$ from
$\dim U+\dim W_F$ gives exactly the displayed rank.  Strictness
of $x_A,x_B$ also gives $x_Bf-fx_A\in W_F$ for $f\in U_F$,
so the graph in \eqref{cat:triangular-bundle} is contained in
the stated bundle with this same flag convention.
Proper base change and compact Thom isomorphism give successive terms
$(Q_\lambda\boxtimes Q_\mu)[-2r](-r)$.

For two raw flags, their Steinberg variety has a finite stratification
over the relative-position orbits in the product of flag varieties.
Its arrow fibers are vector bundles.  A stabilizer of a flag pair has
a product-of-general-linear-groups Levi and unipotent radical, so its
rational equivariant cohomology is even.  The closed filtration and
the Ext/Borel--Moore identification, whose dimension shifts are even,
therefore prove
\begin{equation}\label{cat:raw-parity}
 \Ext^{2m+1}_{G_\beta}(Q_\lambda,Q_\mu)=0.
\end{equation}
All connecting maps in the filtration of \eqref{cat:triangular-bundle}
have odd degree between even shifts and vanish.  It splits
equivariantly.  A raw orbit IC is a shift-zero summand of its radical
flag resolution.  If any odd shift of a raw IC occurred in a flag,
composing its inclusion with that radical flag's projection would
contradict \eqref{cat:raw-parity}.  Hence the raw-even category is
exactly the envelope of the raw ICs and their even shifts.  The
splitting just proved gives the asserted closure on all its summands.
Naturality of $F_0$ on Ext is built into its six-functor definition;
the splitting proves closure on projectives.

The equivariant proper decompositions can be checked on finite
approximations.  For every $\GL_m$ factor choose
$U_{m,t}=\operatorname{Inj}(\C^m,\C^t)$.  The associated finite
approximations are bundles over products of Grassmannians.  The first
positive cohomology of $U_{m,t}$ is in degree $2(t-m)+1$.  If the
cohomology of fixed objects $K,H$ lies respectively below $b$ and
above $c$, choosing $2(t-m)>b-c$ makes pullback an isomorphism on
$\Hom(K,H)$: the cone of $H\to Ra_*a^*H$ starts above
$c+2(t-m)$, and t-structure orthogonality proves the assertion.
One choice handles the finite list of perverse truncation and
composition-series extension classes.  Proper decomposition, or
Braden's purity theorem on the smooth associated arrow bundle
\cite[Theorem 8]{braden}, kills these classes on the finite
approximation.  Faithfulness on the specified Hom spaces kills them
equivariantly.  This also supplies a direct purity proof of the same
closure assertion.
\end{proof}

\subsection{Ordinary tensor signs and exactness}

The tensor on ordinary graded modules is obtained by a coherent sign
transport on the projectives.
If $P_i$ is a perverse IC of orbit dimension $d_i$, let
$p_i=d_i\bmod2$.  Raw parity gives
$\deg a=p_i+p_{i'}\bmod2$ for $a:P_i\to P_{i'}$.  Define
\begin{equation}\label{cat:ordinary-product}
 a\odot b=(-1)^{p_i\deg b}(a\boxtimes b).
\end{equation}
The derived interchange sign cancels, since
$(p_i+p_{i'}+\deg a)\deg b'=0\bmod2$.  The three-factor signs
$p_i\deg b+(p_i+p_j)\deg c$ and
$p_j\deg c+p_i(\deg b+\deg c)$ agree.  This transports the ordinary product on raw-even generators coherently.

The unshifted restriction gives an ordinary module tensor
$\otimes_0$ by precomposition.  The Hall tensor is
\begin{equation}\label{cat:hall-twist}
 M\star N=q^{s(\alpha,\beta)}(M\otimes_0N),
 \qquad s(\alpha,\beta)=g-h,
\end{equation}
where $q$ raises the internal module grading.  Bilinearity of $s$
gives the cocycle equality for three factors and transports the
associator.  The associator therefore acts on ordinary graded modules.  One can equivalently unshift
every IC to a raw-even generator, perform every correspondence there,
and shift back by \eqref{cat:hall-twist}.

Take the sum of all strict $k$-row flag types, retaining placements of
zero layers.  The splitting in Lemma~\ref{cat:restriction-closure}
has one term for every pair of flag types.  Evaluation on this finite
generator shows that the tensor is finite, exact in both arguments,
and nonzero on every pair of nonzero objects; its ungraded generator
dimension is multiplicative.  On Grothendieck groups, its coefficients
are the full Green restriction coefficients, with
\begin{equation}\label{cat:grading-sign}
 v=q^{-1}.
\end{equation}
Indeed positive Green restriction has shift $h-g$, while
\eqref{cat:right-restriction} is its Verdier conjugate.  A projective
summand shift is reversed by duality, and contravariant evaluation of
$P[r]$ raises module degree by $r$.  This gives precisely
\eqref{cat:grading-sign}.  In particular all tensor composition
coefficients lie in $\N[q,q^{-1}]$; their specialization at one is
multiplication in \eqref{hall:classical-ring}.

\subsection{The Schur realization on all morphisms}

The completed Schur comparison gives a faithful tensor realization
preserving subobjects.  In this comparison we forget the internal
grading; the graded tensor has already been constructed above.

Let $H_d(\zeta)$ be the affine Hecke algebra in Bernstein presentation,
where $\zeta=\eps^2$ has order $e$.  Put
$P=\C[X_1^{\pm1},\ldots,X_d^{\pm1}]$.  For a parabolic subgroup
$W_J\subset S_d$, let $v_J=\sum_{w\in W_J}T_w$ and $M_J=v_JH_d$.
The PBW basis identifies $M_J$ with
$\C_\zeta\otimes_{H_J^{\rm fin}}H_d$, even when $v_J^2=0$.
Thus
\begin{equation}\label{cat:hom-eigenspace}
 \Hom_{H_d}(M_J,M_K)=\{m\in M_K:mT_j=\zeta m\ (j\in J)\}.
\end{equation}
For a minimal representative $w\in W_K\backslash S_d/W_J$, put
$W_L=W_J\cap w^{-1}W_Kw$.  Its PBW double-coset block is the image
of $v_LH_J^{\rm aff}$ under $v_LT_af\mapsto v_KT_wT_af$.
The anti-involution fixing $T_i,X_j$ turns the right-$J$ eigencondition
into a vector $v_Jf$.  The remaining right-$L$ condition reads
\[
 v_J(s_i(f)-f)\frac{X_{i+1}-\zeta X_i}{X_{i+1}-X_i}=0
 \qquad(i\in L).
\]
Clearing the denominator in the Laurent domain and using PBW
injectivity of $P\to v_JP$ gives $f\in P^{W_L}$.  Hence the whole
Hom space, at this value of $\zeta$, is
\begin{equation}\label{cat:hom-pbw}
 \Hom_{H_d}(M_J,M_K)=
 \bigoplus_{w\in{}^KW^J}P^{W_J\cap w^{-1}W_Kw},
\end{equation}
Here ${}^KW^J$ denotes the minimal-length double-coset representatives,
and ${}^LW_J$ the minimal-length representatives for $W_L\backslash W_J$.
The summand is represented by
$v_J\mapsto v_KT_wf\sum_{a\in{}^LW_J}T_a$.

These operators are generated by polynomial multiplication, splits,
merges, and block permutations.  There is a denominator-free proof
for block permutations.  Merge adjacent blocks of sizes $a,b$, then
split into sizes $b,a$.  Its finite double-coset terms have coefficient
one and intersection matrices
\[
 \begin{pmatrix}t&b-t\\a-t&t\end{pmatrix},
 \qquad0\leq t\leq\min(a,b).
\]
For $t>0$, refine to $(t,a-t,b-t,t)$, interchange the two middle
blocks, and merge.  Length-additive coset sums give exactly the
corresponding term, once.  Its middle size is $a+b-2t<a+b$.
Subtracting these terms and inducting constructs the full block
permutation.  The construction uses coset sums and subtraction.

All modules in \eqref{cat:hom-pbw} are finite over
$Z=P^{S_d}$.  Flat central completion commutes with these Hom spaces:
the relevant modules are finitely presented over the noetherian finite
$Z$-algebra $H_d$.  Artin--Rees identifies the induced image topology
with the central-adic topology.  The finite direct sum in
\eqref{cat:hom-pbw} remains finite, and an arbitrary formal coefficient
can be inserted in the same finite operator factorization.  Surjectivity
after completion is therefore an actual equality of operator algebras.

We first describe the geometric polynomial representation.  Read each
strict flag from its submodule end.  Its corner is
\[
 \mathcal L_{\mathbf d}
 =\C[u_{i,p}:i\in I,\ 1\le p\le\beta_i]^{\prod_{a,i}S_{d_{a,i}}}.
\]
The vector-bundle description of the incidence variety identifies
this ring with its equivariant cohomology.  For a split of adjacent
layers $a+b$ into $a\mid b$, convolution acts by multiplication by
\[
 \mathcal E_{a,b}
 =\prod_{i\in I}\prod_{p=1}^{a_{i+1}}\prod_{r=1}^{b_i}
       (u^{a}_{i+1,p}-u^{b}_{i,r}).
\]
The reverse merge acts by the same-color divided-difference operator
\[
 \partial_{a,b}f
 =\sum_{\sigma\in\prod_i S_{a_i+b_i}/(S_{a_i}\times S_{b_i})}
       \sigma\left(
       \frac{f}{\prod_i\prod_{p=1}^{a_i}\prod_{r=1}^{b_i}
                    (u^a_{i,p}-u^b_{i,r})}\right).
\]
The summands are indexed by shuffles within each color alphabet.
Multiplication by the full same-color Vandermonde makes their sum
alternating, so it is divisible by that Vandermonde.  Thus the displayed
operator is polynomial and takes values in the merged invariants.
The split formula is the zero-section Euler class; the merge formula
is integration along the product of partial flag varieties.
Relative-position strata in the Steinberg variety give polynomially
decorated split--permutation--merge operators.  Their distinct leading
relative positions prove that they span the Ext algebra and that this
polynomial representation is faithful
\cite[Propositions 2.6, 2.7, 3.4 and Theorem 3.11]{sw}.
These are the operators of the geometric quiver Schur algebra in
\cite[\S8.2]{ms}.

For a flag type $\mathbf d$, let
$\mathcal E_{\mathbf d}=\prod_{a<b}\mathcal E_{d_a,d_b}$.
Conjugation by multiplication with $\mathcal E_{\mathbf d}$ transfers
the Euler factor from the split to the merge.  The next comparison
reverses all layers and changes the root coordinates by
\[
 \theta(y_{i,r})=-u_{i,\beta_i+1-r}.
\]
Thus a geometric pair $a\mid b$ becomes the modified pair $b\mid a$.
After the indicated reversal of positions within each layer,
\[
\begin{aligned}
 \theta\!\left(\prod_i\prod_{p=1}^{b_i}\prod_{r=1}^{a_{i+1}}
        (y^b_{i,p}-y^a_{i+1,r})\right)
     &=\mathcal E_{a,b},\\
 \theta\!\left(\prod_i\prod_{p=1}^{b_i}\prod_{r=1}^{a_i}
        (y^b_{i,p}-y^a_{i,r})\right)
     &=\prod_i\prod_{r=1}^{a_i}\prod_{p=1}^{b_i}
        (u^a_{i,r}-u^b_{i,p}).
\end{aligned}
\]
The first identity transports the Euler numerator and the second
transports the divided-difference denominator.  Consequently merges
agree exactly, and splits are inclusions on both sides.  This gives
the modified quiver Schur presentation of
\cite[\S\S9.2--9.3]{ms}.  We fix this layer and root reversal throughout.
On three concatenated blocks both parenthesizations reverse the block
order and change the sign of each root once.

Complete at the Bernstein multiset with $\beta_i$ copies of
$\zeta^i$.  The explicit comparison of
\cite[Proposition 9.1]{ms} uses
$X=\zeta^i(1-y)$ on the color-$i$ summand.  Polynomial multiplication
and splits agree under this change.  A Schur merge is a quiver merge
composed with multiplication by a unit in the \emph{refined source}
corner.  In the following formula, $a,b$ are the adjacent layers in the
modified refined source.  The constant term of the unit is
\[
 \prod_i(1-\zeta)^{a_ib_i}
 \prod_i\left(\frac{-\zeta}{1-\zeta}\right)^{a_ib_{i+1}}
 \prod_{i,s\ne i,i+1}
       \left(\frac{\zeta^{i+1}-\zeta^s}
                    {\zeta^i-\zeta^s}\right)^{a_ib_s}.
\]
Every factor is nonzero for $e\geq2$.  The source-corner invariance
is the invariance under permutations inside the split color layers.
The inverse unit therefore acts in the refined source corner.

The Euler conjugation in that comparison is faithful on its prescribed
polynomial representation.  To see this directly, for fixed color
dimensions take the common symmetric polynomial
\[
 C_\beta=\prod_i\prod_{p=1}^{\beta_i}\prod_{r=1}^{\beta_{i+1}}
                    (u_{i+1,r}-u_{i,p}).
\]
Every corner Euler factor divides $C_\beta$.  Multiplication by
$C_\beta$ is injective on every polynomial corner, and it commutes
with splits and the same-color Demazure merges.  An operator zero on
all corner Euler multiples is consequently zero on $C_\beta$ times
the whole polynomial representation, and hence is zero.
For two concatenated blocks with geometric root alphabets $u,w$, the additional
factor is
\[
 \mathcal E_{\alpha,\beta}
 =\prod_{i\in I}\prod_{p=1}^{\alpha_{i+1}}\prod_{r=1}^{\beta_i}
       (u_{i+1,p}-w_{i,r}),\qquad
 \mathcal E_{\mathbf d\mid\mathbf f}
 =\mathcal E_{\mathbf d}\mathcal E_{\mathbf f}
       \mathcal E_{\alpha,\beta}.
\]
This cross factor is independent of the internal flag types and
symmetric in each color alphabet of each block.  It commutes with
polynomial multiplication and internal splits.  For every internal
merge, the shuffle formula gives
\[
 \partial_{a,b}(\mathcal E_{\alpha,\beta}f)
       =\mathcal E_{\alpha,\beta}\partial_{a,b}(f).
\]
Each source-corner unit above depends only on the roots of the two
layers being merged.  Adjoining another block leaves this series
unchanged, so both it and its inverse commute with horizontal
extension.  Generation by these operators and
\eqref{cat:hom-pbw} prove compatibility on every flag morphism.
For three blocks, both parenthesizations have cross factor
$\mathcal E_{\alpha,\beta}\mathcal E_{\alpha,\gamma}
 \mathcal E_{\beta,\gamma}$, which gives coherence.

Here is why this horizontal comparison identifies the particular
right adjoint \eqref{cat:right-restriction}.  Let $C_\beta^{\rm full}$
be the ambient sum of complete colored flag complexes, with the
normalized induction shifts $g+h$ used above, and set
$J(P)=\widehat{\Hom}^{\,\bullet}(C_\beta^{\rm full},P)$.
In the completed endomorphism description just proved, the complete
sum is the right regular Hecke module.  For selected flag projectives
$P,Q$, let $T_P,T_Q$ be their corresponding completed
permutation-module summands.  The map on Homs is the identity
\[
 \Hom_{H}(T_P,T_Q)\longrightarrow
 \Hom_H(\Hom_H(H,T_P),\Hom_H(H,T_Q))
\]
under evaluation at $1$.  Thus $J$ is fully faithful on the selected
projective category, including bounded corners for which the complete
flags are ambient objects.

Let $T_\beta$ be the sum of the completed $k$-row permutation modules
and $S_\beta=\End_H(T_\beta)$.  Put $\gamma=\alpha+\beta$ and let
$\widehat H_\nu$ be the affine Hecke algebra completed at the multiset $\nu$.
Under the fixed layer reversal, $e_{\alpha,\beta}$ selects words
whose first $|\beta|$ positions have multiset $\beta$ and whose last
$|\alpha|$ positions have multiset $\alpha$.  Its right action of
$\widehat H_\alpha\widehat\otimes\widehat H_\beta$ puts the
$\alpha$ factor in the last positions and the $\beta$ factor in
the first positions.  Concatenation of complete flags gives
\[
 \Ind_{\alpha,\beta}
    (C_\alpha^{\rm full}\boxtimes C_\beta^{\rm full})
       \simeq C_\gamma^{\rm full}e_{\alpha,\beta}.
\]
The horizontal comparison identifies the internal endomorphism
actions on these objects.  For every selected projective $P$,
adjunction therefore gives natural isomorphisms of right
$\widehat H_\alpha\widehat\otimes\widehat H_\beta$-modules:
\begin{equation}\label{cat:adjoint-comparison}
\begin{aligned}
 J_\gamma(P)e_{\alpha,\beta}
 &\simeq\widehat{\Hom}^{\,\bullet}
       (C_\gamma^{\rm full}e_{\alpha,\beta},P)\\
 &\simeq\widehat{\Hom}^{\,\bullet}
       (\Ind_{\alpha,\beta}
          (C_\alpha^{\rm full}\boxtimes C_\beta^{\rm full}),P)\\
 &\simeq\widehat{\Hom}^{\,\bullet}
       (C_\alpha^{\rm full}\boxtimes C_\beta^{\rm full},
           F_{\alpha,\beta}P)
 =J_{\alpha,\beta}(F_{\alpha,\beta}P).
\end{aligned}
\end{equation}
The right action in every line is precomposition by the internal
flag endomorphisms.  In tensor space, restriction to these groups of
positions gives
$T_\gamma e_{\alpha,\beta}\simeq
 T_\beta\widehat\otimes T_\alpha$.
Flipping the displayed factors identifies this with
$T_\alpha\widehat\otimes T_\beta$, carrying the opposite Schur
coproduct action.  The permutation-module realization
\cite[Proposition 3.3.1]{ddf} makes this an isomorphism of
$S_\gamma$--$(\widehat H_\alpha\widehat\otimes\widehat H_\beta)$
bimodules.  Row weights split row by row; the row indices modulo $k$
and spectral colors modulo $e$ are separate data.  Consequently
\[
\begin{aligned}
 J_{\alpha,\beta}(F_{\alpha,\beta}P)
 &\simeq(P\otimes_{S_\gamma}T_\gamma)e_{\alpha,\beta}\\
 &\simeq J_{\alpha,\beta}
       \bigl(P\otimes_{S_\gamma}
          (S_\alpha\widehat\otimes S_\beta)\bigr).
\end{aligned}
\]
Full faithfulness lifts this to a unique natural isomorphism of
projective functors.  On three blocks both composites restrict to
the same three groups of positions in reversed order, so faithfulness
gives their equality.  The empty block gives the unit comparison.

\subsection{Finite jets and the Hopf realization}

Let $\mathscr D_\eps$ be the specialized double-Hall integral quantum
loop algebra of Du--Fu.  Their Theorems 5.6, 5.8 and Corollary 5.9
in \cite{dufu} give a Hopf algebra and surjections
\[
 \zeta_d:\mathscr D_\eps\twoheadrightarrow S_\Delta(k,d)_\eps
 \qquad(d\geq0).
\]
This integral form is kept distinct from the restricted $\GL_k$ form
used for the character comparison in \eqref{hall:fm-index}.
Write $\Omega_k=\C^k\otimes\C[t,t^{-1}]$ for affine tensor space.
The action of the coproduct is the positionwise action of
\cite[\S\S3.5--3.6]{ddf}.  It descends to a Schur coproduct:
if $\zeta_{a+b}(u)=0$, then
$(\zeta_a\otimes\zeta_b)\Delta(u)$ is zero on
$\Omega_k^{\otimes a}\otimes\Omega_k^{\otimes b}$ and is therefore
zero in $S_a\otimes S_b$.  The latter tensor representation is
faithful, even though tensor space is infinite-dimensional.  Indeed,
finitely many linearly independent operators in one factor can be
separated by finitely many matrix coefficients.  The same argument
on three factors proves coassociativity of the descended map.
The antipode is bijective: the triangular coproducts of positive and
negative semisimple Hall generators recursively express both the
antipode and its inverse in the integral form, with invertible torus
terms; the toral binomials are preserved under inversion.  The same
identities specialize.  The layer convention fixed above uses
$\mathscr D_\eps^{\rm cop}$ for the tensor realization; its antipode
is the inverse of the antipode of $\mathscr D_\eps$.

For a fixed color block, let $\mathfrak m$ be its symmetric Bernstein
maximal ideal.  Every finite continuous module factors through a finite
jet, and for a common jet of any finite family of modules,
\begin{equation}\label{cat:finite-jet}
 \mathscr D_\eps\twoheadrightarrow S_d
       \twoheadrightarrow S_d/\mathfrak m^rS_d
       =\widehat S_d/\mathfrak m^r\widehat S_d.
\end{equation}
The Hopf algebra and the completed Schur algebra have exactly the same
image on that family.  Thus they have exactly the same subobjects and
Hom spaces.  Each comparison factors through the displayed finite jet.

The completion is compatible with tensor.  The symmetric polynomials
of the union of two alphabets satisfy
$e_r(A\cup B)=\sum_{p+q=r}e_p(A)e_q(B)$.  If the factor augmentation
ideals have nilpotence exponents $r,s$, their total ideal has exponent
at most $r+s-1$ on the tensor.  The extension of symmetric rings
splitting an alphabet is finite, and in its zero fiber two monic
polynomials whose product is a power of the variable must themselves
be powers.  The radical of the total augmentation is therefore the
joint augmentation, so the two completion topologies are cofinal.
Every finite-module comparison above takes place in an ordinary finite
quotient of the completed tensor product, including when spectra coincide.

\begin{theorem}\label{cat:tensor}
The category $\mathcal C_k=\bigoplus_\beta\mathcal C_{k,\beta}$ has
the exact tensor \eqref{cat:hall-twist}.  Its graded Grothendieck algebra
is $R_k$ with $v=q^{-1}$ and its full simple basis.  The corresponding
ungraded companion has a faithful exact strong tensor realization
in finite modules of one Hopf algebra with bijective antipode.
In each prescribed Hall degree and color block, this ungraded
realization preserves all subobjects and all morphisms.
The realization of the graded category is its composite with
forgetting grading; graded subobjects are the grading-stable
subobjects in the ungraded companion.
\end{theorem}

\begin{proof}
The projective construction, its closure, and the coherent ordinary
transport give the tensor and its full Green multiplicities.  The
Schur comparison identifies precisely that tensor on all morphisms.
Inflating its finite completed-block modules along
\eqref{cat:finite-jet} proves the last assertions.  Distinct integer
row weights are retained by the restricted toral binomials, including
at even root orders \cite[Corollary 4.3]{fu}; hence the realization retains the degree blocks.  Alternatively each of the subsequent
uses may be made within its single prescribed block, where
\eqref{cat:finite-jet} alone proves fullness.
The PBW description and the projective comparison make the basic
perverse-IC Ext algebra finite over its equivariant center.  Its
finite central jets have a finite nonnegative grading and
semisimple degree zero; the positive-degree
ideal is nilpotent.  Thus their ungraded simple labels are exactly
the same IC labels, with the grading shift forgotten;
grading-stable subobjects recover the graded ones.
\end{proof}

\section{Polynomial deformations and actual \texorpdfstring{$R$}{R}-matrices}
\label{cat:r-section}

We suppress $\star$ in tensor products.  The following construction
will be used on graded objects and on finite ungraded zero-block
objects.  The deformation is constructed in the intrinsic Ext
category; the Hopf realization is used on its fiber at zero.
In this construction $\wt M$ denotes the Hall dimension vector of
$M$, and later its value in the group obtained by determinant
localization.

\subsection{Coordinate deletion and partial three-block identities}

For a Levi representation
$E=E_0\oplus\bigoplus_{r\in I}W_r$, let $E_U$ retain the coordinates
indexed by $U\subset I$, and put $T_U=p_{U!}i_U^*$.  If $V\subset U$
and $j:E_V\hookrightarrow E_U$, the unit for this closed inclusion
defines the natural transformation
\begin{equation}\label{cat:deletion}
 \delta_{U,V}=p_{U!}(\id\longrightarrow j_*j^*)i_U^*:
                       T_U\longrightarrow T_V.
\end{equation}
Its cone is compact pushforward from $E_U\setminus E_V$, shifted once.
On this complement the omitted coordinate is a nowhere-zero section
of the equivariant bundle $W_{U\setminus V}$.  Its top Chern class
therefore acts as zero on the cone, as a derived morphism.  Localizing
graded Homs at this central Euler class makes the cone zero, so
\eqref{cat:deletion} is invertible.  The units of composite closed
inclusions give the literal transitivity identity
\begin{equation}\label{cat:deletion-transitivity}
 \delta_{V,W}\delta_{U,V}=\delta_{U,W}.
\end{equation}

For two blocks the ratio
$\delta_{BA,0}^{-1}\delta_{AB,0}$ compares the two chamber
restrictions.  Its inverse, evaluated contravariantly, gives a raw
module map moving the first block past the second.  The raw degree
after the Hall shifts is
\begin{equation}\label{cat:raw-degree}
 d(\alpha,\beta)=h-h^{\rm op},
\end{equation}
which is bilinear and antisymmetric.

For three blocks, the factorization holds with arbitrary stationary
spectra.  Iterated restriction for the order
$ABC$ is the single correspondence retaining $AB,AC,BC$: pull back
the inner triangular inclusion along the outer projection and apply
base change.  The same Cartesian square carries its closed-inclusion
unit to the unit deleting the indicated cross coordinate.  For
$ABC\to BAC\to BCA$, compare all three spaces to the space retaining
only $BC$.  Equation~\eqref{cat:deletion-transitivity} makes their
ratios telescope.  Only Euler classes involving $A$ are inverted.
The direct comparison $A\mid(B\oplus C)$ is that same ratio.
Keeping $AB$ proves the other factorization.  Pasting the Cartesian
squares gives the associator compatibility.  On raw-even projectives
these entire diagrams have even degree and ordinary interchange;
the bilinear Hall twist transports them coherently.

\subsection{Polynomial lattices and their fixed quotients}

Twist all vertex bundles by one universal line.  The group automorphism
\[
 G_\beta\times\mathbb G_m\longrightarrow G_\beta\times\mathbb G_m,
 \qquad ((g_i),t)\longmapsto((tg_i),t)
\]
fixes arrows and flags, since the scalars cancel.  On the
uncompleted flag Ext algebra it induces
$T_z:A\to A[z]$, sending every equivariant root to its translate by
$z$, with $\deg z=2$.  Each entry is polynomial.  In a
fixed matrix entry between shifted flag complexes, Ext has a finite
lower bound $d_0$; K\"unneth in degree $n$ reads
\[
 \Ext^n_{G\times\mathbb G_m}(K,L)=
 \bigoplus_{0\leq j\leq(n-d_0)/2}\Ext^{n-2j}_G(K,L)z^j.
\]
Every homogeneous entry, including every entry of an IC idempotent,
is therefore a finite polynomial.
Under the Schur comparison, the translation $u\mapsto u+z$ becomes
$y\mapsto y-z$.  Thus the modified coordinates use the parameter
$-z$; its valuation and the nonvanishing of the specialized normalized
maps are unchanged.

For a finite module $M$, let $M_z=\C[z]\otimes M$ with action pulled
back by $T_z$.  Evaluation at a translated idempotent is finite
projective over $\C[z]$, hence free.  Restriction of a fixed projective
is a finite sum of shifted projectives, so the evaluated product
lattices are free as well.  If $0\to K\to E\to Q\to0$ is a
\emph{fixed} exact sequence, its translated, tensored, and
idempotent-evaluated sequence is exact, with free quotient.  Thus
\begin{equation}\label{cat:saturation}
 L_K\cap z^aL_E=z^aL_K\qquad(a\geq0).
\end{equation}
This applies to the translated families of fixed kernels, images,
and composition quotients.

The invariant cross Euler product after translating the moving block
is a signed monic polynomial in $z$, with lower coefficients in a
positive-degree commutative central ideal.  That ideal is nilpotent
on a finite graded module, and on a finite ungraded zero-block module
by continuity.  Factoring out its leading power of $z$ and expanding
the nilpotent remainder gives a finite Laurent inverse.  Hence the
coordinate comparison evaluates to actual invertible Laurent maps
\[
 R_{M_z,N}:M_zN\longrightarrow NM_z,
 \qquad R_{N_w,M_z}R_{M_z,N_w}=\id.
\]
Common line twisting commutes with every coordinate unit, so
\begin{equation}\label{cat:difference}
 R_{M_z,N_w}=(R_{M_{z-w},N})_w.
\end{equation}
These are maps of intrinsic Ext modules.  The Schur and Hopf
realizations are applied after specialization at $z=0$.

For a nonzero pair define the signed integer
\begin{align}
 a(M,N)&=\max\{a\in\Z:R_{M_z,N}(M_zN)\subset z^aNM_z\},\notag\\
 \widehat R_{M_z,N}&=z^{-a(M,N)}R_{M_z,N},\qquad
 r_{M,N}=\widehat R_{M_z,N}|_{z=0},\label{cat:normalized-r}\\
 \Lambda(M,N)&=d(\wt M,\wt N)-2a(M,N).\notag
\end{align}
Finitely many projective evaluations compute $a(M,N)$, and maximality
makes $r_{M,N}$ nonzero.  The integer $a$ is allowed to be negative.
Equation~\eqref{cat:difference} identifies moving the second factor
with moving the first at $-z$, up to the resulting nonzero scalar.
For a fixed subobject or quotient we use raw naturality with one
common normalization, retaining the difference of the two orders
as a power of $z$.  For an inclusion
$i:S\hookrightarrow E$, the exact identity is
\[
 \widehat R_{A_z,E}(A_zi)
   =z^{a(A,S)-a(A,E)}(iA_z)\widehat R_{A_z,S}.
\]
Saturation controls the restriction on its free sublattice.
In particular,
\begin{equation}\label{cat:weak-orders}
 E\twoheadrightarrow Q\ \Longrightarrow\
 \Lambda(A,Q)\leq\Lambda(A,E),\qquad
 K\hookrightarrow E\ \Longrightarrow\
 \Lambda(A,K)\leq\Lambda(A,E),
\end{equation}
and similarly with $A$ second.  To verify either inequality, insert
$R=z^a\widehat R$ in the naturality square, divide by the lesser
power, and specialize.  The contrary inequality would force a
nonzero normalized map to vanish after an epimorphism or before a
monomorphism.  Raw degrees are equal because all compared objects
have the same Hall weight.

\subsection{Coefficient extraction and finite adjoints}

Theorem~\ref{cat:tensor} supplies two useful elementary consequences.
For subobjects $X\subset M_1M_2$ and $Y\subset M_2M_3$,
\begin{align}
 XM_3\subset M_1Y&\ \Longrightarrow\
 \exists K\subset M_2:\quad X\subset M_1K,\quad KM_3\subset Y,
 \label{cat:sandwich-left}\\
 M_1Y\subset XM_3&\ \Longrightarrow\
 \exists K\subset M_2:\quad M_1K\subset X,\quad Y\subset KM_3.
 \label{cat:sandwich-right}
\end{align}
For the first, take the image of the Hopf evaluation
$M_1^*\otimes X\to M_2$, equivalently the span of the first-factor
coefficients of $X$.  Extracting coefficients from the assumed
containment proves the second inclusion.  Use last-factor
coefficients of $Y$ and the other dual for the second implication.
These images are subobjects of $M_2$, so finite-jet fullness puts them
back in the required Schur block.  For graded data the first image is intrinsically the
smallest $K$ with $X\subset M_1K$.  Exact tensor preserves
intersections, and the monoidal grading torus preserves this smallest
subobject.  Thus $K$ is graded.  The same argument applies to the
second implication.

For fixed $A,L$ and one specified input Hall block, the ambient dual
tensor representing $\Hom(AZ,L)$ has a largest submodule annihilated
by the Schur-kernel ideal.  Taking its prescribed generalized central
component gives a finite object $X$ with
\begin{equation}\label{cat:finite-adjoint}
 \Hom(AZ,L)=\Hom(Z,X).
\end{equation}
Using a largest quotient of the other dual tensor gives a finite
$Y$ with $\Hom(L,ZA)=\Hom(Y,Z)$.  These finite adjoints are constructed in one specified block at a
time and may be used ungraded.

If $B$ is simple and $u:L\to M_1B$, $v:BM_3\to L'$ are nonzero,
then $(M_1v)(uM_3)\ne0$.  Otherwise
$\im(u)M_3\subset M_1\ker(v)$; \eqref{cat:sandwich-left} gives a
nonzero $K\subset B$ with $KM_3\subset\ker(v)$, contradicting
simplicity.  The opposite orientation follows from
\eqref{cat:sandwich-right}.  Applying this to the two adjacent
specialized $R$-maps with simple moving factor $A$ proves that their
composite gains no additional factor of $z$.  The partial
three-block identity consequently gives
\begin{equation}\label{cat:additive-orders}
 \Lambda(A,EF)=\Lambda(A,E)+\Lambda(A,F),\qquad
 \Lambda(EF,A)=\Lambda(E,A)+\Lambda(F,A)
\end{equation}
for arbitrary nonzero stationary $E,F$, and gives the corresponding
factorizations of normalized maps.

\section{Real factors, strict extrema, and signed division}
\label{cat:real-section}

A simple object is \emph{real} if its tensor square is simple.
Two simples strongly commute if their product is simple; when one
is real, the next theorem also proves that the two orders are
isomorphic up to shift.

\begin{theorem}\label{cat:real-factor}
Let $A$ be real simple and $B$ simple.  Both $AB$ and $BA$ have simple
heads and socles.  Up to their indicated grading shifts,
\[
 H=\hd(AB)=\soc(BA)=\im r_{A,B},\qquad
 J=\hd(BA)=\soc(AB)=\im r_{B,A}.
\]
Each displayed label has total ungraded multiplicity one.  Moreover
\begin{align}
 \Lambda(A,H)&=\Lambda(A,B),&
 \Lambda(A,T)&\leq\Lambda(A,B)-2
 \quad(T\text{ in }\ker(AB\twoheadrightarrow H)),\label{cat:left-extremum}\\
 \Lambda(J,A)&=\Lambda(B,A),&
 \Lambda(T,A)&\leq\Lambda(B,A)-2
 \quad(T\text{ in }\ker(BA\twoheadrightarrow J)).\label{cat:right-extremum}
\end{align}
The same strict inequalities hold outside the corresponding opposite
socles.  All four head and socle label maps, with $A$ fixed, are
injective modulo grading shift.  Finally
\begin{equation}\label{cat:distance}
 \Lambda(A,B)+\Lambda(B,A)=2\ell\geq0,
 \qquad \ell=0\Longleftrightarrow AB\text{ is simple}.
\end{equation}
\end{theorem}

\begin{proof}
We first prove the simple-image assertion for a \emph{simple} $M$
satisfying $r_{M,M}=c\id$, $c\ne0$, and a simple $N$.  Thus the
moving factor in \eqref{cat:additive-orders} is already simple.
For a nonzero fixed subobject $S\subset MN$, move $M_z$ from
the right through $MN$.  Equation~\eqref{cat:difference} transfers
the varying parameter to the first argument when computing orders;
the substitution $z\mapsto-z$ preserves those orders.
Simple-moving factorization gives, up to a nonzero scalar,
\[
 r_{MN,M}=(r_{M,M}N)(M r_{N,M})=c\,M r_{N,M}.
\]
Raw naturality on $SM$ with the normalization of $MN$ has factor
$z^{a(S,M)-a(MN,M)}$.  Its exponent is nonnegative by
\eqref{cat:weak-orders}.  Saturation in
\eqref{cat:saturation} therefore places the specialized image in
$MS$.  Consequently $(M r_{N,M})(SM)\subset MS$.
Exactness identifies the inverse image of $MS$ under $M r_{N,M}$
with $M r_{N,M}^{-1}(S)$, giving
\[
 SM\subset M r_{N,M}^{-1}(S).
\]
By \eqref{cat:sandwich-left}, there is $K\subset N$ with
$S\subset MK$ and $KM\subset r_{N,M}^{-1}(S)$.  Necessarily
$K=N$, so $\im r_{N,M}$ lies in every nonzero subobject of $MN$.
Choosing a simple subobject of that image proves it is the unique
simple socle.

For a nonzero proper fixed subobject $K\subset MN$, moving $M_z$
from the left gives
\[
 r_{M,MN}=(M r_{M,N})(r_{M,M}N)=c\,M r_{M,N}.
\]
Raw naturality on $MK$ has the nonnegative order difference
$a(M,K)-a(M,MN)$.  Saturation of the fixed target lattice places
the specialized image in $KM$, hence $M r_{M,N}(K)\subset KM$.
Implication
\eqref{cat:sandwich-right} supplies $K_0\subset N$ with
$MK_0\subset K$ and $r_{M,N}(K)\subset K_0M$.  If the latter image
were nonzero, $K_0=N$, contradicting properness.  Thus $r_{M,N}$
kills every proper subobject.  Its kernel is the unique maximal
subobject and its image is the simple head.  Reversing the monoidal
category proves the two opposite statements.  Taking $N=M$, the
image of the scalar self-map is all of $M^2$, which is therefore
simple.  Thus scalar self-$R$ implies reality for a simple $M$.
Conversely, for real simple $A$, the nonzero map $r_{A,A}$ is a
scalar endomorphism of the underlying simple $A^2$, and has degree
zero since a finite graded object cannot be isomorphic to a nonzero
shift of itself.  The preceding argument applies.

We prove head-label injectivity using the finite adjoint.  Fix simple $L$ and use the finite
adjoint $X$ in \eqref{cat:finite-adjoint}.  If $X\ne0$, its universal
evaluation $p_X:AX\twoheadrightarrow L$ is nonzero on $AZ$ for
every nonzero subobject $Z\subset X$: under adjunction the restriction
is exactly $Z\hookrightarrow X$.  Let $K=\ker p_X$.  The
three-block calculation with scalar $r_{A,A}$ gives
$Ar_{A,X}(K)\subset KA$.  By
\eqref{cat:sandwich-right} there is $Z\subset X$ with $AZ\subset K$
and $r_{A,X}(K)\subset ZA$.  The universal property forces $Z=0$.
Hence
\[
 r_{A,X}=\xi p_X,\qquad 0\ne\xi:L\hookrightarrow XA.
\]
For every simple subobject $i_S:S\hookrightarrow X$, its evaluation
$p_X(Ai_S)$ is nonzero, and therefore surjective onto $L$.
The subobject order inequality gives $a(A,S)\geq a(A,X)$.
If it were strict, the common-normalization identity above would
give $r_{A,X}(Ai_S)=0$ at $z=0$.  This contradicts
$r_{A,X}(Ai_S)=\xi p_X(Ai_S)\ne0$.
Thus the orders are equal.  Specializing that identity now places
the entire image $\xi(L)$ inside $SA$.
Two distinct simple subobjects would have
$(S_1A)\cap(S_2A)=(S_1\cap S_2)A=0$, a contradiction.  Thus $X$
has a unique simple socle.  If $L=\hd(AB)$, its quotient map
corresponds to an injection $B\hookrightarrow X$, determining $B$
uniquely.  Reversal gives the other head, and the head--socle
identifications give both socle maps.  Equal head labels force equal
Hall weights of $B$, so this argument needs adjoints only in a single
fixed block.  Underlying simple labels have unique graded lifts up
to shift by the degree-zero description of the basic IC algebra.

We prove equality at the extrema separately from the strictness on
their kernels.  Factor
$r_{A,B}=ip$ and $r_{B,A}=j\rho$, where
$p:AB\twoheadrightarrow H$, $i:H\hookrightarrow BA$,
$\rho:BA\twoheadrightarrow J$, and $j:J\hookrightarrow AB$.
The maps
\[
 g=(pA)(Ai):AH\to HA,\qquad
 h=(A\rho)(jA):JA\to AJ
\]
are nonzero.  If $g=0$, then $Ai(H)\subset(\ker p)A$.
Implication~\eqref{cat:sandwich-right}, with middle factor $B$,
gives $K\subset B$ with $AK\subset\ker p$ and $i(H)\subset KA$.
The second inclusion forces $K=B$, contradicting $p\ne0$.
The proof for $h$ uses \eqref{cat:sandwich-left} and $\rho$.

By \eqref{cat:additive-orders}, the normalized map moving $A_z$
past $AB$ has degree $\Lambda(A,B)$ and specializes, up to scalar,
to $A r_{A,B}$.  It preserves the fixed kernel $K=\ker p$.
Its specialization is zero there, so
\eqref{cat:saturation} divides it by one further $z$ inside the
kernel lattice.  Its normalized degree on $K$ is at most
$\Lambda(A,B)-2$.  Equation~\eqref{cat:weak-orders} gives the same
bound on every constituent of $K$.  On the quotient $H$, its
specialization is the nonzero map $g$, since
$(pA)(Ar_{A,B})=g(Ap)$.  There is no additional $z$ factor there,
proving \eqref{cat:left-extremum}.

The map moving $A_z$ past $BA$ specializes to $r_{A,B}A$.  Its
image lies in $i(H)A$, so on $BA/i(H)$ it has one further factor of
$z$; on $Ai(H)$ its specialization is nonzero because
$(r_{A,B}A)(Ai)=(iA)g$.  This proves the opposite-socle version.
Similarly the maps moving $A_z$ in the other orientation specialize
to $r_{B,A}A$ and $Ar_{B,A}$.  Their kernel and quotient calculations
use the nonzero $h$, and prove \eqref{cat:right-extremum} and its
opposite-socle version.  A second occurrence of the same head label,
in any shift, would lie in its kernel and contradict the strict
inequality.  This proves total ungraded multiplicity one at all four
ends.

Finally normalize the literal inverse Laurent maps at spectra $(z,0)$
as $F=z^{-a}R_{A_z,B}$ and $G=z^{-b}R_{B,A_z}$.  Then
\[
 GF=z^\ell\id,\qquad FG=z^\ell\id,\qquad \ell=-(a+b).
\]
Both preserve nonzero free lattices, so $\ell\geq0$.  Antisymmetry
of \eqref{cat:raw-degree} and \eqref{cat:difference} give
\eqref{cat:distance}.  If $\ell=0$, their specialized maps are
inverse isomorphisms and have simple images, so $AB$ is simple.
Conversely, if $AB$ is simple, its nonzero map to $BA$ is injective.
The raw Laurent isomorphism makes the two free lattices have the same
rank at each finite projective evaluation; their specializations
therefore have equal dimensions.  The injection is an isomorphism,
and the reverse map is also one.  Their nonzero specialized composite
forces $\ell=0$.
\end{proof}

\subsection{Localization at determinant objects}

Put $D_h=a_{k,h}$ and write the corresponding simple also as $D_h$.
Its Miura formula \eqref{hall:fundamental-miura} has exactly one term:
a chain of length $k$ must use every one of the $k$ flag rows.  The
fiber functor of Theorem~\ref{cat:tensor} evaluates a simple on the
sum of these flag projectives, and its dimension is the sum of their
IC multiplicities at $v=1$.  Hence the fiber of $D_h$ is a line.
Tensoring by this Hopf line is an equivalence, and finite-jet fullness
gives
\begin{equation}\label{cat:det-fullness}
 \Hom(M,N)\simeq\Hom(D_hM,D_hN)
\end{equation}
inside any fixed Hall block.  The graded assertion follows by taking
homogeneous components of the unique ungraded preimage.  In particular
$D_hS$ is simple whenever $S$ is simple.

Its action on labels is addition of $[h;k)$.  Indeed $D_hS_\tau$
is simple by the preceding paragraph, and its unique highest Miura
word is $m(D_h)m(\tau)$ by Theorem~\ref{hall:miura}.
Formula~\eqref{hall:recover-label} identifies the resulting label
as $\tau+[h;k)$.  The coefficient-one top terms fix its Laurent unit
in Weyl normalization.  Thus determinant multiplication is a based
label translation.

Telescoping \eqref{hall:letter-form} gives
\begin{equation}\label{cat:det-degree}
 \Omega(m(D_h),(a,t))=
 \rho_h(t):=\delta_{t,h-1}-\delta_{t,h}
          +\delta_{t,h+k-1}-\delta_{t,h+k},
\end{equation}
independent of $a$.  Every word in a homogeneous simple character has
the same color degree, so
$\widehat D_h\widehat S=v^{\rho_h(\wt S)}\widehat S\widehat D_h$.
The simple-product statement and \eqref{cat:distance} then identify
the normalized determinant crossings and their degrees.

To localize as an actual category, use the full subcategory
$\mathcal C_k^{\rm ten}$ of subquotients of finite sums of tensor
words in simples.  It is abelian, finite length, exact in the ambient
category, and tensor closed.  On a word $W$, all successive
$r_{D_h,S}$ are isomorphisms, so their product is an isomorphism
$D_hW\to WD_h$ of degree $\rho_h(\wt W)$.  Its normalizing power
depends only on that Hall weight.  Raw naturality and
\eqref{cat:saturation} descend this map and its inverse to every fixed
subquotient of a sum of such words.  Thus the determinants form a
natural coherent family of invertible crossings on
$\mathcal C_k^{\rm ten}$.

Choose an order on the determinants.  A localized object is represented
by $D^{-a}M$, $a\in\N^e$.  For two objects of equal localized Hall
degree, choose $c\geq a,b$ and compute their Homs between
$D^{c-a}M$ and $D^{c-b}N$ in one positive block.  The transitions are
isomorphisms by \eqref{cat:det-fullness}.  The coherent crossings define
tensor on representatives.  Exactness, subquotients, heads, and
multiplicities are computed after the same positive translation.
This constructs an actual localization with based ring
\begin{equation}\label{cat:localized-ring}
 \mathscr R_k=\Z[a_{j,h}\ (j<k),D_h^{\pm1}:h\in I].
\end{equation}
Its simple labels allow integral multiplicities of length-$k$
segments and nonnegative multiplicities of shorter segments.

All real-factor assertions persist here.  To check the strict
inequalities explicitly, let $T$ be a constituent of $AB$ and let
$P,Q$ be determinant monomials.  Bilinearity of their degrees gives
\[
 \Lambda(PA,PQT)-\Lambda(PA,QB)
 =\Lambda(A,T)-\Lambda(A,B)
   +\Lambda(P,T)-\Lambda(P,B)+\Lambda(A,P).
\]
Since $\wt T=\wt A+\wt B$, the last three terms sum to zero by
\eqref{cat:det-degree}.  The other extrema are identical.  One
common positive determinant translation also proves the leading-word
assertion for a finite set of localized labels: it shifts every row
degree and full word by the same monomial.  Equation
\eqref{hall:recover-label} continues to recover the integral
determinant multiplicities.

\subsection{The semiclassical bracket and signed support}

The anti-involution fixing every normalized full IC class is induced
by Verdier duality and the scalar $v^{\eta(\beta)}$.  Indeed raw
restriction coefficients satisfy
$c_{A,B}^{T}(v^{-1})=v^{C(\alpha,\beta)}c_{B,A}^{T}(v)$, and
polarization of $\eta$ removes this defect.  Equivalently
Theorem~\ref{hall:miura} intertwines it with the torus anti-involution
fixing Weyl monomials.  At $v=1$ the algebra is commutative.  Define
\[
 \{f,g\}=\left.\frac{\widehat f\widehat g-
                              \widehat g\widehat f}{v-1}\right|_{v=1}.
\]
The definition is independent of lifts.  It gives the log-canonical
letter bracket with matrix \eqref{hall:letter-form}.  If $A,B$
strongly commute and $A$ is real, the grading convention is
\begin{equation}\label{cat:poisson-sign}
 AB=q^{-\Lambda(A,B)}BA=v^{\Lambda(A,B)}BA,
 \qquad\{A,B\}=\Lambda(A,B)AB.
\end{equation}

\begin{lemma}[Signed support]\label{cat:signed-support}
Let $A$ be a real simple class and $z$ any finite signed or complex
linear combination of localized simple classes.  If
\[
 \{A,z\}=\lambda Az,
\]
then every simple $B$ in its support strongly commutes with $A$, and
$\Lambda(A,B)=\lambda$, $\Lambda(B,A)=-\lambda$.
\end{lemma}

\begin{proof}
For $z=0$ the support is empty.  Assume $z\ne0$.
The Hall grading is cancellative, so the equation splits by the Hall
degree of $z$; work in one degree.  Write $z=\sum_Bc_BB$ and use the
constant-coefficient lift in the normalized simple basis.  Set
$u=\max_{c_B\ne0}\Lambda(A,B)$, choose a maximizing $B$, and let
$T=\hd(AB)$.  By \eqref{cat:left-extremum}, this label cannot occur
as a nonhead constituent of any other supported $AB'$: all such
constituents have smaller interaction than $u$.  Head-label
injectivity excludes it as the head of another supported product.
This isolation is true for the entire Laurent coefficient polynomial.
It is true in reverse products as well, either by the opposite-socle
extremum or because a coefficient in $\N[v,v^{-1}]$ vanishing at one
must be zero.

Total ungraded multiplicity one gives, for one integer or half-integer
$b$, coefficient $c_Bv^b$ in $\widehat A\widehat z$ and
$c_Bv^{b-u}$ in $\widehat z\widehat A$.  Differentiating their
difference at one gives $c_Bu$, while the coefficient of $T$ in $Az$
is $c_B$.  Thus $u=\lambda$.  Repeating with the maximizing right
head gives
$w=\max\Lambda(B,A)=-\lambda$.  For every supported $B$,
\[
 0\leq\Lambda(A,B)+\Lambda(B,A)\leq u+w=0.
\]
Both upper bounds are equalities, and the distance criterion proves
strong commutation.  The isolated head coefficient determines each extremum before
differentiation.
\end{proof}

\begin{corollary}[Saturated division]\label{cat:saturated-division}
Let $A,H$ be actual simple classes with $A$ real.  Suppose a regular
element $z\in\mathscr R_k\otimes\C$ satisfies
\[
 Az=H,\qquad\{A,z\}=\lambda Az.
\]
Then $z$ is one actual simple class, with coefficient one, and it
strongly commutes with $A$.
\end{corollary}

\begin{proof}
Regularity supplies a finite signed expansion in the full simple
basis.  By Lemma~\ref{cat:signed-support}, each supported $B$
strongly commutes with $A$, so $AB$ is one simple at $v=1$.
Their labels are distinct by head-label injectivity.  Comparison
with the single basis element $H$ leaves exactly one coefficient,
equal to one.
\end{proof}

\begin{lemma}\label{cat:compatible-products}
A product of pairwise strongly commuting real simples is real simple.
It strongly commutes with every simple commuting with all its factors.
\end{lemma}

\begin{proof}
For two such objects $A,B$, Theorem~\ref{cat:real-factor} first makes
$M=AB$ simple.  Expand its self-$R$ using the two factorizations:
\[
 r_{M,M}=(A r_{M,B})(r_{M,A}B),
 \quad r_{M,A}=(r_{A,A}B)(A r_{B,A}),
 \quad r_{M,B}=(r_{A,B}B)(A r_{B,B}).
\]
All factors are invertible, so no further deformation factor appears.
The self-maps of $A,B$ are scalar, and the distance-zero inverse
identity makes $r_{A,B}r_{B,A}$ scalar.  Thus $r_{M,M}$ is a nonzero
scalar identity.  The scalar-self-$R$ argument in
Theorem~\ref{cat:real-factor} makes $M$ real.  If $C$ commutes with
$A,B$, the normalized factorization of $r_{C,AB}$ is a composite of
isomorphisms.  The now real factor $AB$ gives simplicity of $ABC$.
Induction proves the claim, including every positive power of a real
simple.  Determinant twists follow by the actual localization above.
\end{proof}

\begin{lemma}[Reality of a commuting head]\label{cat:real-head}
Let $R,N$ be real simples and $r\geq0$.  If
$J=\hd(R^rN)$ strongly commutes with $R$, then $J$ is real.
\end{lemma}

\begin{proof}
Let $p:R^rN\twoheadrightarrow J$ and let
$i:J\hookrightarrow NR^r$ be its opposite-socle inclusion.
The commuting isomorphisms give respectively an epimorphism and
a monomorphism
\[
 R^{2r}N^2\twoheadrightarrow R^rJN\simeq JR^rN
                  \twoheadrightarrow J^2,
 \qquad
 J^2\hookrightarrow NR^rJ\simeq NJR^r
                  \hookrightarrow N^2R^{2r}.
\]
Lemma~\ref{cat:compatible-products} makes $R^{2r}$ real and $N^2$
simple.  The two outer products have a common simple head and
opposite socle $K$, with total ungraded multiplicity one.  Every
nonzero quotient of an object with simple head has that head, and
every nonzero subobject of an object with simple socle has that
socle.  Hence $J^2$ has head and socle $K$ and at most one occurrence
of its label.  The socle-to-head map cannot be zero, since otherwise
its kernel and quotient give two occurrences of $K$.  It is an
isomorphism between these simple ends and splits them.  A nonzero
complement would have a head, contradicting uniqueness of the head.
Thus $J^2=K$ is simple.
\end{proof}

We will also use the elementary cancellation consequence: if $A$ is
real, $B$ is simple, $AB$ is real, and $A$ strongly commutes with $B$,
then $B$ is real.  Indeed $(AB)^2\simeq A^2B^2$ up to shift.  If
$B^2$ had two nonzero successive quotients, exact tensor with nonzero
$A^2$ would preserve both, contradicting simplicity of $(AB)^2$.

\section{The initial simple objects}\label{init:section}

Throughout the representation-theoretic argument, $e,k\geq2$,
$d=e-1$, and $N=(k-1)d$. We work first in the determinant-localized
bounded Hall ring and its actual graded tensor category from
Theorem~\ref{cat:tensor}. Its classical ring is
\[
 R=\C[a_{j,h}:1\leq j<k,\ h\in\Z/e\Z]
       [D_h^{\pm1}:h\in\Z/e\Z],\qquad D_h=a_{k,h}.
\]
We write $C_\tau=B_\tau|_{v=1}$ for its localized
simple class, with the normalization of
Theorem~\ref{hall:miura}.
The Hall parameter is $v=q^{-1}$, where $q$ denotes a grading shift
in the category. Thus, for strongly commuting simple objects,
the exponent of $v$ in their commutation relation is
$\Lambda(A,B)$. We use this convention for the Poisson bracket.
The quantum-loop parameter $\eps$ is fixed throughout, with
$\operatorname{ord}(\eps^2)=e$.

\subsection{Evaluation and skew characters}

Write $t_{j,n}$ for the polynomial fundamental class with evaluation
parameter $\eps^{2n}$. The full Hall convention is
\begin{equation}\label{init:fundamental-dictionary}
 a_{j,h}=t_{j,h+j-1},\qquad
 \Delta(t_{j,n})=\sum_{a+b=j}t_{a,n}\otimes t_{b,n-a}.
\end{equation}
At a generic quantum parameter, its character is
\[
 \chi(t_{j,n})
 =\sum_{a_1<\cdots<a_j}
       \Lambda_{a_1,n}\Lambda_{a_2,n-1}\cdots
       \Lambda_{a_j,n-j+1}.
\]
Here $\Lambda_{a,n}$ means the letter with spectral parameter
$\zeta^{2n}$ for a generic quantum-loop parameter $\zeta$,
and then with parameter $\eps^{2n}$ after $\zeta=\eps$.
The parameter $\zeta$ is unrelated to the categorical shift $q$.
The $\Lambda$ row order is opposite to the row order in the Hall
Miura map: $X_{a,c}=\Lambda_{k+1-a,c}$. This equality calibrates
the entire fundamental character in
\eqref{init:fundamental-dictionary}, including its determinant.

For a partition $\lambda$ and an integer $a$, let
$\mathsf E_\lambda(a)$ be the specialized polynomial evaluation
character.  In each finite rank, $\operatorname{SSYT}(\lambda)$
is the set of tableaux with entries in the ordered row alphabet,
weakly increasing along rows and strictly increasing down columns.
The stable expressions agree under truncation of this alphabet.
The tableau expression for $\mathsf E_\lambda(a)$ is
\begin{equation}\label{init:evaluation-tableau}
 \sum_{T\in\operatorname{SSYT}(\lambda)}
       \prod_{(r,c)\in\lambda}\Lambda_{T(r,c),\,a+c-r}.
\end{equation}
This is the class of the specialized evaluation module.
We also use the corresponding skew expression
$\mathsf S_{\lambda/\mu}(a)$, with the contents inherited from the
outer diagram.

\begin{lemma}\label{init:skew-positive}
The skew expression $\mathsf S_{\lambda/\mu}(a)$ is an actual
positive class in the stable polynomial root-of-unity ring. Its
coproduct is the alphabet-splitting coproduct, and
\begin{equation}\label{init:skew-coaction}
 \Delta\mathsf E_\lambda(a)
  =\sum_{\mu\subseteq\lambda}
        \mathsf E_\mu(a)\otimes\mathsf S_{\lambda/\mu}(a).
\end{equation}
\end{lemma}

\begin{proof}
Use the two commuting Drinfeld blocks in the generic polynomial
evaluation module; evaluation commutes with restriction to the
upper-left block \cite[Sections~4.4--4.5 and 5.4]{fmhopf}.
The first block acts through a finite-type quantum group at a generic
parameter, so its restriction is semisimple. Consequently
\[
 V_\lambda(a)\big|_{\text{two blocks}}
   =\bigoplus_\mu V_\mu(a)\otimes
       \Hom_{\text{first block}}(V_\mu(a),V_\lambda(a)).
\]
The second block acts on each displayed multiplicity space because
the two blocks commute. Fixing the first-block tableau leaves a
skew tableau of shape $\lambda/\mu$, with precisely the original
contents. Thus its multiplicity space has the indicated skew
character.  This constructs a module with the stated positive class.

Choose restricted free lattices in the finitely many generic
constituents and specialize them \cite[Lemmas~8.5--8.7]{fmhopf}.
The character-specialization
theorem \cite[Proposition~2.5 and Theorem~3.2]{fmroots} gives actual
positive classes with these specialized characters. The evaluation
classes $\mathsf E_\mu(a)$ remain linearly independent in each
finite degree: their distinct finite highest weights give a
unitriangular Weyl-to-simple transition. Hence specializing the
generic alphabet identity yields \eqref{init:skew-coaction}, with
the same uniquely determined skew coefficients.
\end{proof}
Positive multiplication in the stable full polynomial ring follows
from restriction to $\SL$.  For a calculation of total polynomial degree
$D$, choose rank $n>D$. Each simple involved has last Drinfeld
polynomial $Q_n=1$. Restriction to restricted $\SL_n$ preserves
simplicity, and the $\SL_n$ polynomial ratios determine the
$\GL_n$ tuple uniquely when $Q_n=1$. The coefficients of a product
of full simple characters are therefore the nonnegative
multiplicities in the actual $\SL_n$ tensor product. We shall use
this stable positivity before returning to rank $k$.

\subsection{The extremal partitions and the source minors}

For $m\geq0$ put
\[
 \lambda_m=(m,m-d,m-2d,\ldots>0),\qquad \lambda_0=\varnothing,
 \qquad \mathsf E_m=\mathsf E_{\lambda_m}(1-m).
\]
Set $m^-=\max(m-e,0)$. If $m^->0$, put
$\mathsf S_m=\mathsf S_{\lambda_m/\lambda_{m^-}}(1-m)$;
otherwise put $\mathsf S_m=\mathsf E_m$.
The two spectral exponents in the former expression differ by
$2e$ and give the same parameter after root-of-unity specialization.

We spell out the level-one matrix-coefficient interpretation used
below. A partition of charge $a$ has occupied positions
$p_r=a+\lambda_r-r+1$ in $\Z$. Adding a box moves an occupied
position $p$ to a vacant position $p+1$, and has color
$p\bmod e$. In any finite calculation choose a window $[L,U]$
containing every move, with $L$ occupied and $U$ vacant on all
states in question. On the exterior power of the finite natural
space define
\[
 f_i=\sum_{\substack{L\leq p<U\\p\equiv i\pmod e}}E_{p+1,p},
 \qquad
 e_i=\sum_{\substack{L\leq p<U\\p\equiv i\pmod e}}E_{p,p+1}.
\]
Adjacent moves have positive exterior sign. Increasing the window
preserves each fixed calculation.  Write $\Lambda_i$ for the level-one
affine fundamental weight with simple-coroot pairings
$\langle h_j,\Lambda_i\rangle=\delta_{ij}$ and derivation value zero,
and $s_i$ for the corresponding simple reflection.  Their indices
are taken modulo $e$.

\begin{lemma}\label{init:fock}
The vacuum-generated space is the irreducible integrable
highest-weight module $L(\Lambda_a)$ for the symmetric affine
Cartan datum of the $e$-cycle. The divided powers add or remove
sets of corners with coefficient one. For charge $a=1-m$,
$|\lambda_m\rangle$ is the normalized extremal vector of weight
\[
 u_m\Lambda_{1-m},\qquad
 u_m=s_0s_{-1}\cdots s_{1-m}.
\]
The word $u_m$ is reduced.
\end{lemma}

\begin{proof}
On the natural space, $f_i^2=e_i^2=0$. For $e\geq3$,
$f_if_jf_i=0$ for adjacent distinct colors, which gives the
double-commutator Serre relation. For $e=2$ the two directed
arrows remain present; the valid relation is
$(\operatorname{ad}f_i)^3f_j=0$, and the same holds for $e_i$.
The mixed commutator is the diagonal operator whose eigenvalue
on a partition is its number of addable $i$-corners minus its
number of removable $i$-corners. The boundary contribution is
\[
 \sum_i[e_i,f_i]=E_{L,L}-E_{U,U}.
\]
It acts as $1$. Thus the level is one, and on the vacuum the
Cartan eigenvalues are $\delta_{i,a}$. The derivation with
eigenvalue minus the number of color-$0$ boxes retains the full
affine weight. These formulas give the claimed affine action,
including the two-vertex case.

Adding an $i$-corner creates possible new corners only of adjacent
colors. Hence distinct currently addable $i$-corners can be added
in every order, and no new $i$-corner appears during these moves.
It follows that
\begin{equation}\label{init:divided-corners}
 f_i^{(r)}|\lambda\rangle
    =\sum_{\substack{S\text{ a set of}\\r\text{ addable }i\text{-corners}}}
          |\lambda+S\rangle .
\end{equation}
Removal is the transpose formula. This proves integrability and
the integral coefficient-one normalization.

Give the partition basis its positive definite orthonormal form.
Then $f_i^*=e_i$. If the vacuum-generated space had a proper
nonzero submodule, choose a weight vector $w$ of its smallest
box degree. All $e_iw$ vanish. The degree cannot be zero, since
the vacuum generates the space. For every nonempty word in the
$f_i$, adjointness gives
\[
 (w,f_{i_1}\cdots f_{i_t}|\varnothing\rangle)
  =(e_{i_t}\cdots e_{i_1}w,|\varnothing\rangle)=0.
\]
This contradicts $(w,w)>0$, since these words span the
vacuum-generated space. Thus it is $L(\Lambda_a)$.

At step $r$, the color $a+r-1$ has
$L_r=\lceil r/d\rceil$ addable corners of $\lambda_{r-1}$ and
no removable corner. To check the possible bottom corner, write
$r-1=qd+s$, $0\leq s<d$. If $s=0$, its residue difference from
the row ends is $qe$; if $s>0$, it is $qe+s+1$, with
$2\leq s+1\leq e-1$. Thus it is added exactly when $s=0$,
which is exactly when $\lambda_r$ acquires another row.
Equation~\eqref{init:divided-corners} gives
\[
 f_{a+r-1}^{(L_r)}|\lambda_{r-1}\rangle=|\lambda_r\rangle.
\]
This is the full $\mathfrak{sl}_2$ string reflection, with
positive coroot pairing $L_r$ and coefficient one. Taking
$a=1-m$ proves the extremal-vector assertion. Inductively the
word is reduced: if the last left reflection shortened it,
the pullback of that simple coroot would be negative and would
pair nonpositively with the original dominant fundamental
weight, contrary to the displayed positive pairing.
\end{proof}

In the source comparison and its based section below, specialize the
grading parameter to $v=1$.
Let $H_{\mathrm{comp}}\subset H$ be the composition subalgebra
generated by the one-vertex simple classes.  Restriction of linear
functionals gives $\pi:H^\vee\to H_{\mathrm{comp}}^\vee$.
Let $*$ fix the Chevalley generators and reverse their products,
and use the same symbol for its dual action.  Write $\mathcal F=*\pi$.
Fix a positive integer $R_0$ at least as large as every index $m$
under consideration.  In the convention of \cite[\S11]{kkko},
use the ordinary unipotent coordinate algebra associated with
\(w=u_{R_0}^{-1}\), where
$u_{R_0}=s_0s_{-1}\cdots s_{1-R_0}$, in its positive coordinate
realization.  Its determinantial minors $D(m,j)$, for
$j=0,m^-$, are the matrix coefficients
\[
 \langle g,D(m,j)\rangle
       =\bigl(g|\lambda_j\rangle,|\lambda_m\rangle\bigr),
\]
where both extremal vectors have charge $1-m$, the normalization
is that of Lemma~\ref{init:fock}, and $g$ is a Chevalley word.
Then
\begin{equation}\label{init:source-minors}
 \mathcal F(\mathsf E_m)=D(m,0),\qquad
 \mathcal F(\mathsf S_m)=D(m,m^-).
\end{equation}
Indeed, pairing the second factor of
\eqref{init:skew-coaction} with a lower semisimple orbit class
removes a horizontal strip with the prescribed residues. Pairing
with a Chevalley word removes its boxes in reverse order.
Consequently
\[
 \langle g,\mathsf S_{\lambda/\mu}(a)\rangle
   =\bigl(g^*|\mu\rangle,|\lambda\rangle\bigr).
\]
Precomposing with $*$ and using Lemma~\ref{init:fock} gives the
normalized matrix coefficients in \eqref{init:source-minors}.
The charge $1-m$ is the fundamental-weight index at position $m$
of the fixed word $u_{R_0}$.

\subsection{A based section on the source category}

\begin{lemma}\label{init:hole}
Every simple constituent of a finite product of the
$\mathsf E_m$ and $\mathsf S_m$ is aperiodic.
\end{lemma}

\begin{proof}
Choose stable rank $n$ larger than the total degree of the
product. For an $\SL_n$ character monomial define
\[
 H_i=\text{exponent of }Y_{i,\eps^{i+1}},\qquad
 H=(H_{n-1},\ldots,H_1),
\]
ordered lexicographically.  Put \(Y_{0,a}=Y_{n,a}=1\) for every
spectral parameter \(a\) in the \(\SL_n\) character ring.
For \(1\le j\le n\), the letter substitution is
\[
 \Lambda_{j,b}\longmapsto
       Y_{j,\eps^{2b+j-1}}/
       Y_{j-1,\eps^{2b+j}}.
\]
For the skew tableau with outer shape $\lambda_m$, therefore,
$H_i=A_i-B_{i+1}$: $A_i$ counts entries $i$ in boxes of
content $m\bmod e$, and $B_{i+1}$ counts entries $i+1$ in
boxes of content $m-1\bmod e$.

Every box counted by an $A_i$ has a box immediately below it.
In fact the boxes of a row without lower neighbors have
contents $m-1,m-2,\ldots,m-d$ modulo $e$, or an initial
subinterval of this list, and none has content $m$. Removing
an inner Young diagram preserves the assertion: if the lower
box were removed, the upper one would also have been removed.
Column strictness injects $A$-boxes with entry $i$ into
$B$-boxes with strictly larger entry. Hence
$A_{n-1}\leq B_n$. If equality holds, all the available $B_n$
have already been used, so $A_{n-2}\leq B_{n-1}$; continuing
in this way proves $H\leq0$. The same conclusion holds for
each monomial in a product, since the lexicographically
nonpositive cone is additively closed.

By Lemma~\ref{init:skew-positive} and stable positivity, every
constituent has a dominant highest monomial occurring with
positive multiplicity in that product character. Its $H_i$
are individually nonnegative. The preceding inequality
therefore forces all $H_i=0$. Under
\eqref{init:fundamental-dictionary}, $Y_{i,\eps^{i+1}}$ is
the highest letter of the segment $[1;i)$. Thus every
constituent omits head $1$ at every possible length below
$n$. A length-$n$ determinant cannot occur, because
$n$ exceeds the total degree. At every length at least one
head is consequently missing, which is aperiodicity.
\end{proof}

The lower canonical basis of the composition algebra is exactly
the aperiodic subset of the full lower IC basis
\cite[Section~1.8]{schiffmann}. On evaluation-dual bases,
$\pi$ kills periodic labels and bijects the aperiodic labels
with the composition upper basis; $*$ permutes that basis.
The projection therefore retains every constituent of these products.

\begin{proposition}\label{init:based-section}
The map $\mathcal F$ has an integral based section on the
ordinary source algebra for $w=u_{R_0}^{-1}$. It sends $D(m,0)$ to
$\mathsf E_m$ and $D(m,m^-)$ to $\mathsf S_m$.
\end{proposition}

\begin{proof}
The $\mathsf S_m$ are positive and have aperiodic support.
Their images in \eqref{init:source-minors} are single upper
canonical elements with coefficient one. Since $\mathcal F$
keeps different aperiodic labels distinct, each $\mathsf S_m$
is itself a single full simple.

The source category $\mathcal C_w$ is the smallest
monoidal Serre category generated by these determinantial
root objects, with grading shifts
\cite[Definition~11.2.1]{kkko}. Every one of its simple
objects occurs in a finite product of the root objects.
Let $\Sigma$ be the set of labels occurring
in such products. Exactness of tensoring makes $\Sigma$
closed under constituents of products of its members:
the product of two such constituents is a subquotient of
the concatenated root product. Objects with constituents
in $\Sigma$ thus form a monoidal Serre category containing
the generators, so minimality gives the assertion.

Lift a root product to the corresponding $\mathsf S$-product.
Its positive full support is aperiodic by
Lemma~\ref{init:hole}. Each source simple in it therefore
has one full simple lift, independent of the chosen product,
because the aperiodic-basis bijection is global. Every
monomial of that lift still has $H\leq0$, since it is a
positive constituent of the product. Products of lifts
again have entirely aperiodic support. Applying $\mathcal F$
then identifies every multiplication coefficient separately.
This proves the based section and its integrality. The same
argument applied to $\mathsf E_m$ and
\eqref{init:source-minors} identifies its lift.  Each finite calculation is made in a rank
larger than its total degree.
\end{proof}

\subsection{From the source to the bounded initial seed}

Write $T_k$ for the based rank-$k$ quotient of stable full classes,
specialized at $v=1$, described in \eqref{hall:bounded-quotient}
and Proposition~\ref{hall:fm-basis}. Put $P_p=T_k(\mathsf E_p)$
for $0\leq p\leq N$, so $P_0=1$.
The core determinant in the seed of Section~\ref{geom:gl-seed} is exactly
the specialization of $\mathsf E_{N+1-m}$. Here are the
indices in that identity. If $p=N+1-m$, antidiagonal
transposition of the core minor, followed by reversing
both orders, gives
\begin{equation}\label{init:jt}
 x_m=\det_{1\leq u,v\leq p}
             t_{\lambda'_{p,v}-v+u,\,u-p},
\end{equation}
where $\lambda_{p,v}'$ is column $v$ of $\lambda_p$.
To check this from the original core, write
$b_v=1+\lfloor(v-1)/d\rfloor$. Its transposed entry has
height $b_v-u+v$ and head
$(k-1)e+2-v-b_v$; its fundamental index is $1-u$ modulo
$e$. Reversing the two orders gives \eqref{init:jt}.
Heights $0$ and $k$ retain respectively the unit and the
actual determinant.

The column path expansion of \eqref{init:jt} is
\eqref{init:evaluation-tableau} for $\lambda_p$ and $a=1-p$.
Indeed an entry in row $u$ and column $v$ is a strict column
whose last spectral index is $v-p-\lambda'_{p,v}+1$,
independent of $u$. Switching tails at a first intersection
therefore preserves the letter weights and cancels
intersecting path families in the determinant. The surviving
nonintersecting families are precisely the semistandard
tableaux, with index $1-p+c-r$ at box $(r,c)$.
This argument is performed with unfolded integer indices
before reducing modulo $e$, so repeated residues create
no exception.

The full preferred label of this prefix is
\begin{equation}\label{init:prefix-label}
 \mathfrak p_p=\sum_{i=1}^{p}[1-r_i;j_i),\qquad
 i=(j_i-1)d+r_i,\quad 1\leq r_i\leq d.
\end{equation}
Set $\mathfrak p_p=0$ for $p\leq0$.
A highest tableau column of height $j$ has head
$c-p-j+1$; reading the columns from the other end gives
$1-r_i$ modulo $e$, proving \eqref{init:prefix-label}.

\begin{proposition}\label{init:real-family}
Every product
\[
 \prod_{m=1}^{N}x_m^{c_m}\prod_hD_h^{t_h},
 \qquad c_m\in\N,\quad t_h\in\Z,
\]
is the classical class of a single real simple object.
In particular the initial variables are pairwise strongly
commuting real simples.
\end{proposition}

\begin{proof}
In one source seed all $D(m,0)$, including its frozen
members, have simple mixed tensor products
\cite[Theorems~11.2.2--11.2.3]{kkko}.
At the source grading parameter $1$, the based section
therefore makes every product of the $\mathsf E_m$ one
stable full simple with coefficient one. For $m\leq N$,
$\lambda_m$ has at most $k-1$ rows. The highest finite
weight of any such product still has zero tail after
row $k$.  Proposition~\ref{hall:fm-basis} therefore makes its
based rank-$k$ quotient nonzero and simple.

By \eqref{init:jt}, these retained classes are precisely
the products of the $x_m$. In the actual bounded
graded category, tensor multiplicities are
nonnegative Laurent polynomials in $q$.
Their value at $q=1$ is zero for every unwanted label
and one for the surviving label. Hence the former
polynomials are zero and the latter is one grading
monomial. The actual tensor product is simple up to
shift. Applying the statement to doubled exponents
proves reality. Based invertible determinant
translation extends the assertion to all $t_h\in\Z$.
\end{proof}

\section{The initial Poisson frame and ordinary neighbors}
\label{init:poisson-section}

\subsection{A uniform compatibility calculation}

Let $\ell_{a,c}$ be the unit exponent vector of $X_{a,c}$, where
$1\leq a\leq k$ and $c\in\Z/e\Z$ is its cyclic color.
Put
\[
 E(c,t)=\delta_{c,t}-\delta_{c+1,t},\qquad C(c,t)=E(c,t)+E(t,c).
\]
The Miura form in Theorem~\ref{hall:miura} is
\begin{equation}\label{init:letter-form}
 \Omega(\ell_{a,c},\ell_{b,t})=
 \begin{cases}
 E(c,t)-E(t,c),&a=b,\\
 -C(c,t),&a<b,\\
 C(c,t),&a>b.
 \end{cases}
\end{equation}
All symbols are cyclic; in particular, both arrows are
counted when $e=2$. For a head $h$ define
$s_{j,h}=\sum_{a=1}^{j}\ell_{a,h+a-1}$.
If $i=(j-1)d+r$, $1\leq r\leq d$, set
$w_i=s_{j,1-r}$ and $v_p=\sum_{i=1}^{p}w_i$.
Set $s_{0,h}=0$ and $w_i=0$ for $i\leq0$, and use the same
formula for $w_i$ through $i=kd$. Empty prefixes are zero.
Equation~\eqref{init:prefix-label}
says that $v_p$ is the preferred exponent of the prefix
$P_p$, and $x_m=P_{N+1-m}$.
Pull back $\Omega$ along these exponent vectors to the initial
frame, using the same symbol for the resulting form.
For the frame basis vectors $e_{x_m},e_{D_h}$, define the Hall-degree map by
\[
 \Gamma(e_{x_m})=\dim\mathfrak p_{N+1-m},\qquad
 \Gamma(e_{D_h})=\dim[h;k).
\]
Here the dimension vector of $[h;j)$ has one contribution at each
of its colors $h,h+1,\ldots,h+j-1$, counted with multiplicity.
For the extended frame $\mathbf x$, write
$\mathbf x^\alpha=\prod_i x_i^{\alpha_i}$.

\begin{proposition}\label{init:compatibility}
In the actual initial frame
$(x_1,\ldots,x_N,D_0,\ldots,D_{e-1})$, with the divided
extended matrix $\bB$ on the actual frame, namely the
columns of Section~\ref{geom:gl-seed} with the formal
$T$ row deleted and the zero $D_1$ row restored,
\begin{equation}\label{init:compatible-matrix}
       \Omega\bB=\begin{pmatrix}-2I_N\\0\end{pmatrix}.
\end{equation}
The formal root has a zero Poisson row, so reattaching
its row gives the equivalent compatibility identity
for the auxiliary monic seed.
Its special column $b$ satisfies
\[
 b=e_{x_2}-e_{x_{e+1}}-\sum_{h\ne1}e_{D_h},
 \qquad \Gamma b=-\delta,\qquad b_{D_1}=0,
\]
where out-of-range mutable coordinates are omitted,
$\delta=(1,\ldots,1)$.
\end{proposition}

\begin{proof}
For two rows $a<b$ and one color $c$, subtraction in
\eqref{init:letter-form} gives
\begin{equation}\label{init:local-pairing}
 \Omega(\ell_{r,t},\ell_{b,c}-\ell_{a,c})=
 \begin{cases}
 -2E(t,c),&r=a,\\
 -2C(t,c),&a<r<b,\\
 -2E(c,t),&r=b,\\
 0,&r<a\text{ or }r>b.
 \end{cases}
\end{equation}
We apply this local formula to each column.

For an ordinary direction $m$, put $p=N+1-m$.
Using the two ordinary exchange monomials, the
letter exponent of its divided column is
\begin{equation}\label{init:ordinary-beta}
       \beta_m=w_{p+e}+w_{p-e+1}-w_p-w_{p+1}.
\end{equation}
For $m>e$ this follows by successive differences
of prefixes. For $2\leq m\leq e$, the term formerly
beyond the prefix range is
$w_{p+e}=s_{k,m}=D_m$, exactly the first-strip
determinant factor in the exchange.

Write $p=(j-1)d+r$. If $r<d$, put $h=1-r$.
Then
\[
 \beta_m=s_{j+1,h-1}+s_{j-1,h}
                -s_{j,h}-s_{j,h-1}
          =\ell_{j+1,h+j-1}-\ell_{j,h+j-1}.
\]
Formula~\eqref{init:local-pairing} vanishes against
$s_{l,g}$ if $l<j$ or $l>j$. At $l=j$ it is
$-2(\delta_{g,h}-\delta_{g,h-1})$.
These two allowed heads occur exactly at increments
$p$ and $p+1$. Thus
\[
       \Omega(w_q,\beta_m)
          =-2(\delta_{q,p}-\delta_{q,p+1}).
\]
If $r=d$, then $h=2$ modulo $e$, and
\[
 \beta_m=s_{j+2,0}+s_{j-1,2}-s_{j,2}-s_{j+1,0}
        =\ell_{j+2,j+1}-\ell_{j,j+1}.
\]
In \eqref{init:local-pairing} the only possible
nonzero segment lengths are $j$ and $j+1$:
after the factor $-2$ their values are respectively
$\delta_{g,2}-\delta_{g,1}$ and
$\delta_{g,1}-\delta_{g,0}$. The increment list
omits head $1$, so the same formula follows.
At $e=2$ the equal residues $2$ and $0$ occur at
different lengths, and both contributions are retained.
Summing increments gives
$\Omega(v_s,\beta_m)=-2\delta_{s,p}$.
Every determinant has length $k$, above the relevant
cancellation threshold, so its pairing is zero.

For the special column, the last prefix block gives
\[
 \beta_1=v_{N-1}-v_{N-e}-\sum_{h\ne1}s_{k,h}
       =-\ell_{k-1,k}-\sum_{c\ne k}\ell_{k,c}.
\]
The complete last-row holonomy
$\sum_c\ell_{k,c}$ is in the radical of $\Omega$.
Modulo this radical, $\beta_1$ is therefore
$\ell_{k,k}-\ell_{k-1,k}$.
The adjacent-row calculation above has just one
nonzero allowed increment: its pairing with $w_N$
is $-2$. The positive endpoint at the omitted
head $1$ is absent. Thus
$\Omega(v_s,\beta_1)=-2\delta_{s,N}$, and all
determinant pairings are zero. The explicit expression
for $\beta_1$ has one negative letter of every color,
proving $\Gamma b=-\delta$ and the stated determinant
entries.

All frame pairings used here are actual pairings:
Proposition~\ref{init:real-family} gives their strong
commutation, and the coefficient-one preferred words
in Theorem~\ref{hall:miura} determine the commutation
exponents. This completes the calculation of
\eqref{init:compatible-matrix}.
\end{proof}

\subsection{The first ordinary replacements}

\begin{proposition}\label{init:ordinary-neighbors}
For each $2\leq m\leq N$, the ordinary initial neighbor
$y_m$ is a real simple. Its arbitrary nonnegative
powers and its products with the unchanged initial
variables are single real simples.
\end{proposition}

\begin{proof}
Take source length $R_0=kd=N+d$. Its mutable
positions are $1,\ldots,N-1$, and positions
$N,\ldots,N+d$ are frozen. Set
\[
 Q=x_1,\qquad \kappa_r=\prod_{t=1}^{r}D_{1-t},
 \qquad\kappa_0=1.
\]
The exact rank-$k$ images of the source initial
variables are
\begin{equation}\label{init:long-prefix-images}
 T_k(\mathsf E_j)=x_{N+1-j}\ (j\leq N),\qquad
 T_k(\mathsf E_{N+r})=Q\kappa_r\ (0\leq r\leq d).
\end{equation}
Indeed, $\lambda_{N+r}$ has $r$ forced full-height
columns. Their heads are $1-r,\ldots,0$. Removing
them and shifting the remaining column indices
cancels the change in evaluation parameter, leaving
the tableau of $Q$.

The exchange at source position $j$ is
\begin{equation}\label{init:source-exchange}
 \mathsf E_j\mathsf E_j'
  =\mathsf E_{j+e}\mathsf E_{j-1}\mathsf E_{j-d}
    +\mathsf E_{j+d}\mathsf E_{j+1}\mathsf E_{j-e}.
\end{equation}
Nonpositive indices are replaced by $1$.
This follows directly from the determinantial seed
for $i_j=1-j$: the equal-color successor and
predecessor are $j+e,j-e$, while the two
interlacing adjacent-color intervals have endpoints
$j-1,j-d$ and $j+1,j+d$. There are no other
intervals meeting $[j,j+e]$ with the required
interlacing. At $e=2$ the coincident adjacent
positions contribute two factors.
This is the ordinary source seed of
\cite[Sections~8.2 and 11.2]{kkko}.

Put $j=N+1-m$. If $m\leq e$, the two high
indices crossing $N$ in
\eqref{init:source-exchange} give
$Q\kappa_{e-m+1}$ and $Q\kappa_{e-m}$.
Their ratio is $D_m$. Hence, if $H_m$ denotes
the rank-$k$ image of the source partner,
\[
 x_mH_m=Q\kappa_{e-m}
       (D_mx_{m+1}x_{m+e-1}+x_{m-1}x_{m+e}).
\]
If $m>e$, the same substitution gives
\[
 x_mH_m=x_{m-e}x_{m+1}x_{m+e-1}
          +x_{m-e+1}x_{m-1}x_{m+e}.
\]
By the geometric ordinary identities, therefore,
\begin{equation}\label{init:first-strip-factor}
 H_m=
 \begin{cases}
 Q\kappa_{e-m}y_m,&2\leq m\leq\min(e,N),\\
 y_m,&e<m\leq N.
 \end{cases}
\end{equation}
The extra factor in the first strip is retained
before any determinant-one specialization.

The based source section and based rank quotient
send each once-mutated source monomial to one
bounded simple or to zero. It is nonzero here:
evaluate the displayed exchange at positive Miura
letters. Every initial image and the numerator
are strictly positive.  Localizing this nonvanishing denominator
therefore defines the required specialization.

For arbitrary nonnegative $a,b_i$, the image
of the corresponding once-mutated source monomial,
using its frozen $\mathsf E_N$ for powers of $Q$,
is consequently a simple $H$ of the form
\[
 H=A\,C,\qquad
 C=y_m^a\prod_{i\ne m}x_i^{b_i},\qquad
 A=(Q\kappa_{e-m})^a
\]
in the first strip, and $A=1$ otherwise.
The factor $A$ is already real by
Proposition~\ref{init:real-family}. Geometric
regularity makes $C$ a finite signed class.
For every unchanged initial coordinate, the
two terms in the ordinary exchange have equal
logarithmic weights, by
\eqref{init:compatible-matrix}. Hence $y_m$,
and then $C$, is a logarithmic eigenfunction
against every factor of $A$. The saturated
division statement, Corollary~\ref{cat:saturated-division},
shows that $C$ itself is one simple. Applying
this assertion to doubled exponents proves
reality and all required compatibilities.
\end{proof}

\section{The first higher-degree exchange}\label{special:section}

The functions $F_s$ in this section are initially the geometric
characteristic coefficients of the monodromy in
\eqref{eq:geom-reverse-characteristic}. Put
\[
 Q=x_1,\quad U=x_2,\quad B=x_{e+1},\quad
 D_*=\prod_{h\ne1}D_h,\quad \Delta=\prod_hD_h,\quad V=BD_*,
\]
where $x_j=1$ if $j>N$. Define
\begin{equation}\label{special:function}
 t=U/V,\qquad P(t)=\sum_{s=0}^{k}F_st^s,\qquad
 F_0=1,\quad F_k=\Delta,\qquad
 \phi=\frac{V^k}{Q}P(t).
\end{equation}
The geometric identities and charts in
Theorem~\ref{geom:charts} prove that $\phi$ is in $R$.
We retain the two coefficient rings
\[
 A=\C[F_1,\ldots,F_{k-1},D_h^{\pm1}],\qquad
 Z_c=\C[F_1,\ldots,F_{k-1},\Delta^{\pm1}].
\]
The initial chart is exactly
$R[(x_1\cdots x_N)^{-1}]
 =A[x_1^{\pm1},\ldots,x_N^{\pm1}]$.
The interior $F_s$ remain polynomial coefficients.

\subsection{Holonomies and the joint integral kernel}

Let $M_a=\prod_{c\in\Z/e\Z}X_{a,c}$ be the $a$th row
holonomy. In the Ore algebra with $\tau f_r=f_{r+1}\tau$,
the fundamental Miura formula gives
\[
 \prod_{a=1}^{k}(1-X_{a,r}\tau)
      =\sum_{j=0}^{k}(-1)^j a_{j,r}\tau^j.
\]
A first-order factor has period multiplier $M_a^{-1}$.
Successively taking the kernels of the ordered factors
gives an invariant filtration of the solution space, so
these are the period multipliers, counted with multiplicity.
The vector monodromy is the inverse scalar
companion monodromy, as shown in
\eqref{eq:geom-reverse-characteristic}. Consequently
\begin{equation}\label{special:holonomies}
             F_s=e_s(M_1,\ldots,M_k),\qquad
             \Delta=M_1\cdots M_k .
\end{equation}
The cyclic row and column sums of $E$ and $C$ in
\eqref{init:letter-form} vanish. Every $M_a$ is
therefore Poisson central. In particular the $F_s$
are Poisson central and have Hall degree $s\delta$.

Write $\mathbf d$ for the exponent vector having
one at every determinant coordinate and zero at
every mutable coordinate. The vector $b$ is the
special column in Proposition~\ref{init:compatibility}.

\begin{lemma}\label{special:integer-kernel}
Over $\Q$, the solutions of
\[
       \Omega a=0,\qquad \Gamma a+w\delta=0
\]
are $(a,w)=\ell(\mathbf d,-k)$.
More generally, the solutions of
\begin{equation}\label{special:affine-kernel-equations}
       \Omega a=c\,e_Q,\qquad \Gamma a+w\delta=0
\end{equation}
are
\begin{equation}\label{special:affine-kernel}
       (a,w)=u(b,1)+\ell(\mathbf d,-k),\qquad c=-2u.
\end{equation}
If $a,w$ are integral, then $u,\ell$ are integral.
These assertions include $N=1$.
\end{lemma}

\begin{proof}
Transposing \eqref{init:compatible-matrix} gives
$\bB^t\Omega=(2I_N,0)$. In the central case it
forces all mutable components of $a$ to vanish.
Write $z=(z_h)$ for the remaining determinant
components. Telescoping
\eqref{init:letter-form} along a length-$k$
segment gives
\begin{equation}\label{special:det-bracket}
 \Omega(D_h,X_{a,j})=
       \delta_{j,h-1}+\delta_{j,h+k-1}
                 -\delta_{j,h}-\delta_{j,h+k},
\end{equation}
independent of the row $a$.
The first $e-1$ length-one prefix increments
span all color vectors except color $1$.
The degree of $D_1$ has a nonzero color-$1$
coordinate. Thus the Hall degrees of the full
frame span $\Q^e$, and vanishing against that
frame in \eqref{special:det-bracket} is
vanishing against every color.

Let $(Sz)_j=z_{j+1}$. The determinant bracket
and its Hall-degree operator are respectively
\[
 (S-1)(1+S^{-k})z,\qquad
 B_kz=(1+S^{-1}+\cdots+S^{-(k-1)})z.
\]
The degree equation says $B_kz=-w\delta$.
Applying $1-S^{-1}$ gives $(1-S^{-k})z=0$.
On this subspace the bracket equation becomes
$2(S-1)z=0$. Hence $z$ is a constant vector
$\ell\delta$, and $w=-k\ell$.

For \eqref{special:affine-kernel-equations},
skew-symmetry of the mutable principal block
gives
$2a_{\rm mut}=-c\,b_{\rm mut}$.
Put $u=-c/2$. Then $a-ub$ has only determinant
components, has zero bracket, and has Hall
degree $(u-w)\delta$. The central case gives
\eqref{special:affine-kernel}. This is also
the exact integral lattice: on its two
generators, the coordinates $(a_{D_1},w)$
form the matrix
\[
 \begin{pmatrix}0&1\\1&-k\end{pmatrix},
\]
whose determinant is $-1$. Explicitly,
$\ell=a_{D_1}$ and $u=w+ka_{D_1}$.
The displayed unimodular minor proves integrality for all $k,e\ge2$.
\end{proof}

\subsection{The coefficient algebra is based}

For $0\leq s\leq k$ put
$\omega_s=(\underbrace{1,\ldots,1}_{s},
\underbrace{0,\ldots,0}_{k-s})\in\Z^k$.

\begin{proposition}\label{special:coefficients}
The algebra $Z_c$ is spanned by a subset of the
localized simple basis. For $0\leq s\leq k$,
\begin{equation}\label{special:coefficient-simple}
              F_s=C_{\sum_{h\in\Z/e\Z}[h;s)},
\end{equation}
where length-zero segments are omitted.
Every coefficient simple strongly commutes
with every real simple, with zero one-sided $R$ degrees.
\end{proposition}

\begin{proof}
Let $f\in Z_c$ be homogeneous of Hall degree
$r\delta$, and expand it as a finite signed
linear combination of actual simple classes.
Apply Lemma~\ref{cat:signed-support} to each
initial mutable and determinant, all of
which are real by
Proposition~\ref{init:real-family}.
Every supported simple $C$ separately
Poisson-commutes with the whole initial
frame and has the same Hall degree.

Expand $C$ in the exact initial chart.
Its independent monomials have the form
$F^\nu\mathbf x^\alpha$, with $\nu_s\geq0$
and integral frame exponents $\alpha$.
Each surviving monomial obeys
\[
 \Omega\alpha=0,\qquad
 \Gamma\alpha+
        \left(\sum_s s\nu_s-r\right)\delta=0.
\]
Lemma~\ref{special:integer-kernel} implies
$\alpha=\ell\mathbf d$. Hence $C\in Z_c$.
Decomposing by Hall degree proves basedness.
This argument only removes forbidden
monomials in the integral initial chart,
so it is valid over $\Z$ as well.

By \eqref{special:holonomies}, $Z_c$ is the
symmetric Laurent ring in the independent
variables $M_1,\ldots,M_k$. A nonzero
homogeneous element has a largest exponent
tuple $\mu_1\geq\cdots\geq\mu_k$ with
the prescribed total degree. For total
degree $s$, $0\leq s\leq k$, the
lexicographically least dominant integer tuple is $\omega_s$.
Indeed, at a first smaller entry in
position $j\leq s$, that entry and all
later entries are nonpositive, making the
total at most $j-1<s$. At a first
smaller entry after $s$, all remaining
entries are negative, again making the
total less than $s$. Negative
determinant powers do not change this
argument.

The full Miura leading component of every
localized simple is one word of coefficient
one, and different labels have different
such words (Theorem~\ref{hall:miura}).
Thus the largest row of a finite signed
simple expansion cannot cancel. The
function $F_s=e_s(M)$ has largest word
$M^{\omega_s}$ with coefficient one.
Every simple in its support lies in $Z_c$,
so the preceding minimality leaves only
that dominant tuple. Full-word injectivity
then leaves just the label
$\sum_h[h;s)$, with coefficient one.
This proves \eqref{special:coefficient-simple}.

Finally, every supported coefficient simple belongs to $Z_c$,
whose generators are Poisson central by
\eqref{special:holonomies}.  It therefore Poisson-commutes
with every element of $\Frac R$. Against any real simple it
therefore satisfies the zero eigenrelation.
The singleton case of
Lemma~\ref{cat:signed-support} proves
strong commutation and both zero degrees.
Products of coefficient simples are
positive and stay in the based algebra
$Z_c$, but may have several constituents.
\end{proof}

The coefficient normalization is also
compatible with the quantum Miura map.
A coefficient simple has, at $v=1$,
only holonomy words. Positivity of the
Miura coefficients excludes any other
quantum word, and every holonomy word is
central. Its normalized quantum lift is
therefore central. For the elementary
$F_s$, each classical coefficient is
one; positivity and invariance under
$v\mapsto v^{-1}$ make each quantum
coefficient exactly one.

\begin{remark}\label{special:degree-essential}
The Hall-degree equation in
Lemma~\ref{special:integer-kernel} is
essential. For $e=2$ and odd $k$,
\eqref{special:det-bracket} vanishes for
each individual determinant. In
particular $D_0/D_1$ is Poisson central,
but its Hall degree is not a multiple
of $\delta$ and it does not belong to
$Z_c$. The needed kernel is the joint
Poisson and Hall-degree kernel.
\end{remark}

\subsection{The leading constituent of a regular power}

Let $n=k-1$. For a full label $\tau$,
write $\lambda(\tau)$ for its row
partition and $m(\tau)$ for its complete
preferred word.  For a simple class $Z$, write $\lambda_Z$ for
the row partition of its label.  The unit class has row partition zero.
The prefix labels satisfy
\[
 \mathfrak p_N-\mathfrak p_{N-1}=[2;n),
\]
\[
 \mathfrak p_N-\mathfrak p_{N-e}
       =\sum_{h\ne1}[h;n)+[2;n-1),
\]
with empty prefixes and length-zero
segments omitted. These equalities follow
by reading the final $e$ increments in
\eqref{init:prefix-label}; they hold also
when $B=1$. Consequently
\begin{align}
 \lambda_Q&=d(n,n-1,\ldots,1,0),\nonumber\\
 \lambda_U&=\lambda_Q-\omega_n,\nonumber\\
 \lambda_V&=\lambda_Q-d\omega_n-\omega_{n-1}
                         +d\omega_k,\nonumber\\
 \gamma:=\lambda_U-\lambda_V&=(0,\ldots,0,-1,-d).
       \label{special:row-difference}
\end{align}

\begin{lemma}\label{special:leading-constituent}
For every $r\geq1$, the finite signed
simple expansion of $\phi^r$ contains
\[
 H_r=C_{r\tau_H},\qquad
 \tau_H=\sum_{h\ne1}[h;k)
       +n\mathfrak p_{N-1}-[2;n-1)+[1;n),
\]
with coefficient one. This is its unique
constituent at the largest row. Moreover
\begin{equation}\label{special:affine-form}
 H_r=(V^k/Q)^r f_r(t),\qquad
 f_r(t)\in Z_c[t^{\pm1}],
\end{equation}
where the coefficient of $t^m$ has
weighted degree $m$, for
$\deg F_s=s$, $\deg\Delta=k$ and $\deg t=-1$.
\end{lemma}

\begin{proof}
The row of branch $s$ in the numerator
of \eqref{special:function} is
\[
 T_s=e\omega_s+s\lambda_U+(k-s)\lambda_V.
\]
Its difference from $T_n$ is
$e(\omega_s-\omega_n)+(s-n)\gamma$.
For $s\leq n-2$ the first nonzero
entry is $-e$; for $s=n-1$ it is
$-d$ in row $n$; and for $s=k$
it is $-1$ in row $n$. Thus $s=n$
is uniquely largest. The quotient of
its full word by $m(Q)$ is precisely
$m(\tau_H)$, with coefficient one.
The displayed label is nonnegative:
when $n\geq2$, the subtracted segment
already occurs in $\mathfrak p_{N-1}$;
when $n=1$ it is absent.

Row degree is an ordered-group degree
on the Miura Laurent ring and extends
to its fraction field. Its leading
components multiply. Therefore
$\phi^r$ has the single leading word
$m(r\tau_H)$, with coefficient one.
The largest row in a finite signed
simple expansion cannot cancel.
For localized labels this last fact
can be reduced literally to the
nonlocalized statement: multiply the
whole finite expansion by one common
power $\Delta^L$ clearing all negative
determinant multiplicities. Based
determinant translation shifts every
row and full word by the same monomial.
Theorem~\ref{hall:miura} then applies.
This proves the assertion about $H_r$.

Let $a_0$ be the initial-frame exponent vector of $V^k/Q$. Since
$\Omega b=-2e_Q$, the function
$t=U/V$ commutes with every initial
coordinate except $Q$. Thus, for
every frame index $i\ne Q$,
\[
 \{x_i,\phi^r\}
      =r\Omega(e_i,a_0)x_i\phi^r .
\]
Apply signed support with the already
real factor $x_i$. The constituent
$H_r$ inherits exactly those
eigenvalues. It has Hall degree
$r\Gamma a_0$, because
$\Gamma b=-\delta$ and every
$F_st^s$ has degree zero.

For a monomial $F^\nu\mathbf x^\alpha$
in the initial-chart expansion of
$H_r$, put
$a=\alpha-ra_0$, $w=\sum_s s\nu_s$.
Its equations are
\eqref{special:affine-kernel-equations}.
The integral conclusion
\eqref{special:affine-kernel}
then gives
$\mathbf x^\alpha=\mathbf x^{ra_0}t^u\Delta^\ell$
and $w=u-k\ell$.
Grouping equal powers of $t$ proves
\eqref{special:affine-form}, including
its coefficient degrees. All
coefficients remain polynomial in the
interior $F_s$.
\end{proof}

\subsection{Division in the polynomial coefficient ring}

\begin{lemma}\label{special:chart-division}
For every $r\geq1$ there is
$g_r\in Z_c[t^{\pm1}]$ of total
weighted degree zero such that
\begin{equation}\label{special:multiplier}
                   H_r=\phi^r g_r(t).
\end{equation}
If $N>1$, then $g_r\in Z_c[t]$.
\end{lemma}

\begin{proof}
Let $S=Z_c[t^{\pm1}]$ and
$L=A[x_i^{\pm1}:i\ne1]$.
If $N>1$, the changes
$U=tBD_*$ and $D_1=\Delta D_*^{-1}$
express $L$ as a Laurent-polynomial
extension of $S$ in independent extra
variables. If $N=1$, necessarily
$k=e=2$, and $U=B=1$,
$t=D_0^{-1}$; then $L=S$ via
$D_0=t^{-1}$, $D_1=\Delta t$.
In both cases
\begin{equation}\label{special:chart-intersection}
                  L\cap\Frac(S)=S.
\end{equation}
Indeed, compare coefficients of the
extra independent Laurent variables
after extending to $\Frac(S)$.
An element independent of those
variables has only its constant
coefficient, which is in $S$.

The exact special-neighbor chart
is $L[\phi^{\pm1}]$, and $\phi$
is algebraically independent over
$\Frac(L)$. Rewriting
\eqref{special:affine-form} gives
$H_r=\phi^r f_r/P(t)^r$.
Since $H_r$ is regular, uniqueness
of its Laurent expansion in $\phi$
forces $f_r/P(t)^r$ to belong to
$L$. It also belongs to $\Frac(S)$,
so \eqref{special:chart-intersection}
places it in $S$. This proves
\eqref{special:multiplier}.

Suppose $N>1$. In the ordinary
$U=x_2$ neighbor chart the exact
exchange is
\begin{equation}\label{special:u-exchange}
       Uy_2=D_2x_3x_{e+1}+Qx_{e+2}=b+aQ.
\end{equation}
Put
\[
 S_0=A[x_j^{\pm1}:j\ne1,2][y_2^{\pm1}],
       \qquad S_U=S_0[Q^{\pm1}].
\]
The two elements $a=x_{e+2}$ and
$b=D_2x_3x_{e+1}$ are units of
$S_0$, with out-of-range variables
equal to $1$. Hence
\[
             S_U/(aQ+b)\simeq S_0,\qquad Q=-b/a.
\]
The principal ideal is a height-one
prime of the Laurent-polynomial
UFD $S_U$, and its contraction to
$A$ is zero. Its discrete valuation
$\nu$ therefore satisfies
\[
 \nu(c)=0\quad(0\ne c\in Z_c),\qquad
 \nu(U)=1,\quad \nu(Q)=\nu(V)=0.
\]
Modulo this prime the special
exchange becomes $Q\phi=V^k$,
so $\nu(\phi)=0$.
If $g_r=\sum_{m=p}^{q}c_mt^m$
with $c_p\ne0$, the term of
degree $p$ has uniquely least
valuation $p$. Since the actual
class $H_r$ is regular in this
neighbor chart, \eqref{special:multiplier}
gives $p=\nu(H_r)\geq0$.
\end{proof}

\subsection{Eliminating the multiplier}

\begin{theorem}\label{special:all-powers}
For every integer $r\geq1$,
\begin{equation}\label{special:powers-simple}
                         \phi^r=C_{r\tau_H}.
\end{equation}
In particular the first special
replacement is a real simple,
strongly commuting with every
unchanged initial variable.
\end{theorem}

\begin{proof}
Subtracting the preferred words
in the prefix identities gives
\begin{equation}\label{special:t-word}
 m_t=X_{k-1,k}^{-1}
              \prod_{c\ne k}X_{k,c}^{-1}.
\end{equation}
There is exactly one inverse
letter of each cyclic color:
color $k$ is in row $k-1$,
and the others are in row $k$.
This formula remains valid when
colors repeat in long segments.

Write $g_r=\sum_m c_mt^m$.
For $c_m\ne0$, let $\mu(m)$ be
its largest exponent tuple in
the $M_a$. It is dominant and
has sum $m$. The leading word
of that summand is a nonzero
scalar times
$M^{\mu(m)}m_t^m$, with row
$e\mu(m)+m\gamma$.
The map
\begin{equation}\label{special:word-injection}
               (m,\mu)\longmapsto M^\mu m_t^m
\end{equation}
is injective. The difference
between color $k$ and any other
color in row $k-1$ recovers
$-m$; another color exists
because $e\geq2$. The remaining
row-constant exponents recover
every $\mu_a$. Thus the words
at the largest row among the
summands of $g_r$ cannot cancel,
even when its coefficients have
signs.

This comparison is valid for
rational expressions as well:
choose one $L$ clearing all
negative determinant powers
in the finitely many $c_m$,
and choose $p,q\geq0$ so that
$p+m,q-m\geq0$ for every
occurring $m$. Multiplication
by $\Delta^LU^pV^q$ turns all
summands into finite Miura
Laurent polynomials. Its
leading component is a single
word, so it makes one common
translation of all the words
in \eqref{special:word-injection}.
Cancelling that translation
proves the stated
noncancellation.

For $N>1$, Lemma~\ref{special:chart-division}
gives $m\geq0$. If $m>0$,
dominance implies
$\mu_1\geq\lceil m/k\rceil>0$.
For $k\geq3$ the first row of
$e\mu+m\gamma$ is $e\mu_1>0$.
For $k=2$, $N>1$ implies
$e>2$, and the first row is
\[
                 e\mu_1-m\geq e\lceil m/2\rceil-m>0.
\]
If $m=0$ and $c_0$ is
nonconstant, its largest
dominant tuple of sum zero
has $\mu_1>0$; otherwise
all entries would be zero
and symmetry would leave
only a constant. Consequently
any nonconstant $g_r$ has
strictly positive largest row.
Equation~\eqref{special:multiplier}
would then give $H_r$ a row
strictly larger than that of
$\phi^r$, contrary to
Lemma~\ref{special:leading-constituent}.
Thus $g_r$ is a scalar,
and its coefficient-one
leading word forces $g_r=1$.

It remains to consider $N=1$,
or $k=e=2$. Negative $m$
cannot be excluded by a
nonexistent ordinary neighbor.
For a dominant tuple of
sum $m$, however, the first
row of its multiplier is
$2\mu_1-m=\mu_1-\mu_2\geq0$.
Noncancellation and equality
of the prescribed largest
rows force $\mu_1=\mu_2=m/2$
for every surviving coefficient.
Symmetry and total degree
then give
\[
 c_{2j}=a_j\Delta^j,\qquad
      g_r=\sum_j a_j(\Delta t^2)^j
          =\sum_j a_j(D_1/D_0)^j .
\]
These terms have row zero,
but their complete words are
distinct, because
\[
 D_1/D_0=
 \frac{X_{1,1}X_{2,0}}{X_{1,0}X_{2,1}}.
\]
Multiplication by the sole
top word of $\phi^r$ gives
one distinct top word for
each nonzero $a_j$. The
simple $H_r$ has exactly
the same single top word
as $\phi^r$, with coefficient
one. Hence $a_0=1$ and
all other $a_j=0$.
This proves
\eqref{special:powers-simple}
in every case.

The case $r=1$ now makes
$\phi$ an actual simple.
For $r=2$, positivity of
the graded composition
multiplicities and their
coefficient-one
specialization imply that
its tensor square is simple.
Thus it is real. Finally
the logarithmic
eigenrelations against all
unchanged initial real
objects, already used in
Lemma~\ref{special:leading-constituent},
and singleton signed support
give the required strong
commutations.
\end{proof}

\section{Propagation through every mutation}\label{mut:section}

\subsection{Weighted mutation and the determinant endpoint}

We first specify the exponent calculations used in the proof.
In this section $\bB$ denotes the augmented monic matrix
of Section~\ref{geom:gl-seed}, with its formal root row
and, when convenient, the redundant zero $D_1$ row.
There is one vertex of degree $k$; all other mutable degrees
are $1$. Write $d_i$ for these degrees and
$\bB=(b_{ij})$ for the divided extended matrix, so its
mutable principal block is skew-symmetric.  For the current extended
seed $\mathbf x=(x_j)_j$, put
\[
 U_i=\prod_j x_j^{[b_{ji}]_+},\qquad
 V_i=\prod_j x_j^{[-b_{ji}]_+},\qquad
 \mathbf x^u=\prod_jx_j^{u_j}.
\]
These products include the retained determinant and formal-root rows.
Mutating at the vertex $x$,
with $p=d_x$, changes its entries by
\begin{equation}\label{mut:matrix-rule}
 b'_{ij}=
 \begin{cases}
 -b_{ij},&i=x\text{ or }j=x,\\
 b_{ij}+p\bigl([b_{ix}]_+[b_{xj}]_+
                 -[-b_{ix}]_+[-b_{xj}]_+\bigr),
       &i,j\ne x .
 \end{cases}
\end{equation}
This includes every frozen row. If $E$ is the identity
on the extended row lattice except
$E_{xx}=-1$ and $E_{ix}=p[b_{ix}]_+$ for $i\ne x$,
and $F$ is the transpose of its mutable principal block,
then
\begin{equation}\label{mut:rectangular}
              \bB'=E\bB F,\qquad \Omega'=E^t\Omega E .
\end{equation}
Indeed, multiplication gives
\eqref{mut:matrix-rule}. Also $E^2=F^2=I$ and
$E^t(I_N,0)^t=(I_N,0)^tF$, so
\eqref{init:compatible-matrix} is preserved. Each
summand defining the new variable has the same
bracket against every unchanged coordinate; the
difference of two successive exponent vectors is
the old column, whose bracket is supported only
at $x$. Thus \eqref{mut:rectangular} is the actual
classical Poisson mutation formula.

The physical determinant endpoint is $F_k=\Delta$.
For uniform monic exponent calculations, adjoin a
formal central $T$ with $T^k=\Delta$ and put
\[
       G_s=T^{-s}F_s,\qquad G_0=G_k=1.
\]
In the initial special column replace $U$ by $TU$,
or equivalently append a frozen $T$ row of entry
$1$ in that column and $0$ elsewhere. Then
\[
 \sum_{s=0}^{k}F_sU^sV^{k-s}
       =\sum_{s=0}^{k}G_s(TU)^sV^{k-s}.
\]
The coefficient string reverses on special
mutation. The row and column of $T$ in $\Omega$
are zero. The single relation
$ke_T-\mathbf d$ is central and fixed under
every change of frame, so all formulas descend
from the free exponent lattice with this
relation.

\begin{lemma}\label{mut:actual-branches}
Suppose the current seed variables are pairwise strongly commuting
real simples.
Every complete exchange branch and every common
factor used below is an object of the original
determinant-localized category, with integral determinant twists.
\end{lemma}

\begin{proof}
Give the original ring degree $0$ in $\Z/k\Z$
and $T$ degree $1$. Let $\sigma=1$ for the
string $(G_s)$ and $\sigma=-1$ for the reversed
string $(G_{k-s})$. At every seed,
\begin{equation}\label{mut:root-congruence}
 b_{T,i}\equiv0\pmod k\quad(d_i=1),\qquad
 b_{T,y}\equiv\sigma\pmod k\quad(d_y=k).
\end{equation}
This is true initially. An ordinary mutation
has $b_{T,x}$ divisible by $k$, so all its
updates to the $T$ row are divisible by $k$.
A special mutation has multiplier $k$ in
\eqref{mut:matrix-rule}, while its own entry
changes sign and its string reverses.
This proves \eqref{mut:root-congruence}
inductively.

For a special branch, its monomial $T$ degree
is $s[b_{T,y}]_++(k-s)[-b_{T,y}]_+
\equiv s b_{T,y}$. It cancels the degree
$-s$ of $G_s$, or the degree $s$ of
$G_{k-s}$ in the reversed string. Thus the
whole branch is an integral power of
$\Delta$, an elementary coefficient
$F_s$ or $F_{k-s}$, and an original
compatible seed monomial. An ordinary
branch has all its $T$ powers divisible
by $k$ directly. The real monomial and
the coefficient simple strongly commute
by Proposition~\ref{special:coefficients},
so each whole branch is an actual simple.
Partial monomials containing a nonintegral
power of $\Delta$ are used only as
exponent vectors.

We also verify the particular greatest
common divisor needed below. Suppose
$b=b_{xy}>0$, $p=d_x$, $q=d_y$.
Its $T$ exponent is
\[
 q\min\bigl(p b[b_{T,x}]_+
                    +[b_{T,y}]_+,\,[-b_{T,y}]_+\bigr).
\]
If $q=k$, this is divisible by $k$.
If $q=1$, then $b_{T,y}$ is divisible
by $k$, and so is $p b[b_{T,x}]_+$:
either $p=k$, or $x$ is ordinary and
\eqref{mut:root-congruence} applies.
The exponent is again divisible by
$k$. No coefficient generator enters
this greatest common divisor. Its
other exponents are nonnegative
exponents of unchanged seed factors.
It is consequently an actual real
monomial with integral determinant
twists.
\end{proof}

Lemma~\ref{cat:compatible-products} applies to the resulting real
monomials and their integral determinant twists.

\subsection{A filtered-map lemma}

The following assertion separates the order of
a meromorphic map from the filtration of its
image. Both are needed in mutation.

\begin{lemma}\label{mut:filtered-map}
Let $\mathcal R(z):V(z)\to W(z)$ be a
nonzero homogeneous meromorphic map between
the fixed polynomial families of the actual
$R$ construction. Suppose it preserves fixed
finite filtrations, all of whose successive
quotients are flat. For the special fibers
assume
\[
 \supp(V_s/V_{s-1})\cap
       \supp(W_t/W_{t-1})=\varnothing\qquad(t<s),
\]
where support means simple labels with all
grading shifts forgotten. If the induced
nonzero layer maps have orders $m_s$, then
the whole map has order $\min_s m_s$.
If all $m_s$ are equal, its normalized
specialization has an image filtration
whose successive quotients are exactly
the images of the normalized layer maps.
\end{lemma}

\begin{proof}
Let $a$ be the whole order. Fixed-quotient
flatness and saturation show that
$z^{-a}\mathcal R$ is regular on every
layer, so $a\leq m_s$. If
$a<\min_s m_s$, its nonzero normalized
specialization $f$ has every associated
graded map zero. Thus $f(V_s)\subseteq
W_{s-1}$. Induct on $s$. It is zero
on the first layer. If it is zero on
$V_{s-1}$, its restriction to $V_s$
factors as
\[
             V_s/V_{s-1}\longrightarrow W_{s-1}.
\]
A nonzero image would have a simple
constituent in both supports, which
the hypothesis excludes. Hence
$f(V_s)=0$, and induction contradicts
$f\ne0$. This proves the order
formula.

If all orders agree, the induced
maps of the normalized specialization
are precisely the nonzero normalized
layer maps. At stage $s$, the
snake-lemma obstruction to exactness
of the image sequence maps from the
kernel of the new layer map to the
earlier cokernel. Their supports
lie respectively in the new source
layer and the earlier target layers,
so this map vanishes. Therefore
\[
 0\longrightarrow\im f_{\leq s-1}
   \longrightarrow\im f_{\leq s}
   \longrightarrow\im f_s\longrightarrow0
\]
is exact. Induction proves the
image-filtration assertion.
Disjoint ungraded supports
exclude these Hom spaces in every
degree.
\end{proof}

For applications in the determinant-localized
category, first choose common positive
determinant translations of all finitely
many filtration objects. Naturality and
full faithfulness of determinant
translation preserve kernels, images and
supports. The determinant correction to
the raw order depends only on the
stationary Hall degree, which is common
to all layers. Thus the order comparison
and the resulting image filtration
transport back unchanged. This uses
only positive polynomial families and
actual determinant objects.

\subsection{Updating a neighboring replacement}

We maintain the following induction data:
every variable in the current seed is
real, the seed is pairwise strongly
commuting, and each one-step replacement
is real and strongly commutes with the
other variables of that seed.
Propositions~\ref{init:real-family}
and \ref{init:ordinary-neighbors},
together with
Theorem~\ref{special:all-powers},
establish these data initially.

Mutate $x$ to $X$, and update the
replacement of another variable $y$.
Assume first $b=b_{xy}>0$, and put
$p=d_x$, $q=d_y$. At most one of
$p,q$ is greater than $1$.
Use the current monic notation and
write the old exchange at $y$ as
\begin{equation}\label{mut:old-y-exchange}
       yy'=\sum_{s=0}^{q}E_s,\qquad
 E_s=F_s^y\,U_y^sV_y^{q-s},\qquad U_y=x^bP.
\end{equation}
Here $P,V_y$ contain neither $x$
nor $y$, and $F_s^y$ denotes either
the appropriate formal $G$ string
or the ordinary endpoint string
$(1,1)$. Each whole $E_s$ is
rewritten as an actual object by
Lemma~\ref{mut:actual-branches}.
It is simple. The layers are
distinct: interior coefficients are
independent, while equality of the
two endpoint monomials would make
their exponent difference zero
modulo a central relation,
contradicting
$\Omega\bB=(-2I_N,0)^t$.
Thus \eqref{mut:old-y-exchange}
is the ungraded composition
series of $yy'$, with each
label occurring once.

Let $u,v$ be the positive and
negative parts of the divided
column at $x$. We claim that
\begin{equation}\label{mut:reverse-head}
                  C=\hd(Xx)=U_x^p,\qquad U_x=\mathbf x^u .
\end{equation}
The simple object $X$
strongly commutes with every
common seed factor. Its bracket
against these factors is given
by the formal exponent
$\gamma_x=-e_x+pu$.
The successive simple branches
in its old exchange have
$\Lambda(X,-)$ differing by
\[
 \Omega(-e_x+pu,u-v)=2,
\]
because $\Omega(e_x,b_x)=-2$
and $u_x=0$. The strict
head extremum in
Theorem~\ref{cat:real-factor}
therefore selects the positive
endpoint $U_x^p$. This proves
\eqref{mut:reverse-head}.
It also gives
$\Lambda(X,x)=\Lambda(X,C)
 =\Omega(\gamma_x,e_x)$.
Together with the common-variable
relations, the same linear
functional $\Omega(\gamma_x,-)$
therefore gives the interaction
with every factor of the old
frame, including $x$.

Put $L=X^{qb}$. Simple-moving
factorization of actual normalized
$R$ maps, as in
\eqref{cat:additive-orders},
applies to arbitrary stationary products. Since $b_{yx}=-b$, the
$y$ component of $u$ is zero,
and off-diagonal compatibility
gives
\begin{equation}\label{mut:equal-orders}
 \Lambda(X,U_y)-\Lambda(X,V_y)
       =\Omega(-e_x+pu,b_y)=0 .
\end{equation}
Coefficient simples have zero
interaction with real objects.
If a partial monomial in this calculation contains $T$,
its displayed $\Lambda$ means the linear exponent
functional with $\Lambda(X,T)=0$. For each complete
branch, Lemma~\ref{mut:actual-branches} replaces this
formal expression by an actual $F_j$, an integral
$\Delta$ power and original seed factors. The first
two have zero interaction with $X$, so the formal
calculation is exactly the actual degree of that
complete branch.
All the $\Lambda(L,E_s)$
are therefore equal. All $E_s$
also have the same Hall degree,
namely $\deg y+\deg y'$.
Thus their raw $R$ maps against
$L$ have the same normalizing
order.

We next prove disjointness of
the \emph{full} simple supports
of different products $LE_s$.
If $y$ is special, then
$x$ is ordinary and $Xx=C+D$
has two compatible monomial
branches. In the classical
ring,
\begin{equation}\label{mut:special-support}
 LE_s=F_s^y X^{(k-s)b}
                  (C+D)^{sb}P^sV_y^{k-s}.
\end{equation}
Expand the binomial. Each
complete summand, after its
integral determinant rewriting,
is one coefficient simple
times a compatible real
monomial of the new seed,
and is therefore a simple.
Positivity makes these exactly
the full constituents. Their
characters have exact Laurent
$X$ exponent $(k-s)b$.
Different $s$ have disjoint
supports by independence of
$X$ in the new chart.

If $y$ is ordinary, the two
products are $X^bV_y$, of
exact $X$ exponent $b$, and
$(Xx)^bP$, of exact $X$
exponent $0$. Expand the old
$x$ exchange in the latter.
If $x$ is special, decompose
the resulting positive
coefficient products in the
based algebra $Z_c$.
Every constituent is again
a coefficient simple times
a common-variable compatible
real monomial. Thus the
entire two supports are
disjoint. This proof also
covers ordinary $x$.
Reversed products have the
same ungraded supports,
because their positive
graded multiplicities have
the same specialization at
$v=1$.

Take any graded composition
filtration of $yy'$.
Tensoring it on the left and
right by $L$ gives the fixed
source and target filtrations
of the raw $R$ map.
Their layer supports have
just been proved disjoint.
Equation~\eqref{mut:equal-orders}
and common Hall degree make
all layer orders equal.
Lemma~\ref{mut:filtered-map}
first identifies the whole
normalizing order and then
the image filtration.

The layer images are
\begin{equation}\label{mut:layer-heads}
 T_s=F_s^yX^{(q-s)b}C^{sb}P^sV_y^{q-s}.
\end{equation}
To construct the required
quotient, start with
$Xx\twoheadrightarrow C$.
Recursively,
\[
 X^m x^m
   =X^{m-1}(Xx)x^{m-1}
       \twoheadrightarrow X^{m-1}Cx^{m-1}
       \simeq C X^{m-1}x^{m-1}
       \twoheadrightarrow C^m.
\]
The displayed isomorphism moves the compatible factor $C$.
Tensor with the
remaining compatible factors
to obtain a simple quotient
of $LE_s$ equal to
\eqref{mut:layer-heads}.
Since $L$ is real and $E_s$
is simple, the real-factor
theorem identifies it with
the layer $R$ image.

Factorization through the
isomorphism $r_{L,y}$ now
identifies the whole image
with $yH$, where
$H=\hd(Ly')$ is an actual
simple. Taking classes of
its image filtration gives
\begin{equation}\label{mut:image-identity}
                         yH=\sum_{s=0}^{q}T_s .
\end{equation}

\subsection{Division and reality of the new replacement}

Let \(\phi_y\) be the replacement of \(y\) in the new seed.
Define the formal common monomial
and its actual power by
\[
 A_1=\gcd(C^bP,V_y),\qquad A=A_1^q,\qquad
 U_{\rm new}=C^bP/A_1,\qquad
 V_{\rm new}=X^bV_y/A_1.
\]
These are the two new column
monomials at $y$. Indeed,
for each unchanged row put
$a=p b[b_{ix}]_+$ and
$t=b_{iy}$. Subtracting
$g=\min(a+[t]_+,[-t]_+)$
from the two exponents gives
\[
 a+[t]_+-g=[a+t]_+,\qquad
 [-t]_+-g=[-a-t]_+,
\]
which is exactly
\eqref{mut:matrix-rule}
when $b_{xy}>0$.
At the $X$ row the negative
monomial has exponent $b$.
Thus \eqref{mut:image-identity}
and the new exchange give
\[
 yH=A\sum_{s=0}^{q}
          F_s^y U_{\rm new}^{s}V_{\rm new}^{q-s}
       =A\,y\phi_y .
\]
Cancellation in the classical
domain yields
\begin{equation}\label{mut:actual-divisibility}
                              H=A\phi_y.
\end{equation}
Lemma~\ref{mut:actual-branches}
proves that $A$ is an actual
real monomial, with no
$y$ factor, even when
$A_1$ itself contains a
formal root.

The function $\phi_y$ is
regular by the all-word
chart theorem. The formal
Poisson rule in the new
seed makes $A\phi_y$
a logarithmic eigenfunction
against $X$. Since $H$
is already an actual
simple, singleton signed
support proves that $H$
strongly commutes with $X$.
Apply Lemma~\ref{cat:real-head} with
\(R=X\), \(N=y'\), and \(r=qb\).
Both \(X\) and \(y'\) are real, and
\(H=\hd(X^{qb}y')\) strongly commutes with \(X\),
so \(H\) is real.

Since $A$ uses unchanged
new-seed factors, formal
Poisson compatibility gives
$\{A,\phi_y\}=\lambda A\phi_y$.
The class $\phi_y$ is a
finite signed regular
class. Apply saturated
division to
\eqref{mut:actual-divisibility}:
$\phi_y$ is one simple
$B$, and $A$ strongly
commutes with $B$.
Singleton signed support
against each other
unchanged new-seed variable
gives every required
compatibility of $B$.
Finally, up to shift,
\[
                    H^2=(AB)^2\simeq A^2B^2.
\]
If $B^2$ had at least
two composition factors,
exact tensoring by the
nonzero $A^2$ would retain
at least two nonzero
successive quotients,
contradicting the
simplicity of $H^2$.
Thus $B$ is real.

If $b_{xy}<0$, use the
opposite tensor product,
negate both the divided
matrix and the Poisson
form, and interchange
the positive and negative
column monomials. The
special string is reversed
at the same time, so the
exchange polynomial is
unchanged. The preceding
proof applies with
$-b_{xy}>0$ and gives
the same actual replacement.
If $b_{xy}=0$, the old
$y'$ is the new
replacement as a function;
formal Poisson
compatibility and
singleton signed support
give its compatibility
with $X$. At the
mutated vertex itself
the new replacement is
the old $x$, already
real and compatible
with all other seed
members. All induction
data are therefore
preserved.

\begin{theorem}\label{mut:all-words}
For every $k,e\geq2$ and every finite
mutation word in the retained
generalized seed, each mutable
variable is the class of a real
simple in the determinant-localized
bounded category. Any nonnegative
product of mutable variables in
one seed, multiplied by arbitrary
integral determinant powers, is
one simple class. In particular,
every mutable cluster monomial
belongs to the full localized
dual IC basis at parameter $1$.
\end{theorem}

\begin{proof}
The initial induction data were
proved above. The update
constructs every new partner
from those data in the order
$H$ simple, $H$ strongly
commuting with $X$, $H$
real, $B$ simple, $B$
real. It applies to
each adjacent direction,
so induction on the
word length gives every
seed, including words
with repeated vertices.
The closure of compatible
real products then gives
the monomial statement.
Based determinant
translation gives its
integral determinant
twists.  The support separation takes place in the full basis
with determinants retained.
\end{proof}

The exact quantum exchange phases follow from the simple objects
just constructed.
Let $Z_s$ be the distinct
normalized simple branches of
an exchange $yB=\sum_s Z_s$
at parameter $1$. Positivity
and the anti-involution
give
\[
       \widehat y\,\widehat B
           =\sum_s v^{a_s}\widehat Z_s,\qquad
       \widehat B\,\widehat y
           =\sum_s v^{-a_s}\widehat Z_s.
\]
The already real $y$ strongly
commutes with each branch,
say
$\widehat y\,\widehat Z_s
 =v^{\lambda_s}\widehat Z_s\,\widehat y$.
Associativity of
$y(By)=(yB)y$, followed
by cancellation and basis
independence, gives
$2a_s=\lambda_s$ for
each $s$. These are
precisely the Weyl
monomial phases from
$\Omega$. Thus the
formal quantum exchange
agrees with the actual
normalized simple.

\section{The restricted target and the original Gleitz seed}
\label{target:section}

\subsection{The based restriction to \texorpdfstring{$\SL_k$}{SL(k)}}
\label{target:restriction}

We first identify the target of the preceding construction.  The
polynomial \(\GL_k\) form used in the full character comparison is the
restricted form of Frenkel--Mukhin.  It is distinct from the double-Hall
Hopf form used to construct the tensor category.  Only a based ring
comparison with the former is needed here.

Write \(t_{j,n}=[V_{\omega_j}(\eps^{2n})]\) and put \(t_{0,n}=1\).
The generator coproduct in the stable polynomial ring is
\[
 \Delta(t_{j,n})=\sum_{a=0}^j
               t_{a,n}\otimes t_{j-a,n-a}.
\]
Thus the coordinate of the segment \([h;j)\) is
\(a_{j,h}=t_{j,h+j-1}\): substituting this index gives exactly the
head and quotient convention of the cyclic Hall coproduct.
Frenkel--Mukhin's fundamental restriction formula then gives
\begin{equation}\label{target:fundamental}
 a_{j,h}\longmapsto [L(Y_{j,\eps^{\,2h+j-1}})]
 \quad(1\le j<k),\qquad
 D_h=a_{k,h}\longmapsto1.
\end{equation}
This calibration fixes both the spectral shift and the determinant
specialization.

\begin{proposition}\label{target:based-quotient}
There is a based ring isomorphism
\[
 \Z[a_{j,h}:1\le j\le k,\ h\in\Z/e\Z]
       [D_h^{-1}:h\in\Z/e\Z]/(D_h-1:h\in\Z/e\Z)
 \ \simeq\ K_0(\mathcal C_{k,e}).
\]
Every localized full simple class maps to one restricted
\(\SL_k\) simple class.  Two such classes have the same image exactly
when their labels differ by integer determinant twists.
\end{proposition}

\begin{proof}
The fundamental-generator theorem and the full character pairing give
the polynomial ring on the left before localization
\cite[Sections 8.2--8.4 and 11.1]{fmhopf}.
Proposition~\ref{hall:fm-basis} identifies the full IC basis with
the simple basis of this ring.

We recall why restriction preserves simplicity, including even root
orders.  Put
\[
 A=U_\eps^{\mathrm{res}}(L\mathfrak{gl}_k),\qquad
 B=U_\eps^{\mathrm{res}}(L\mathfrak{sl}_k),
\]
where \(B\) denotes its image in \(A\).
For a polynomial simple \(V=L_{\GL}(Q_1,\ldots,Q_k)\), let \(v\)
be its highest vector and \(\lambda_i=\deg Q_i\).
The integral triangular decomposition
\cite[Section 7.2, Lemmas 7.4 and 8.1]{fmhopf} gives
\[
 A=A^-A^0A^+,\qquad A^-=B^-,\qquad V=A^-v.
\]
All nonconstant negative divided Drinfeld generators lower the finite
integer weight by a positive multiple of a simple root.  Consequently
\[
 \wt(V)\subseteq\lambda-\sum_i\N\alpha_i,\qquad
 V_\lambda=\C v.
\]
These are integer weights: the restricted torus retains its divided
binomials.  More explicitly, on a weight \(\mu\), the operators
\(k_i=t_i/t_{i+1}\) and
\(\left[\begin{smallmatrix}k_i;0\\e\end{smallmatrix}\right]\)
have eigenvalues
\[
 \left(\eps^{\,\mu_i-\mu_{i+1}},
          \genfrac{[}{]}{0pt}{}{\mu_i-\mu_{i+1}}{e}_{\eps}\right).
\]
This pair distinguishes every integer difference, also for negative
integers and even root order \cite[Corollary 4.3]{fu}.
Since all weights have the same total polynomial degree, their
differences determine the entire \(\GL_k\) weight.  Interpolation in
these commuting operators therefore shows that any \(B\)-submodule
is a sum of intersections with the \(\GL_k\) weight spaces.

Let \(0\ne W\subseteq V\) be a \(B\)-submodule and choose a nonzero
vector \(w\) of maximal weight \(\mu\) in \(W\).
Every positive divided Drinfeld generator kills \(w\).
The full Cartan \(A^0\) preserves finite weight, so the triangular
decomposition implies that \(Aw\) has only weights at most \(\mu\).
If \(\mu\ne\lambda\), it misses the highest line, contradicting
the simplicity of \(V\).  Hence \(W\) contains \(v\), and
\(B^-v=A^-v=V\), proving simplicity on restriction.

The highest vector has restricted Drinfeld polynomials
\begin{equation}\label{target:Q-to-P}
 P_i(u)=\frac{Q_i(\eps^{i-1}u)}
                 {Q_{i+1}(\eps^{i+1}u)}
 \qquad(1\le i<k).
\end{equation}
This is also the full character restriction in
\cite[Section 8.2]{fmhopf}; multiplication of characters makes
restriction a ring map.

For the fibers, suppose \(Q\) and \(Q'\) give the same tuple \(P\)
and put \(R_i=Q'_i/Q_i\).  Equation~\eqref{target:Q-to-P} gives
\[
 R_i(u)=R_{i+1}(\eps^2u)
       =R_k(\eps^{2(k-i)}u).
\]
All zeros and poles of \(R_k\) lie on the chosen finite orbit.
Thus
\[
 R_k(u)=\prod_{h\bmod e}(1-\eps^{2h}u)^{m_h},
 \qquad m_h\in\Z.
\]
The tuple for \(D_h\) is
\(Q_i(u)=1-\eps^{2(h+k-i)}u\), so these ratios are exactly
the integer determinant twists.  Conversely every such twist is
trivial on restriction.  Every allowed \(P\)-tuple lifts by setting
\(Q_k=1\) and solving \eqref{target:Q-to-P} successively.

Finally the fundamental \(\SL_k\) classes in
\eqref{target:fundamental} are algebraically independent and generate
the integral Grothendieck ring \cite[Section 3.1]{fmroots}.
Generation follows from the unitriangular highest-monomial
argument for standard fundamental products.  In a proposed polynomial
relation, choose a maximal ordinary highest weight; distinct standard
monomials of that weight have distinct highest loop monomials, and
lower weights cannot cancel them.  This proves independence.
The displayed kernel is therefore exactly the ideal of the individual
\(D_h-1\), completing the ring and basis assertions.
\end{proof}

The full characters of the coefficient simples are
\begin{equation}\label{target:frobenius}
 \chi_\eps(F_s)=e_s(M_1,\ldots,M_k),\qquad
 M_a=\mathsf Y_{k+1-a}/\mathsf Y_{k-a},\qquad
 \mathsf Y_i=\prod_{h\bmod e}Y_{i,\eps^{\,2h+i-1}},
\end{equation}
where \(\mathsf Y_0=\mathsf Y_k=1\).  The reversed row order agrees
with \(X_{a,c}=\Lambda_{k+1-a,c}\); elementary symmetric functions
are unchanged by this reversal.
The quantum Frobenius character formula
\cite[Theorems 5.4 and 5.7, Lemmas 5.8--5.9]{fmroots}
identifies this with the fundamental Frobenius simple of highest
monomial \(\mathsf Y_s\).  Formula~\eqref{target:frobenius} also follows
from the monodromy and Miura calculation of the first exceptional
mutation.  In even period the bipartite spectral shift
in the Frobenius formula is retained; its full orbit is precisely
\(\mathsf Y_i\), and no sign changes occur in the elementary symmetric
character.
If \(e\) is odd and \(\eps\) has order \(2e\), then
\(\eps^{e^2}=-1\).  The bipartite support
\(\psi(i)=(-1)^{i-1}\) in \cite[Lemma 5.9]{fmroots} gives the same
full orbit \(\mathsf Y_i\) and hence the same formula.

\begin{proof}[Proof of Theorem~\ref{main:categorical}]
The integral chart theorem, Theorem~\ref{geom:sl-upper}, identifies
\(\U^{\mathrm{ind}}_{k,e}\) with
\(\Z[a_{j,h}:1\le j<k,\ h\bmod e]\).
Proposition~\ref{target:based-quotient} identifies this ring with the
stated restricted Grothendieck ring.
Theorem~\ref{mut:all-words} proves that each mutable cluster monomial
in the retained determinant model is one full simple class.
Setting every \(D_h=1\) sends this class to one simple class by the
same proposition.  The assertion for the coefficients follows from
\eqref{target:frobenius}.
\end{proof}

\subsection{Continuants and Gleitz's exact seed}\label{target:gleitz}

We now set \(k=3\), \(d=e-1\), and \(N=2d\).
Use periodic polynomial variables
\[
 a_j=[L(Y_{1,\eps^{2j}})],\qquad
 b_j=[L(Y_{2,\eps^{2j+1}})],\qquad j\in\Z/e\Z.
\]
For the following polynomial computations set
\[
 M(a,b)=\begin{pmatrix}a&-b&1\\1&0&0\\0&1&0\end{pmatrix},
 \qquad M_j=M(a_j,b_j).
\]
Let \(A_s(j)\) be the \((1,1)\) entry of
\(M_j\cdots M_{j+s-1}\), and \(B_s(j)\) its northwest
\(2\) by \(2\) minor.  Empty products give \(A_0=B_0=1\),
and negative suffixes mean zero.  Expanding the first row, and then
the exterior square, gives
\begin{align}
 A_s(j)&=a_jA_{s-1}(j+1)-b_jA_{s-2}(j+2)+A_{s-3}(j+3),
       \label{target:Arec}\\
 B_s(j)&=b_jB_{s-1}(j+1)-a_{j+1}B_{s-2}(j+2)+B_{s-3}(j+3).
       \label{target:Brec}
\end{align}
Put
\[
 P_s=A_s(2),\quad E_s=B_s(1),\quad C=P_d,\quad D=P_{d-1},
 \qquad
 S_r=CE_r-D B_{r-1}(2)\quad(0\le r\le d).
\]
Here \(P_s,D\) are continuants.  All retained determinant
coordinates and the auxiliary normalization root have been set to
\(1\).  In this section \(T\) denotes the boundary function
\begin{equation}\label{target:T}
 T=S_d=A_d(2)B_d(1)-A_{d-1}(2)B_{d-1}(2).
\end{equation}

To compare with the band model, first substitute
\(a_{1,h}=a_{2-h}\), \(a_{2,h}=b_{1-h}\).
An antidiagonal transposition of a trailing core minor gives columns
of heights \(1^p\) for \(p\le d\) and \(1^d2^r\) for \(p=d+r\).
In the first case its first-row expansion is
\eqref{target:Arec}, hence it equals \(P_p\).
In the second case expansion along its first \(d\) columns has
only two possible row sets, \(1,\ldots,d\) and
\(1,\ldots,d-1,d+1\).  They contribute
\[
 A_d(2)B_r(d+2)-A_{d-1}(2)B_{r-1}(d+3)=S_r
\]
by periodicity.  Therefore the core seed consists of
\(P_1,\ldots,P_{d-1},S_0,\ldots,S_d\), in reverse prefix order,
with \(S_d=T\) exceptional.

\begin{lemma}\label{target:ordinary-word}
The ordinary mutation word
\[
 \mu_e,\mu_{e-1},\ldots,\mu_2
\]
replaces \(S_0,\ldots,S_{d-1}\) by \(E_1,\ldots,E_d\).
The resulting divided quiver has arrows
\begin{gather*}
 T\longrightarrow E_d,\qquad
 P_{d-1}\longrightarrow T,\qquad
 E_d\rightrightarrows P_{d-1},\\
 E_{s-1}\longrightarrow E_s\ (2\le s\le d),\qquad
 P_{s-1}\longrightarrow P_s\ (2\le s\le d-1),\\
 P_s\longrightarrow E_s\ (1\le s\le d-1),\qquad
 E_s\longrightarrow P_{s-1}\ (2\le s\le d-1).
\end{gather*}
For \(d=1\), only \(T\longrightarrow E_1\) remains.
\end{lemma}

\begin{proof}
The initial divided quiver is
\begin{gather*}
 S_0\longrightarrow S_1\longrightarrow\cdots\longrightarrow S_d,
 \qquad
 P_1\longrightarrow\cdots\longrightarrow P_{d-1}
       \longrightarrow S_0,\\
 S_{r+1}\longrightarrow P_r\longrightarrow S_r
              \quad(1\le r\le d-1).
\end{gather*}
The required complementary-minor identity is
\[
 B_r(1)B_r(2)-B_{r-1}(2)B_{r+1}(1)=A_r(2).
\]
For \(r\ge1\), put \(N_j=\bigwedge^2M_j\), in the ordered basis
\(12,13,23\), and \(H=N_2\cdots N_r\), with \(H=I\) for \(r=1\).
Then \(B_r(1)=e_1^tN_1He_1\),
\(B_r(2)=e_1^tHN_{r+1}e_1\),
\(B_{r-1}(2)=e_1^tHe_1\), and
\(B_{r+1}(1)=e_1^tN_1HN_{r+1}e_1\).
Expanding the first row of \(N_1\) and the first column of \(N_{r+1}\)
shows that their displayed difference is
\[
 a_{r+1}\det H_{\{1,2\},\{1,2\}}
           +\det H_{\{1,2\},\{1,3\}}.
\]
Since \(\bigwedge^2N_j=M_j\), this is the \((1,1)\) entry of
\(M_2\cdots M_{r+1}\), namely \(A_r(2)\).
For \(r=0\) the identity reads \(1=1\).
Substitution into \(S_r\) yields
\begin{equation}\label{target:word-exchange}
 S_rE_{r+1}=E_rS_{r+1}+DP_r\qquad(0\le r<d),
\end{equation}
where \(P_0=E_0=1\).

It remains to check that these are the actual quiver exchanges.
The first vertex \(S_0\) has incoming \(D\) and outgoing \(S_1\).
Immediately before a later \(S_r\) is mutated, its complete incident
list is
\[
 P_r\longrightarrow S_r,\quad D\longrightarrow S_r,\quad
 S_r\longrightarrow E_r,\quad S_r\longrightarrow S_{r+1}.
\]
The path \(P_r\to S_r\to S_{r+1}\) cancels the previous
\(S_{r+1}\to P_r\), and \(D\to S_r\to E_r\) cancels
\(E_r\to D\).  The other paths create
\(P_r\to E_r\) and \(D\to S_{r+1}\); reversing the incident
arrows gives the next displayed list.  At \(r=d-1\), the two
incoming neighbors coincide, so the monomial in
\eqref{target:word-exchange} is \(D^2\).
The same cancellation gives the stated double arrow and the final
arrows at \(T\).  For \(d=1\) there is one ordinary mutation and a
single reversed arrow.  This proves both the rational identities
and the complete matrix update.
\end{proof}

Define the polynomial involution
\(\Phi(a_j)=b_{1-j}\), \(\Phi(b_j)=a_{1-j}\).
If \(J\) reverses the three coordinate axes, then
\(JM_j^{-1}J=M(b_j,a_j)\).  Complementary minors and reversal of
the product therefore give
\begin{equation}\label{target:Phi}
 \Phi(A_s(j))=B_s(2-j-s),\qquad
 \Phi(B_s(j))=A_s(2-j-s).
\end{equation}
Let
\[
 z_1=\tr(M_0\cdots M_{e-1}),\qquad
 z_2=\tr((M_0\cdots M_{e-1})^{-1}).
\]
The same identity gives \(\Phi(z_1)=z_2\),
\(\Phi(z_2)=z_1\), and periodicity gives \(\Phi(T)=T\).
In the transformed seed put
\begin{equation}\label{target:Gleitz-labels}
 g_{2s-1}=A_s(1-s)\ (1\le s\le d),\qquad
 g_{2s}=B_s(-s)\ (1\le s<d),\qquad
 g_{2d}=T.
\end{equation}
For \(N\ge4\), its full exchange matrix is specified by
\begin{gather}
 B_{j,j+1}=-1,\quad B_{j,j+2}=1\quad(1\le j\le N-3),
 \label{target:Gleitz-matrix}\\
 B_{N-2,N-1}=-2,\quad B_{N-2,N}=3,\quad B_{N-1,N}=-3,
 \qquad
 B_{N,N-2}=-1,\quad B_{N,N-1}=1. \notag
\end{gather}
Entries away from the last column have their skew opposites; all
unlisted entries are zero.  For \(e=2\), the matrix is
\(\left(\begin{smallmatrix}0&-3\\1&0\end{smallmatrix}\right)\).
The last column has degree \(3\), all other columns degree \(1\).

The exceptional exchange before applying \(\Phi\) is
\[
 TT'=D^3+z_2D^2E_d+z_1DE_d^2+E_d^3.
\]
After \(\Phi\), with \(u=\Phi(D)\), \(v=\Phi(E_d)\), it is
\begin{equation}\label{target:Gleitz-cubic}
 TT''=u^3+z_1u^2v+z_2uv^2+v^3,
\end{equation}
where \(u=1\) if \(d=1\).
For \(e\ge3\), \eqref{target:Gleitz-matrix} is Gleitz's matrix
(5.11), with the two independent coefficients in
\eqref{target:Gleitz-cubic}.

\begin{remark}[The rank-two orientation]\label{target:rank-two-sign}
For \(e=2\) we use the uniform direction of
\cite[Conjecture 5.5]{gleitz}.  It is the negative of the matrix
printed in equation (5.6) there; reversing that matrix also reverses
the coefficient order.  The present assignment is checked directly by
\[
 \begin{gathered}
 g_1=a_0,\qquad T=a_0b_1-1,\\
 z_1=a_0a_1-b_0-b_1,\qquad z_2=b_0b_1-a_0-a_1,\\
 T(a_0b_0-1)=1+z_1a_0+z_2a_0^2+a_0^3.
 \end{gathered}
\]
This is \eqref{target:Gleitz-cubic} with \(u=1\), \(v=g_1\), and
agrees with the character identity in
\cite[Proposition 5.3]{gleitz}.
\end{remark}

We check the representation labels, including the effect of the
coordinate substitutions.  Their composite on the original band
generators is
\[
 a_{1,h}\longmapsto b_{h-1},\qquad
 a_{2,h}\longmapsto a_h.
\]
By \eqref{target:fundamental} this is induced on the full character
ring by
\begin{equation}\label{target:based-automorphism}
 Y_{i,\eps^p}\longmapsto Y_{3-i,\eps^{p-1}}.
\end{equation}
This is the Dynkin involution followed by a loop rotation; both
preserve the restricted integral form, so it is a based
automorphism at the root.  It suffices to check the formula on
fundamental generators because the ring is polynomial in them.

The continuant tableau formula, or induction in
\eqref{target:Arec}--\eqref{target:Brec}, gives the highest
monomials
\begin{align}
 \operatorname{hw}(g_{2s-1})
     &=\prod_{t=0}^{s-1}Y_{1,\eps^{-2t}},&
 \operatorname{hw}(g_{2s})
     &=\prod_{t=0}^{s-1}Y_{2,\eps^{-1-2t}}, \label{target:highest}\\
 \operatorname{hw}(T)
     &=\left(\prod_{j=2}^{e}Y_{1,\eps^{2j}}\right)
       \left(\prod_{j=1}^{e-1}Y_{2,\eps^{2j+1}}\right).
       \notag
\end{align}
Here is also a direct check of the highest terms.
For \(s<e\), the tableau for \(A_s\) is a weakly increasing row
of the three fundamental letters, with successive spectral positions;
the row of first letters has its highest monomial once.
A terminal nonfirst letter leaves an uncancelled negative residue,
since the interval has length less than \(e\).
The same argument applies to \(B_s\).
In \eqref{target:T} the first product has highest finite weight
\(d\omega_1+d\omega_2\); the subtracted product has strictly smaller
finite highest weight, and so cannot cancel that monomial.
Theorem~\ref{mut:all-words} and
Lemma~\ref{target:ordinary-word} already establish that these
functions are simple classes.  Thus their displayed highest
monomials identify them uniquely, giving precisely Gleitz's
two descending Kirillov--Reshetikhin chains and boundary class.

The vector monodromy can be checked directly in the
reflected indices used in this subsection.  Substituting
\(a_{1,h}=a_{2-h}\), \(a_{2,h}=b_{1-h}\) in the vector recurrence gives
\[
 w_c=a_{3-c}w_{c-1}-b_{3-c}w_{c-2}+w_{c-3}.
\]
For \(W_c=[w_c,w_{c-1},w_{c-2}]\), this says
\(W_c=W_{c-1}M_{3-c}^t\).
Consequently, if \(M_{\mathrm{phys}}w_c=w_{c+e}\), then
\[
 W_3^{-1}M_{\mathrm{phys}}W_3
   =M_{-1}^t\cdots M_{-e}^t
   =(M_0\cdots M_{e-1})^t.
\]
Its two characteristic coefficients are \(z_1,z_2\), in that order.

Here is an explicit character calculation of those coefficients.
Put \(U_j=Y_{1,\eps^{2j}}\), \(V_j=Y_{2,\eps^{2j+1}}\),
\(u_j=V_j/U_{j+1}\), and \(w_j=V_{j+1}^{-1}\).
The fundamental characters are
\[
 a_j=U_j+u_j+w_j,\qquad
 b_j=V_j+U_{j+1}/V_{j+1}+U_{j+2}^{-1}.
\]
The periodic matrices
\[
 G_j=\begin{pmatrix}
 1&0&0\\1&-U_j&0\\
 1&-(U_j+u_j)&u_jU_{j+1}
 \end{pmatrix},
 \qquad
 H_j=\begin{pmatrix}U_j&u_j&w_j\\0&u_j&w_j\\0&0&w_j\end{pmatrix}
\]
satisfy \(G_jM_j=H_jG_{j+1}\), by substitution of these two
fundamental characters.  Each \(G_j\) has nonzero monomial determinant,
so multiplying around the period conjugates the character of the
monodromy to an upper triangular matrix with eigenvalues
\[
 X,\quad Y/X,\quad Y^{-1},
 \qquad X=\prod_{j\bmod e}Y_{1,\eps^{2j}},\quad
 Y=\prod_{j\bmod e}Y_{2,\eps^{2j+1}}.
\]
Hence
\[
 \chi_\eps(z_1)=X+Y/X+Y^{-1},\qquad
 \chi_\eps(z_2)=X^{-1}+X/Y+Y.
\]
By \eqref{target:frobenius}, these are the two Frobenius
fundamental simples.  The coefficient reversal under
\eqref{target:based-automorphism} agrees with
\eqref{target:Phi}; the coefficient order in
\eqref{target:Gleitz-cubic} is therefore fixed as well.

\subsection{All rank-three fundamental generators belong to the lower algebra}

We prove that all fundamental classes belong to Gleitz's lower
algebra.  Write \(r=e-2\).  At a base point \(j\)
the chain seed is
\[
 T_j,\quad B_{r+1}(j),B_r(j),\ldots,B_1(j),\quad
 A_r(j+1),\ldots,A_1(j+1),
\]
where
\[
 T_j=A_{r+1}(j+1)B_{r+1}(j)
           -A_r(j+1)B_r(j+1).
\]
Name its vertices
\[
 U=T_j,\qquad V_s=B_s(j)\ (1\le s\le r+1),\qquad
 W_s=A_s(j+1)\ (1\le s\le r).
\]

\begin{lemma}\label{target:translation-blocks}
The successive mutation blocks
\[
 \alpha=(U,V_{r+1},W_r,W_{r-1},\ldots,W_1),
 \qquad
 \beta=(U,V_{r+1},V_r,V_{r-1},\ldots,V_1)
\]
carry the chain seed at \(j\) to the chain seed at \(j-1\).
Between the two blocks the coordinates are
\(\widetilde a_t=b_{t-1}\), \(\widetilde b_t=a_t\), and
the two exceptional coefficients are reversed.
\end{lemma}

\begin{proof}
The exceptional mutation first replaces \(T_j\) by
\[
 T_j^{\mathrm{rev}}
 =B_{r+1}(j)A_{r+1}(j)-B_r(j)A_r(j+1).
\]
The cubic identity follows from a determinant calculation.
At base \(1\), abbreviate
\[
 C=A_{r+1}(2),\quad D=A_r(2),\quad E=B_{r+1}(1),\quad
 F=B_r(2),\quad G=B_r(1).
\]
For \(M=M_1\cdots M_{e-1}M_0\), its entries and complementary
minors give
\[
 M_{23}=D,\quad (M^{-1})_{23}=E,\quad
 M_{21}=C,\quad (M^{-1})_{21}=F,\quad
 M_{13}=A_{r+1}(1),\quad (M^{-1})_{13}=G.
\]
Let \(L\) have rows \(e_2^t,e_2^tM,e_2^tM^{-1}\), and
let \(K\) have columns \(e_3,Me_3,M^{-1}e_3\).
Their determinants are \(-T_1\) and \(T_1^{\mathrm{rev}}\).
Cayley--Hamilton gives
\[
 LK=\begin{pmatrix}
 0&D&E\\ D&z_1D+E&0\\ E&0&z_2E+D
 \end{pmatrix}.
\]
Its determinant is
\(-D^3-z_2D^2E-z_1DE^2-E^3\), proving the exceptional
exchange with the required signs.

The next exchange replaces \(B_{r+1}(j)\) by
\(A_{r+1}(j)\), since their product is
\[
 T_j^{\mathrm{rev}}+B_r(j)A_r(j+1).
\]
The ordinary identities used in the descending part are
\[
 A_s(j)A_s(j+1)
   =A_{s-1}(j+1)A_{s+1}(j)+B_s(j).
\]
They follow by applying the same two-by-two complementary-minor
calculation above to the products of the matrices \(M_j\).
In descending order \(s=r,\ldots,1\),
the member \(A_{s+1}(j)\) has already been produced and
\(A_{s-1}(j+1),B_s(j)\) are unchanged.  Thus these exchanges
replace every \(A_s(j+1)\) by \(A_s(j)\).
To verify these are all
the quiver mutations, put
\(v_i=V_{r+1-i}\) for \(0\le i\le r\) and
\(w_i=W_{r+1-i}\) for \(1\le i\le r\), with divided
entry \(b_{ab}=1\) for \(a\to b\).
After the first two mutations the changed entries at the top are
\[
 b_{U,v_0}=1,\quad b_{U,v_1}=-1,\quad b_{U,w_1}=0,\quad
 b_{v_0,v_1}=1,\quad b_{v_0,w_1}=1.
\]
After \(w_1\), the permanent top entries become
\[
 b_{U,v_0}=1,\quad b_{U,v_1}=-1,\quad
 b_{v_0,v_1}=2,\quad b_{v_0,w_1}=-1.
\]
After \(w_1,\ldots,w_t\), the remaining entries are exactly
\begin{align*}
 b_{v_i,v_{i+1}}&=-1 &&(1\le i<r),\\
 b_{w_i,w_{i+1}}&=-1 &&\text{except }b_{w_t,w_{t+1}}=1
                                      \text{ if }t<r,\\
 b_{v_i,w_i}&=\begin{cases}1&i\le t,\\-1&i>t,\end{cases}\\
 b_{v_i,w_{i+1}}&=\begin{cases}0&i\le t,\\1&i>t,\end{cases}\\
 b_{w_i,v_{i+1}}&=\begin{cases}1&i<t,\\0&i\ge t.\end{cases}
\end{align*}
The ranges are those for which both indices exist.
All other entries vanish except skew opposites and the displayed
top entries.  At the next frontier, the two-path rule creates
\(w_t\to v_{t+1}\) and cancels
\(v_{t+1}\to w_{t+2}\); reversing the incident arrows
gives the same list with \(t+1\).  At \(t=r\), it is the
original chain quiver with its two short chains exchanged.
For \(r=0\), the two rank-two mutations restore its single
divided edge.

The resulting continuants are those of
\[
 \widetilde a_t=b_{t-1},\qquad
 \widetilde b_t=a_t,\qquad
 \widetilde A_s(t)=B_s(t-1),\qquad
 \widetilde B_s(t)=A_s(t).
\]
Put \(\widetilde M_j=M(\widetilde a_j,\widetilde b_j)\).
There has been one exceptional mutation, so its string reverses.
This is also the actual coefficient change of the new coordinates.
In the exterior-square basis \(12,13,23\), put
\[
 N_j=\bigwedge\nolimits^2M_j
 =\begin{pmatrix}b_j&-1&0\\a_j&0&-1\\1&0&0\end{pmatrix},
 \qquad
 Q_j=\begin{pmatrix}1&0&0\\0&0&1\\0&-1&a_j\end{pmatrix}.
\]
Multiplication of these matrices gives
\[
 Q_jN_j=\widetilde M_{j+1}Q_{j+1}.
\]
Periodicity cancels the intermediate \(Q_j\)'s, so the new
monodromy is conjugate to the exterior square of the old one.
Its trace and inverse trace are \(z_2,z_1\), respectively.

The identical block in these dual coordinates is \(\beta\) in
the original vertex names.  The twice dual coordinates are
\(\widetilde{\widetilde a}_t=a_{t-1}\) and
\(\widetilde{\widetilde b}_t=b_{t-1}\).
Thus the two blocks translate the base point from \(j\) to \(j-1\),
as asserted.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main:gleitz}]
Theorem~\ref{geom:sl-upper} identifies the rank-three upper algebra
with
\[
 R=\Z[a_0,\ldots,a_{e-1},b_0,\ldots,b_{e-1}].
\]
Lemma~\ref{target:translation-blocks}, repeated around the period,
places every \(a_j\) and \(b_j\) among the mutable cluster variables:
for \(e>2\), the short and long chains contain their suffix-one
continuants, and for \(e=2\) the two blocks alternate the two
fundamental types.  Hence \(R\subseteq\A\).
The polynomial-coefficient Laurent property gives
\(\A\subseteq\U=R\), so \(\A=\U=R\).

Lemma~\ref{target:ordinary-word},
\eqref{target:Gleitz-labels}--\eqref{target:Gleitz-cubic},
and the based automorphism
\eqref{target:based-automorphism} identify this seed with the
original labeled seed of \cite[Conjecture 5.5]{gleitz}.
Theorem~\ref{mut:all-words} gives one full simple for every mutable
cluster monomial; Proposition~\ref{target:based-quotient} and the
based automorphism preserve that assertion.  Equations
\eqref{target:highest} and \eqref{target:frobenius} verify the
specified initial variable and coefficient assignments.  This proves
the required isomorphism and simplicity statement for all \(e\ge2\).
\end{proof}

\begin{proof}[Proofs of Theorems~\ref{main:inclusions} and~\ref{main:upper}]
These are the scalar conclusion of Theorem~\ref{geom:scalar}.
Its hypotheses are exactly \(L=\gcd(n,\ell)\ge2\) and
\(n/L\ge k\ge2\), and its coefficient ring retains every ordinary
frozen variable, proving both inclusions and the equality.
\end{proof}

\end{document}